\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,booktabs,enumitem,microtype,xcolor}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{153957}
\definecolor{lake}{HTML}{006961}
\definecolor{clay}{HTML}{9D4428}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=lake,urlcolor=ink,
            bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Robinson--Schensted insertion for affine type B with unequal parameters},
 pdfauthor={Xun Xie},pdfsubject={Kazhdan--Lusztig cells}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{algorithm}[theorem]{Algorithm}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\F}{\mathbb F}

\newcommand{\cH}{\mathcal H}

\newcommand{\cP}{\mathcal P}

\newcommand{\cT}{\mathcal T}
\newcommand{\cS}{\mathcal S}

\newcommand{\wt}{\mathcal W}
\newcommand{\bB}{\widetilde B}
\newcommand{\bC}{\widetilde C}
\newcommand{\bD}{\widetilde D}

\newcommand{\av}{\mathbf a}
\newcommand{\one}{\mathbf 1}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\newcommand{\pos}[1]{\bigl(#1\bigr)_+}
\newcommand{\lh}{\mathsf L}
\newcommand{\rh}{\mathsf R}
\newcommand{\sh}{\operatorname{sh}}

\newcommand{\rightd}{\mathsf d_R}

\newcommand{\body}{\operatorname{out}}
\newcommand{\RS}{\operatorname{RS}}
\newcommand{\Ev}{\operatorname{ev}}
\newcommand{\gl}{\mathrm{GL}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Tr}{\operatorname{tr}}

\newcommand{\CT}{\operatorname{CT}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\ct}{\operatorname{ct}}
\newcommand{\Sym}{\mathfrak S}

\newcommand{\rev}{\operatorname{rev}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\barb}{\mathfrak b}
\newcommand{\eps}{\varepsilon}

\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.15em,itemsep=3pt}
\setlist[itemize]{leftmargin=1.8em,itemsep=3pt}
\allowdisplaybreaks[2]
\title[Insertion in affine type B with unequal parameters]{Robinson--Schensted insertion for affine type $B$\\with unequal parameters}
\author{Xun Xie}
\address{Beijing Institute of Technology, Beijing, China}
\email{xieg7@163.com}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}
We give a Robinson--Schensted algorithm for the two-sided, left
and right Kazhdan--Lusztig cells of the affine Weyl group of type
$B_n$ with positive weights. In a chamber of the short-to-long
weight ratio, we insert a periodic window whose middle permutation
has staircase shape. A row energy and a comparison of the middle
weights at each repeated length determine two diagrams and a
partition of free rows. Finite domino tableaux then identify the
one-sided cells. The algorithm constructs its reference tableaux
from the input and requires no catalogue of cells. On an integral wall, deleting the added coordinates
from two equal-parameter distinguished involutions gives the two
distinguished involutions of the input. The cell partitions change
at precisely $1,\ldots,2n-2$, although all open chambers have the
same number of two-sided cells. After locating the parameter,
insertion and decorated inversion in affine coordinates take
$O(n^3\log(2n))$ integer operations uniformly in the ratio.
The proofs use the preprint results on Lusztig's properties,
parameter variation, finite type $B$ and equal-parameter affine
insertion specified in the introduction.
\end{abstract}
\maketitle
\section{The result}\label{sec:intro}

In finite type $B_n$ the ratio of the two weights determines
the staircase at the centre of domino insertion. In the affine
case the input also contains a translation, whose size is
unbounded even at fixed rank. A second difficulty arises when
we use signed coordinates. The auxiliary group has an extra
reflection of weight zero. As a result, two different ordinary
recording tabloids, even of different shapes, can determine the
same affine right cell. We give a rule for recognizing this
coincidence without listing the cells.

Let $U$ be the affine Weyl group of type $\bB_n$, $n\geq2$. Its generators
are $s_0,s_1,\ldots,s_n$. The fork nodes $0,1$ are adjacent to $2$.
The short node $n$ has weight $b$, and every other node has weight $a$.
Thus for $\bB_2=\bC_2$ both end nodes have weight $a$.
This is the two-parameter subfamily of the rank-two problem
treated by Guilhot \cite{Guilhot}.
Take $a,b>0$ and write $x=b/a$. We work with the Coxeter group itself.
A letter in a word means its node number, with rightmost letter acting
first. Throughout, a \emph{row} means a right cell and a \emph{column}
a left cell.

Here is a first example. In rank four, the elements $03$ and $13$ are
interchanged by the fork automorphism. The table gives the uncoloured shape data and any additional
colour. A chamber uses the shapes at its two endpoints.
\[
\begin{array}{c@{\qquad}c@{\qquad}cc}
\toprule
 x & \text{shape data for both words}&\text{colour of }03&\text{colour of }13\\
\midrule
(0,1) & ((4,4),(4,4)) &\multicolumn{2}{c}{\text{one cell}}\\
1 & (4,4) &\multicolumn{2}{c}{\text{one cell}}\\
(1,2) & ((4,4),(5,5))&1&0\\
2 & (5,5)&1&0\\
\bottomrule
\end{array}
\]
At $x=2$ the shape comes from type $\bD_5$. The two colours occur at
a pair of rows of \emph{odd length}. They record a splitting on passage to $U$.

Write $\delta_r=(r,r-1,\ldots,1)$, including $\delta_0=\varnothing$.
Put $s_{\max}=2n-2$. The parameters $1,\ldots,s_{\max}$ are called
walls. On their complement put $r=\min(\lfloor x\rfloor,s_{\max})$.
We include every $x>s_{\max}$ in the last chamber.
The list of walls is exact. For each wall $s\ge2$ an explicit
element lies in an infinite two-sided cell on the left of
the wall and a finite one on the right
(Proposition~\ref{prop:sharp}). The number of two-sided
cells, however, is the same in every chamber
(Corollary~\ref{cor:counts}).
The correspondence has the form
\[
      w\longmapsto
      \bigl(\cS_x(w),\ \rh_x(w),\ \lh_x(w),\ \omega_x(w)\bigr).
\]
The first three objects are the two-sided label and two records.
The last object distinguishes elements in the same intersection.
In a chamber it consists of an assignment of finitely many
single beads and one nonnegative integer per free row.
As in type $A$, one can discard this last object when computing cells.

\begin{theorem}[Insertion]\label{th:main}
Assume the results listed in Section~\ref{sec:inputs}. For
$w,w'\in U$ at any fixed positive parameter one has
\begin{align*}
 w\sim_{LR} w' &\iff \cS_x(w)=\cS_x(w'),\\
 w\sim_R w' &\iff (\cS_x,\rh_x)(w)=(\cS_x,\rh_x)(w'),\\
 w\sim_L w' &\iff (\cS_x,\lh_x)(w)=(\cS_x,\lh_x)(w').
\end{align*}
Inversion interchanges the two records. The following rules compute them.
\begin{enumerate}
\item In chamber $r$ start with a single ordinary affine
insertion of period $2n+|\delta_r|$. Algorithm~\ref{alg:one}
reads the ordered profile by testing the two middle entries in
each group of even multiplicity and one parity per length.
The two-sided label is a multiset
union of two uncharged abacus rows, a partition and, in the split case,
one bit. Each one-sided record consists of signed rows, a shortest
coset representative and two finite tableaux.
\item At the wall $s$ use a signed insertion in rank $n+\lfloor s^2/4\rfloor$.
The two-sided label is a single partition, with a bit in the split case.
The records can be taken to be the two distinguished involutions
themselves. The exact deletion formula is Theorem~\ref{th:deletion}.
\end{enumerate}
The decorated correspondence is a bijection onto the data tested in
Section~\ref{sec:inverse}. Inputs may be signed affine coordinates
in the pure group or words which need not be reduced.
Corollary~\ref{cor:corner} computes the size of a chamber
intersection from the two records.
\end{theorem}

\begin{theorem}[Uniform cost]\label{th:cost}
Let $m$ be the number of input letters, or zero for signed coordinates.
Put $j=r$ in a chamber and $j=s$ on a wall. Once the parameter has
been located, each cell test, full insertion and reverse insertion to
coordinates require
\[
                 O\bigl(m+(n+(j+1)^2)n\log(2n)\bigr)
\]
integer operations, with $m=0$ for the inverse. In particular the bound
is $O(m+n^3\log(2n))$ uniformly and $O(m+n^2\log(2n))$ in each fixed
chamber. The bit cost is polynomial for binary input. The bounds include
construction of the finite tableaux. No precomputed list of cells or
Kazhdan--Lusztig polynomials is required. All choices, including
the finite reference column and the two distinguished involutions
on a wall, are constructed from the input. The bounds include
all preparation depending on the rank.
\end{theorem}

\subsection{How to use the correspondence}
For a chamber the following order avoids the signed insertions
on the original word.
\begin{enumerate}
\item Insert \eqref{eq:ordinarywindow} and apply
Algorithm~\ref{alg:one}. Form $(D,\nu)$ by \eqref{eq:chlabel}.
For a nonsplit two-sided test this is the last step.
\item For a right record remove the free rows from $Q$ and
apply Algorithm~\ref{alg:read}. In the split case take the
translation parity of its prefix. Use $P$ for a left record.
\item To retain the element as well, save the choice of singles
in $D_\lambda$ and the integers of \eqref{eq:symmetric}.
\end{enumerate}
On a wall the right-hand chamber gives the shape by
\eqref{eq:fold}. For the two units use \eqref{eq:deletion}.
Algorithm~\ref{alg:nolist} summarizes the procedure without
precomputed data, including a shortcut for the split colour.

\subsection{Where the parameter enters}
In a chamber the ordinary insertion gives a pair of records
for a nearby positive three-parameter problem. The multiplicity
of each row length bounds the number of pairs that can move.
The parity of the row energy and one equality of weights decide whether
the innermost pair is fixed. We also give a second reading using
two neighbouring equal-parameter shapes. We separate the rows
that can be translated independently and keep their signed positions.
For the remaining two records we prove that every ordinary
general linear weight is constant on equal-length rows. This permits
replacement of the opposite record by an explicitly constructed
finite tableau. One ordinary reverse insertion now puts the chosen
end in a prescribed finite parabolic column. In this column one
can identify the two zero-end records by moving through open domino
cycles. The procedure works separately at each end.

At a wall the argument changes. We append a finite permutation $p$ on
a fixed set of letters. The distinguished involution of the enlarged
row need not end in $p$. We prove that it lies in a specified coset
of the group on those letters. This retains the original distinguished
involution on the other positions. The proof uses a comparison of
products modulo two and a finite leading representation of the added
parabolic. For the two-sided result we must show that the incident labels
with the same uncoloured shape belong to one cell in the larger
signed group.
For this we use parabolic induction at large translations and one
finite family shared by the ensuing labels.

\subsection{Earlier work and hypotheses}\label{sec:inputs}
Ordinary affine insertion starts with Shi's cell theory \cite{Shi} and
the matrix-ball construction of Chmutov, Pylyavskyy and Yudovina
\cite{CPY}. We use its representation weights as in Kim and
Pylyavskyy \cite{KP} and the reflection formula of Y.~Zhang
\cite{YZE}. In finite type $B$, the conjectures of Bonnaf\'e, Geck,
Iancu and Lam \cite{BGIL} use domino tableaux of variable rank.
The finite results below use Tang's \cite[Theorem~1.1]{TD} and
Zhang's \cite[Lemma~2.1 and Theorem~4.9]{ZF}. In particular the
finite staircase construction and the finite open cycles are prior
results. The ordinary realization with a prescribed middle tableau is
\cite[Theorem~3.3]{BGIL}.

For the same affine diagram, Mi and Shi \cite{MS} studied the
quasi-split weights $(a,b)=(2,1),(2,3)$ obtained by folding
$\bD_{2n}$ and $\bD_{2n+1}$. They described the left cells
with $\av\le6$. The other folding, from $\bD_{n+1}$ with
weights $(1,2)$, appears in their rank-three study \cite{MS3}.
See also Shi and Huang \cite[\S5]{SH}. In our notation these
three readings are chambers $0,1$ and the wall $s=2$,
respectively. The tests here apply to all degrees.

For the affine problem we use the following inputs explicitly.
\begin{itemize}
\item We use Lusztig's properties P1--P15 in the normalizations of
\cite{Lus}, as proved in the preprints \cite[Theorem~1]{TB}
and \cite[Theorem~1.1]{TA} for the positive integral cases used here.
We also use the compact leading matrices in \cite[\S3]{TA}.
\item For parameter variation we use refinement under weak specialization
\cite[Theorem~4.3]{ZS} and the affine arrangement theorem
\cite[Theorem~5.13]{ZA}. We determine the particular cutoffs
used here in the proof. We only need containment of an incident cell
in a wall cell. We prove the required connectivity directly.
\item Our equal-parameter input is \cite{X}, version~5. In particular we
use Theorems~1.1, 1.5--1.7 for the signed shapes, actual one-sided cells
and cost, and the ordinary and finite calculations indicated
below. The finite reference and row transport extend
\cite[\S\S10, 52--53]{X} to nonempty staircase cores.
\end{itemize}
These results, including the stated preprint inputs, are taken as
hypotheses of the theorems in this article. We make no claim here to
verify their proofs. We do not require a description of an
unequal-parameter based ring. For related work on particular affine
cells see \cite{XLow,Parkinson,ZY}. The present question concerns
individual elements throughout the group, with the rank variable.

Sections~\ref{sec:read} and \ref{sec:ends} give the algorithms.
Sections~\ref{sec:heights}--\ref{sec:lines} compare the three
insertions and determine the possible middle pairs.
Sections~\ref{sec:finite}--\ref{sec:energyproof} prove the chamber rule.
Section~\ref{sec:wall} handles the integral ratios. The last
two sections give inversion, the complexity estimates and examples.
Appendix~\ref{sec:unitroutine} gives the equal-parameter operation
used on the walls.
\section{The three windows and the two-sided cell}\label{sec:read}

\subsection{Coordinates}
Write $B_n$ for the signed permutation group. Our two groups are
\[
 W=\Z^n\rtimes B_n,\qquad
 U=\ker\bigl(\partial:W\longrightarrow\Z/2\bigr),\qquad
 \partial(t_\xi u)=\sum_i\xi_i\bmod 2.
\]
In coordinates $w=t_\xi u$ means
$w(X)_i=\xi_i+\sgn(u_i)X_{|u_i|}$. The generators $r_i$ of $W$
interchange $X_i,X_{i+1}$ for $1\le i<n$,
$r_0$ takes $X_1$ to $1-X_1$ and $r_n$ takes $X_n$ to $-X_n$.
The generators of $U$ are
\[
               s_0=r_0r_1r_0,\qquad s_i=r_i\quad(1\le i\le n).
\]
On $W$ we use weights $(c,a,b)$ at the first, interior and last
nodes. The problem on $U$ corresponds to $c=0$.
The scaled point
\begin{equation}\label{eq:point}
        X_i=(2n+1)\xi_i+\sgn(u_i)(n+1-|u_i|)
\end{equation}
is the image of $(n,\ldots,1)/(2n+1)$, multiplied by $2n+1$.
It determines $w$. An expression for $w$ can be read in a single
pass by updating the point for the inverse and then inverting.

For a list of positive integers $D$ let $p(D)$ reverse each consecutive
block of lengths $D_1,D_2,\ldots$ in that order. If the list is empty
there are no positions. Concatenation of permutations on disjoint
successive intervals is denoted by $\oplus$, with the appropriate
increase of the absolute letters.

\subsection{Signed windows}\label{ss:signed}
For an integer $s\ge0$ write
\[
 s=2m+h,\quad h\in\{0,1\},\qquad
 L_s=(s-1,s-3,\ldots)_{>0},\qquad d_s=|L_s|=m(m+h).
\]
Let $w^{[s]}$ act as $w$ on the first $n$ coordinates and as $p(L_s)$
on the last $d_s$ coordinates, with zero translation there. We read
it in rank $n+d_s$ with weights $(0,1,h)$.
For $w\in U$ take
\begin{equation}\label{eq:wallwindow}
       y_s(w)=
       \begin{cases}
       w^{[s]},&h=1,\\
       w^{[s]}r_{n+d_s}^{\,\eps(w)},&h=0,
       \end{cases}
       \qquad \eps(w)=\#\{i:u_i<0\}\pmod 2 .
\end{equation}
Use equal-parameter type $B$ for $h=1$ and $D$ for $h=0$.
Write $\Lambda_s(w)$ for the resulting partition, forgetting
the very even sign in type $D$. For a right cell apply the sign
correction on the \emph{right}. For a left cell do the right-cell
calculation on $w^{-1}$. If $w\in W$ has odd translation sum,
first multiply on the right by $r_0$ in the right-cell reading.

There are two small orthogonal tests. In rank two the corrected
map acts separately on $X_1+X_2$ and $X_1-X_2$. These are the two
infinite dihedral factors. Assign the levels $(1,-1)$ to the identity
in each factor and $(0,0)$ to every other element. Use the four
pairwise sums, one level from each factor.

In rank three use $D_3=A_3$. For clarity, list the
four sign vectors
\[
       (1,1,1),\ (1,-1,-1),\ (-1,1,-1),\ (-1,-1,1)
\]
as $v_1,\ldots,v_4$. For the corrected element put
$v_i u=v_{\pi(i)}$. In increasing chamber order the ordinary window
has entries $2v_i\cdot\xi+5-\pi(i)$ for $i=4,3,2,1$.
Take the exterior square of the resulting four weights, that is,
form all six sums in distinct positions. This is the natural
orthogonal representation. When the unit is required, invert the
ordinary data $(Q,Q,0)$ of period four. To undo the coordinate
change, write the entries as $4q_i+5-\pi(i)$ in the same order.
Then $\xi=\frac12\sum_i q_i v_i$ and
$u=\frac14\sum_i v_i^t v_{\pi(i)}$. These follow from
$\sum_i v_i^t v_i=4I$ and identify the even translation lattice
with the sum-zero lattice in rank four.
Here and below a list of weights is
converted to a partition by taking successive differences two
levels apart.

\subsection{An ordinary window with a core}
In chamber $r$ let $d=|\delta_r|=r(r+1)/2$ and $N=2n+d$. For
$0<|i|\le n$ put
\[
    f\bigl((2n+1)q+i\bigr)
                  =Nq+n+i+\ind{i<0}+d\ind{i>0}.
\]
Apply ordinary affine Robinson--Schensted insertion to
\begin{equation}\label{eq:ordinarywindow}
 \widehat w_r=
 \bigl(f(-X_1),\ldots,f(-X_n),\
           n+p(1,2,\ldots,r),\
           f(X_n),\ldots,f(X_1)\bigr).
\end{equation}
The middle expression adds $n$ to every value. The order of its block
sizes is increasing because the coordinate window reads the coordinates
in reverse order. In group order the permutation is $p(\delta_r)$.
The middle block has ordinary shape $\delta_r$. The coordinate
window reverses group multiplication.

We write $\RS(\widehat w_r)=(P,Q,\gamma)$, with $P$ the insertion
tabloid and $Q$ the recording tabloid. Rows are ordered, including
rows of the same length. We use the dominant general linear weight,
after removal of the offset and reversal in each equal-length group,
as in \cite[Theorem~7.2]{KP} and \cite[Theorem~4.2]{X}. In particular
$\gamma$ is a vector of integers, weakly decreasing within each group.
The right end of a signed word is read on $Q$. Put $\tau=\sh Q$.

\subsection{Recovering the ordered partitions}
For a partition $\rho$ and a positive length $l$ put
\[
 \wt(l)=(l-1,l-3,\ldots,1-l),\qquad
 \wt(\rho)=\bigsqcup_{l\in\rho}\wt(l),\qquad
 D_\rho=\{\rho_i-i:i\ge1\}.
\]
Here $\rho$ is padded by zeros. We use multiset union and subtraction.
The multiplicity $m_l(\rho)$ of $l$ in $\rho$ is the multiplicity of $l-1$ in
$\wt(\rho)$ minus that of $l+1$. Write $H$ of a symmetric multiset of
even cardinality for its decreasing upper half, retaining half the
zeros. Let $C_s=L_s\sqcup L_s$, sorted in decreasing order, and set
\begin{equation}\label{eq:levels}
 H_s=H\bigl(\wt(\Lambda_s)-\wt(C_s)\bigr)\quad (s=r,r+1),
 \qquad H_O=H\bigl(\wt(\tau)-\wt(\delta_r)\bigr).
\end{equation}
The subtraction is on weights. A row of $C_s$ need not occur as a
row of $\Lambda_s$. Likewise $\delta_r$ specifies the added
permutation and the core at the positive finite end. The algorithm
does not require $\tau$ to have that $2$-core.

\begin{algorithm}[Barycentre]\label{alg:profile}
Add the three decreasing lists in \eqref{eq:levels} coordinate by
coordinate. For each resulting integer $z$ proceed as follows.
\begin{enumerate}
\item If $3\mid z$, keep $z/3$ as an absolute weight. Halve the
multiplicities of strictly positive absolute weights, keep all zeros
and reflect the positive half to negative levels. The resulting
weight list gives a partition $\nu$.
\item Otherwise exactly one choice of $\pm z$ has the form
$6i+3r+2$ or $6i+3r+1$. In the first case put content $i$ in
$\lambda$, in the second put it in $\mu$.
\end{enumerate}
The content of a box in row $i$, column $j$ is $j-i$. To reconstruct
a diagram $\rho$ from its numbers $b_i$ of boxes of content $i$, use
\begin{equation}\label{eq:bead}
        \ind{i\in D_\rho}=b_i-b_{i+1}+\ind{i<0}.
\end{equation}
If the occupied positions in decreasing order are $d_1,d_2,\ldots$,
the parts are $d_j+j$.
\end{algorithm}

Call $\sigma=(\lambda,\mu,\nu)$ the \emph{ordered profile}.
Its size is $n$. In the uncoloured chamber label
\begin{equation}\label{eq:chlabel}
            (D,\nu),\qquad D=D_\lambda\sqcup D_\mu,
\end{equation}
write $D(i)$ for multiplicity and call a position of multiplicity
one a single. There are $2p$ singles. Choosing any $p$ of them for
the first diagram and placing all doubles in both diagrams gives
an \emph{assignment}. Each filled row has as many occupied
nonnegative positions as negative vacancies, so these choices are
exactly the possible assignments. For storage one keeps only the
nonzero differences $D(i)-2\ind{i<0}$.

For just \eqref{eq:chlabel} one can omit the ordinary window.
The list $(H_r+H_{r+1})/2$ has integer entries from $\nu$
and half-integers $|2i+r+1/2|$ from the two sets of boxes.
The latter identify the contents uniquely. Apply \eqref{eq:bead}
to their combined multiplicities, adding $2\ind{i<0}$.
For later use, the forward rule at an incident integer $s$ is
\begin{equation}\label{eq:fold}
 m_l(\Lambda_s)=2m_l(\nu)+
 \begin{cases}
   2+D(j)-D(-1-s-j),&l-1\equiv s\pmod2,\quad j=(l-1-s)/2,\\
   0,&l-1\not\equiv s\pmod2 .
 \end{cases}
\end{equation}

\begin{theorem}[Two-sided labels]\label{th:shapes}
The following lists have no repetitions except for the specified
two colours, which give distinct cells.
\begin{enumerate}
\item In a chamber take every label \eqref{eq:chlabel} of total size
$n$. Use two colours precisely when $p=0$ and $\nu=\varnothing$.
\item At $s=2m+h$ take the partitions $\Lambda$ of $2(n+d_s)$.
Call $l$ active if $l-1\equiv s\bmod 2$. Inactive lengths must have
even multiplicity. For each active length retain zero rows when absent,
one at odd multiplicity and two at positive even multiplicity.
At least $2m$ rows must be retained. Use two colours precisely when
$\Lambda$ consists of $m$ distinct active lengths, each twice.
\end{enumerate}
In a split chamber label use the parity of the translation of the
coset representative in Algorithm~\ref{alg:read}. On a split wall
use this bit in the chamber immediately to its right. The two colours
are interchanged by the fork automorphism.
\end{theorem}

In particular at $s=1$ one obtains all symplectic partitions of
$2n$. At $s=2$ one obtains the even orthogonal partitions of
$2n+2$ with at least two odd rows, with a split for two equal
odd rows exhausting the shape. The number of additional colours
at $s$ is zero for odd $n$ and the number of partitions of $n/2$
with at most $m$ parts for even $n$. Indeed the $m$ least active
lengths have sum $m(m+h)$ and each increment is even.

\begin{corollary}[Degree]\label{cor:degree}
Put $o(\rho)=\#\{i:\rho_i\text{ odd}\}$ and
\[
 b_s(\rho)=\frac{2\sum_i(i-1)\rho_i+(-1)^{s+1}o(\rho)}4,\qquad
 A_s=b_s(\Lambda_s)-b_s(C_s).
\]
Then $\av(w)/a=A_s$ on a wall. In chamber $r$ it equals
$(r+1-x)A_r+(x-r)A_{r+1}$, including extrapolation in the last chamber.
\end{corollary}
\section{The two records}\label{sec:ends}

\subsection{A direct calculation on a wall}
For a group of equal parameters denote by $\rightd(y)$ the unique
distinguished involution in the right cell of $y$. In the signed
point convention of \cite[Theorem~1.5]{X} this is the unit on the
recording side. Write $\body_n$ for restriction of a signed affine
map to the first $n$ coordinates when it preserves the two blocks.
When using scaled points one must first recover the signed affine
map in its own rank.

\begin{theorem}[Deletion of the added block]\label{th:deletion}
At $x=s\in\Z_{>0}$ the two distinguished involutions of $w\in U$ are
\begin{equation}\label{eq:deletion}
 \boxed{\quad
 \mathsf d_{R,s}(w)=\body_n\rightd\bigl(y_s(w)\bigr),\qquad
 \mathsf d_{L,s}(w)=\body_n\rightd\bigl(y_s(w^{-1})\bigr).
 \quad}
\end{equation}
In both readings the enlarged distinguished involution preserves the
two blocks and has zero translation in the last $d_s$ coordinates.
\end{theorem}

This assertion also holds beyond $s_{\max}$. To obtain the uniform
bound of Theorem~\ref{th:cost} we use the chamber rule there.
For $s=2$ the enlarged group is $D_{n+1}$ in affine type. One adds
a single coordinate and, if necessary, changes its sign. For
$s=3$ the enlarged group is of type $B$ and the added permutation is
$21$. The proof in Section~\ref{sec:transfer} explains why one may
delete the last block without requiring its permutation to stay fixed.

\subsection{Row exchanges}
In an ordinary tabloid record a row by the increasing list of its
letters. Here is the exchange of consecutive rows $A,B$.
In the sorted union give an opening parenthesis to a letter of $A$
and a closing one to a letter of $B$. Cancel matched parentheses.
If $u$ closings followed by $v$ openings are left, replace them by
$v$ closings followed by $u$ openings on these same letters. All
matched letters keep their rows. The row lengths are exchanged,
and the operation is involutive. Record the number $\min(u,v)$
even at equal sizes. Sorting a list of rows means stable sorting by
decreasing length using these exchanges. For definiteness insert the
rows successively from left to right in the list of rows.

We recall the energy convention of \cite[\S\S2--4]{X}. On an ordinary
tabloid $T$ the local charge $c(T)$ starts at zero in each group of
equal lengths. Increment it by the recorded number for each
consecutive pair of equal rows of the original tabloid. To compute
$\Ev T$, reverse the row list, replace each letter $j$ by $N+1-j$,
and put a counter zero on each row. Exchange the first row down to
the bottom, then the first row down to the penultimate position, and
so on. In this procedure exchange at ties as well. With recorded
number $k$ replace the two counters $u,v$ by $(v+k,u-k)$. Write
$\kappa(T)$ for the negatives of the final counters. The vector
\begin{equation}\label{eq:Delta}
        \Delta(T)=\kappa(T)-c(T)-c(\Ev T)
\end{equation}
is constant on each group of equal lengths. We use the current
alphabet size for $N$.

\subsection{Reading the chamber from one ordinary window}
Here is the direct alternative to the three lists in
Algorithm~\ref{alg:profile}. For each distinct length $l$ of
$\tau$ let $M_l$ be its multiplicity and $i$ its first row index.
Write $\Delta_l(T)=\Delta_i(T)$, using a length subscript from now on.
Define
\begin{equation}\label{eq:bit}
       \chi_l(T)=(i-1+\Delta_l(T))\bmod2,\qquad
       S=\begin{cases} r+1,&l\equiv r\bmod2,\\
                         r,&l\not\equiv r\bmod2 .
         \end{cases}
\end{equation}
Use the diagram $\lambda$ for $S=r+1$ and $\mu$ for $S=r$.
The two places at length $l$ on its abacus are
\[
                 j=(l-1-S)/2,\qquad j'=-1-S-j .
\]
We record occupancy at $j$ by $p_l$ and \emph{vacancy} at $j'$
by $q_l$. This distinction is useful at an even multiplicity.

\begin{algorithm}[The middle pair]\label{alg:one}
Read $(P,Q,\gamma)$ of \eqref{eq:ordinarywindow} one length
at a time. If $M_l$ is odd, set
\[
       p_l=(\chi_l(Q)+S-r)\bmod 2,\qquad q_l=1-p_l .
\]
If $M_l>0$ is even, let $c=i+M_l/2$. The two middle weights
are in \emph{contact} if they agree. Set
\[
        p_l=q_l=\chi_l(Q)\,\ind{\gamma_{c-1}=\gamma_c}.
\]
An absent length uses $(0,0)$. Put
$m_l(\nu)=(M_l-p_l-q_l)/2$. For an odd shift $S$ put a bead
at the fixed place $-(S+1)/2$ precisely when
\[
           (S+1)/2-\sum_{l-1\equiv S\bmod 2}(p_l-q_l)=1 .
\]
For an even shift the sum is $S/2$ and there is no fixed place.
The formulae follow by comparing the total charge with that of
the empty diagram. The two rows of beads give $\lambda,\mu$.
\end{algorithm}

\begin{theorem}[Single-window rule]\label{th:one}
Algorithm~\ref{alg:one} gives exactly the ordered profile of
Algorithm~\ref{alg:profile}. At an odd multiplicity or a contact
the two bits of $P,Q$ agree. In each group put
\[
  d_l=\Delta_l(P)-\Delta_l(Q),\qquad e_l=p_l+q_l,\qquad
  k_l=m_l(\nu).
\]
The weight is of the form
\begin{equation}\label{eq:symmetric}
 \begin{split}
       \gamma_l&=\tfrac12d_l\one+
                (b_l,0^{e_l},-\rev b_l),\\
       b_l&=\eta_l+
          \ind{e_l=0}\tfrac{\chi_l(P)+\chi_l(Q)}2\one ,
           \qquad
       \eta_{l,1}\ge\cdots\ge\eta_{l,k_l}\ge0 ,
 \end{split}
\end{equation}
with integral $\eta_l$. Here $\one$ in a vector denotes the
constant vector of ones of the required length.
For a fixed occurring pair and profile in $W$, the $\eta_l$
are arbitrary and independent. On $U$ there is just one
translation parity test, given in Section~\ref{sec:inverse}.
\end{theorem}

Consequently only one ordinary insertion on the original input
is needed in a chamber. No signed shape computation is needed to
recover the two diagrams, the free rows or the free weights.
The computation on each end below still uses ordinary insertion
on a reference and ordinary reverse insertion.

\subsection{Removing the free rows}
Take either $T=Q$ or $T=P$ of \eqref{eq:ordinarywindow}. Write
$\nu=(\nu_1,\ldots,\nu_f)$ and delete \emph{two} copies of each of
its parts from $\tau$, leaving $\tau^0$.
Reverse the exchanges which sort the length list
\begin{equation}\label{eq:undo}
                (\nu_1,\ldots,\nu_f,\tau^0,\nu_f,\ldots,\nu_1).
\end{equation}
The resulting rows are $A_1,\ldots,A_f$, a middle tabloid, and
$\bar A_f,\ldots,\bar A_1$, where $\bar A=\{N+1-j:j\in A\}$.
The outside rows avoid the added middle letters of
\eqref{eq:ordinarywindow}. Save the following ordered list of signed
sets, with signs on the actual coordinate positions,
\begin{equation}\label{eq:arms}
 g_i=\{-j:j\in A_i,\ j\le n\}\sqcup
       \{N+1-j:j\in A_i,\ j>n\}.
\end{equation}
Standardize the remaining alphabet in increasing order, obtaining
$T^0$. The residual rank is $k=n-|\nu|$. The core remains $\delta_r$
even if $r>2k$. When $k=0$ the list of signed sets is the entire
one-sided record. Thus there is no recursive call to a different
chamber.

\subsection{A reference in rank \texorpdfstring{$k$}{k}}\label{ss:ref}
Use only the assigned pair $(\lambda,\mu)$, of total size $k>0$.
For a site $i\in\Z$ put
\begin{equation}\label{eq:slots}
 l_i=|2i+r+3/2|-1/2,\qquad
 m_i=
 \begin{cases}
 D(i),&2i+r+1\ge0,\\
 2-D(i),&2i+r+1<0 .
 \end{cases}
\end{equation}
In this formula $m_i$ is a number of places at a site.
Read sites with $m_i>0$ by decreasing $l_i$. There are finitely
many. At a single put $H=+$ if $i\in D_\lambda$ and $H=-$ otherwise.
At a double take signs $+,-$ in that order.
Let $t$ count the singles still to be read, including the present
one if single. At the current site $i$ with $l=l_i$ append $m_i$
rows to each of two partitions $A,B$. For $u=1,\ldots,m_i$ append
\begin{equation}\label{eq:AB}
    t-\ind{m_i=1,\ H=-}\ \text{ to } A,\qquad
    l+2-t-u\ \text{ to } B .
\end{equation}
Keep terminal zeros during the construction.
Mark the box $(j,t)$ on the $A$ side of each single row $j$.
It may be addable. The $2$-cores are $\varnothing,\delta_r$,
respectively. Set
\[
              k_0=|A|/2,\qquad k_1=(|B|-|\delta_r|)/2 .
\]
Then $k_0+k_1=k$. In the auxiliary group of rank $k$ omit $r_{k_0}$
and use the product of the two finite signed groups on the first
$k_0$ and last $k_1$ positions. Call this parabolic $W_I$.

In a finite block, number the coordinates from its mirror outwards.
For a signed coordinate list $v=(v_1,\ldots,v_e)$ in that order and
core rank $q$ the finite window is
\begin{equation}\label{eq:finitewindow}
       (-v_e,\ldots,-v_1,\ p(1,2,\ldots,q),\ v_1,\ldots,v_e),
\end{equation}
where the middle permutation uses its own alphabet between the
negative and positive letters. Standardize before using ordinary RSK.
At the half-integer mirror use the coordinates $1/2-X_i$.
At the integral mirror use $X_k,\ldots,X_{k_0+1}$.
In particular in a finite element the first block has translation
one exactly at its negative outputs.

Here is one explicit choice of a reference involution $z$.
For each of $A,B$ remove rim dominoes down to the core, each time
taking the topmost permissible row, and restore them in reverse order.
Start with the ordinary recording tableau of the core permutation
$p(1,\ldots,q)$ for $q=0,r$, respectively. On adding a domino,
reverse-slide a new least letter from its inner box to the northwest
corner, moving the larger north or west neighbour into the hole.
Put the new largest letter in the outer box. Standardize the final
tableau. Use this same tableau on both sides of finite inverse RSK
and remove the marked core as in \eqref{eq:finitewindow}.
The two resulting involutions give $z\in W_I$. Write $U_*$ for
either ordinary tabloid of $\widehat z_r$. This construction is the
fixed-core version of \cite[\S10]{X}, using
\cite[Theorem~3.3 and its proof]{BGIL}.

\subsection{The map on a single record}
\begin{algorithm}[One chamber end]\label{alg:read}
After \eqref{eq:undo}--\eqref{eq:AB}, if $k>0$ compute
\begin{equation}\label{eq:substitute}
     \widehat y_r=\RS^{-1}
       \left(U_*,T^0,\frac{\Delta(U_*)-\Delta(T^0)}2\right).
\end{equation}
The vector is integral and the result is of the form
\eqref{eq:ordinarywindow}. Remove the padding. In the auxiliary
group write $y=t u$ with $t$ shortest in $yW_I$ and $u\in W_I$.
Keep $t$ and the two finite recording tableaux of $u$, with the
following normalization on the first factor.
\begin{enumerate}
\item Convert its ordinary record to a rank-zero domino tableau by
reversing the two-letter additions above. Remove the greatest letter
and slide out the least letter, moving the smaller east or south
neighbour. The two removed positions form the last domino.
\item Join the marked sites of $A$ by the open paths described below.
Move through the paths necessary to occupy the odd-numbered sites and
vacate the even-numbered ones, numbering the singles from top to
bottom starting at one. Retain all closed cycles unchanged.
\end{enumerate}
Write $D_0$ for this normalized tableau and $T_1$ for the ordinary
record of the positive factor, including its core. The record of the
chosen end is
\[
                         (g,t,D_0,T_1).
\]
Use $T=Q$ for $\rh_x$ and $T=P$ for $\lh_x$. If $p=0$ and $\nu$ is
empty, the colour in Theorem~\ref{th:shapes} is $\partial t$.
\end{algorithm}

For the coset calculation take the point $y^{-1}p_0$, where
$p_0=(k,\ldots,1)/(2k+1)$. In the first block sort the absolute
distances from $1/2$ increasingly and put the entries below $1/2$.
In the last block sort the absolute values decreasingly and make
them positive. The acting parabolic element is $u$, since $u y^{-1}p_0$
lies in the positive chamber for $W_I$. Hence $t=y u^{-1}$.
This calculation avoids expanding $y$ in generators.

For clarity we recall the open paths of \cite[Algorithm~10.1 and
Lemma~53.2]{X}, at the zero end. A fixed square $(i,j)$ has
$i+j$ even. Let $d$ be its domino label. Compare with the labels
of the fixed squares on the two diagonals to obtain two possible
partners,
\[
 \begin{cases}
 (i-1,j)&d<D(i-1,j+1),\\
 (i,j+1)&\text{otherwise},
 \end{cases}
 \qquad
 \begin{cases}
 (i,j-1)&d<D(i+1,j-1),\\
 (i+1,j)&\text{otherwise}.
 \end{cases}
\]
Here $D(i,j)$ denotes a tableau label only in this display.
Put zero at a nonpositive coordinate and $+\infty$ at other missing
squares. Join the two partners by an edge labelled $d$. Exactly one
is currently used by that domino. The open paths pair the marked
sites noncrossingly, one occupied and one vacant. Each pair has one
odd and one even index. To move through a path change the partner
of every label on it to the other partner, simultaneously.

The distinction between the two uses of ordinary insertion is
important. In \eqref{eq:ordinarywindow} the two ordered diagrams
can change within a cell. In \eqref{eq:substitute} the opposite
tableau depends on those diagrams. Only after the finite
normalization do we compare outputs across different assignments.

For example, two inputs in the same two-sided cell can have
different row lengths in their ordinary recording tabloids.
Test equality of the signed lists $g$ first. If $k>0$, compare
the two shortest representatives in signed coordinates and
the entries of $D_0$ and $T_1$. No comparison
of the intermediate shapes $A$ is required. Section~\ref{sec:examples}
illustrates this phenomenon with $0$ and $02$ in rank three.

\newpage
\subsection{A procedure without precomputed data}\label{ss:nolist}
\begin{algorithm}[Direct cell tests]\label{alg:nolist}
Use only ordinary periodic insertion and its inverse, finite
RSK, row exchanges, domino slides and arithmetic on the input.
\begin{enumerate}
\item Set $r$ equal to the chamber index, or to $s$ at a wall.
Use \eqref{eq:ordinarywindow} and Algorithm~\ref{alg:one} to
obtain $D,\nu$ and the assignment. An abacus occupies
every site below $-n$ and no site at or above $n$, so it suffices
to store the changes on $[-n,n-1]$.
\item In a chamber use $(D,\nu)$. On a wall evaluate
\eqref{eq:fold} for $1\le l\le 2n+s-1$ to obtain $\Lambda_s$.
In a chamber split exactly when $\nu$ is empty and $D$ has
no singles. On a wall split exactly when there are
$\lfloor s/2\rfloor$ distinct lengths, each of multiplicity two
and congruent to $s+1$ modulo two.
If unsplit this completes the two-sided calculation.
\item If split, in the chosen chamber $D_\lambda=D_\mu$ and
$\nu=\varnothing$. Remove dominoes from $\tau=\sh Q$ down to
$\delta_r$ and restore them by the reverse slides in
Section~\ref{ss:ref}. Let $U_*$ be the resulting standard
tableau. Put $N=2n+|\delta_r|$. The entire colour test is
\begin{equation}\label{eq:fastcolour}
 z=\RS^{-1}\bigl(U_*,Q,-\Delta(Q)/2\bigr),\qquad
 \mathrm{colour}=
    \sum_{j=N-n+1}^N \left\lfloor\frac{z(j)-1}{N}\right\rfloor
       \pmod 2 .
\end{equation}
\item For a one-sided test in a chamber use
Algorithm~\ref{alg:read} on the requested end. At $s$ form
$y_s(w)$ by \eqref{eq:wallwindow}, and insert its ordinary
window with empty core. Write the two tabloids as $P',Q'$.
Use the procedure of Appendix~\ref{sec:unitroutine} with
$\Lambda_s,Q'$ for the right record, or $\Lambda_s,P'$ for the
left record, then delete the added coordinates. For the
rank-three orthogonal lift use the period-four calculation of
Section~\ref{ss:signed}.
\end{enumerate}
\end{algorithm}

For the bound in the second step the signed box levels have
absolute value at most $s+2n-2$. Neither the strings nor the
background exceed it. In the third step the absence of singles
gives $A=\varnothing$ and $B=\tau$ in \eqref{eq:AB}.
The reference therefore has just the positive block and
$\Delta(U_*)=0$ since it is standard. In particular the
halves in \eqref{eq:fastcolour} are integral by
\eqref{eq:substitute}. The last $n$ letters of $z=\widehat y_r$
give the translation coordinates of $y$ in reverse order by
the floors displayed above. The finite factor in $y=t u$
fixes the origin, so $\partial y=\partial t$. This reads the colour without factoring the
reference word or listing the coloured shapes.
The split wall case uses the unique uncoloured incident label,
as proved in Section~\ref{sec:wall}. For $s>0$ the two readings
in the last step use a single enlarged word, since
$y_s(w^{-1})=y_s(w)^{-1}$ by Proposition~\ref{prop:wallinverse}.

The finite tableaux that occur here are outputs of insertion
or of explicit slides on diagrams built from $w$. In particular
the procedure never runs through the assignments of the singles,
the possible matchings, or the elements of a finite Weyl group.
The spectral projections in the proof are not algorithmic inputs.
\section{Heights and projected products}\label{sec:heights}

We give the algebraic facts used in the proof. The same height
can occur in several representations. We shall keep all of them
when testing a coordinate.

\subsection{Leading matrices}
Work on a rational ray, rescaling to integral weights. Take
$N_w$ in the normalized standard basis, with
\[
 N_i^2=1+(v^{L_i}-v^{-L_i})N_i,\qquad
 C_i=N_i+v^{-L_i}\quad(L_i>0).
\]
The canonical basis has strictly negative lower terms. At a zero
node take $C_i=N_i$. When $c=0$ we have the crossed product of the
algebra of $U$ by the fork involution $r_0$,
as in \cite[\S6.6]{TA}. Moving all zero letters to one end gives
the two bases of the crossed product, by the bar involution and
triangularity. The rows are the sets $D\langle r_0\rangle$ for
rows $D$ of $U$, and the columns are $\langle r_0\rangle D'$ for
columns $D'$ of $U$. Two-sided cells combine the fork orbits of
two-sided cells of $U$. These assertions follow by moving the zero
letter past each canonical product. With both ends zero the same
description uses the two sign changes and the affine group of
type $D$ in rank at least two. In particular, intersection of
a row with the pure subgroup is one pure row. In the auxiliary
rank-one case with both weights zero, the algebra is the group
algebra of the infinite dihedral group, with one height and one
row. Only the constant height projector is needed there.

Let $J$ have basis $t_w$, involution $t_w^*=t_{w^{-1}}$ and product
given by the coefficient in degree $\av(z)$ at $C_z$ in $C_xC_y$.
We use the consequences of P1--P15 in \cite[Chapters 14 and 18]{Lus}.
The signed units $p_i=n_i t_{d_i}$, $n_i=\pm1$, at distinguished
involutions are mutually orthogonal. Left multiplication by $p_i$
keeps just the symbols of row $i$. Right multiplication keeps
the corresponding column. The trace on $J$ gives
$\langle t_x,t_y\rangle=\Tr_J(t_xt_y^*)=\ind{x=y}$.
These descriptions apply to the crossed products, with the units
of the pure group. By P4, P9 and P10, a two-sided cell is a connected
component for the relation generated by rows and columns.
Indeed a returning path has constant $\av$ and each of its steps
is a one-sided equivalence.

Put $y=c/a$, $S_+=x+y$, $S_-=x-y$, using $x\ge y\ge0$.
Besides the line $y=0$ we need the open triangle
\begin{equation}\label{eq:triangle}
                 r<S_-<S_+<r+1
\end{equation}
and its vertices. The vertex $O$ is $(S_+,S_-)=(r+1,r)$.
For a triple $\sigma=(\lambda,\mu,\nu)$ of total size $n$ the compact
inducing list in the Bernstein torus is
\begin{equation}\label{eq:list}
 \bigl\{\epsilon v^{a(S_\epsilon+2\ct(\square))}:
       \square\in\rho_\epsilon,\ \epsilon=\pm1\bigr\}
   \ \sqcup\
 \bigsqcup_{i=1}^{\ell(\nu)}
      \bigl\{z_i v^{aj}:j\in\wt(\nu_i)\bigr\},
 \qquad \rho_+=\lambda,\quad\rho_-=\mu ,
\end{equation}
with independent $|z_i|=1$. We use $\epsilon$ both for the sign
and for its index. The \emph{height} $H$ is the decreasing list
of absolute exponents divided by $a$. Its spectral degree is
\begin{equation}\label{eq:energy}
 \frac{A(H)}a=
 \frac12\sum_{i,\epsilon}\pos{S_\epsilon-H_i}
 +\sum_{i<j}\bigl(g(H_i-H_j)+g(H_i+H_j)\bigr),
 \qquad g(t)=\pos{1-|t|/2}.
\end{equation}

We spell out the list at singular parameters, since deleting a
vanishing discrete series in the wrong place would change the
wall argument. When $S_\epsilon=S$ is an integer and $l-1\equiv S\bmod2$,
put
\begin{equation}\label{eq:marks}
 j=(l-1-S)/2,\quad j'=-1-S-j,\qquad
 p_l^\epsilon=\ind{j\in D_{\rho_\epsilon}},\qquad
 q_l^\epsilon=\ind{j'\notin D_{\rho_\epsilon}} .
\end{equation}
Both entries equal to one will be called a double mark for this
sign. For the full signed lattice the actual compact families
up to association are the lists \eqref{eq:list} with \emph{no}
double mark for either sign. For nonintegral shifts there is
no restriction at that sign.

Here are the input and calculation. Use the signed root datum with
lattice $\Z^n$ in \cite[Theorem~1.1 and \S4.2.1]{CO}. In their
notation $v_0=v^c$, $v_1=v^a$, $v_2=v^b$ and $m_\pm=S_\pm/2$.
Use $(\mu,\lambda^t)$ in the residual point following (22) there
and invert the positive coordinates. A signed discrete series
occurs for each pair whose generic formal degree survives.
The dependence is continuous wherever this degree does not vanish.
The other Levi factors are general linear sign strings with the
full twist parameter. This gives \eqref{eq:list} by parabolic
induction, as in \cite[Theorem~4.43]{Opdam}. The possible permutation
and inversion of equal strings are already taken into account.
The degree calculation is \cite[(3.2)--(3.3), \S6.6]{TA} in these
coordinates. In fact each pair root gives one of the tents in
\eqref{eq:energy}, and the two factors on the axis have thresholds
$b+c,b-c$. An omitted residual factor has degree zero.

For the survival test use the primed product of \cite[(40)]{OS}
and \cite[(21)--(22)]{CO}. Before the specialization omit the
identically zero factors. Up to the monomial prefactor and harmless
signs the axis and pair factors at a coordinate $T$ and a pair
argument $Z=T_i/T_j,T_iT_j$ are
\[
 \prod_{\delta=\pm1}
 \frac{1-T^{2\delta}}
      {(1-v^{-aS_+}T^\delta)(1+v^{-aS_-}T^\delta)},
 \qquad
 \prod_{\delta=\pm1}\frac{1-Z^\delta}{1-v^{-2a}Z^\delta}.
\]
Fix a sign and put $b_i=\#\{\square:\ct(\square)=i\}$ in its diagram.
At $S\in\Z_{\ge0}$ the new zero order is
\[
 2\ind{2\mid S}b_{-\lfloor S/2\rfloor}-b_{-S}
 +\sum_{\square<\square'}
 \bigl(2\ind{S+i+i'=0}-\ind{|S+i+i'|=1}\bigr)
\]
with $i,i'$ the two contents and the sum over unordered distinct
boxes. Opposite signs give no zeros. This equals the number of
double marks. Indeed set $a_i=b_i-b_{i+1}$ and
$T_0=\sum_{i+j=-S-1}a_i a_j$. Doubling the displayed expression,
including the correction for equal boxes, gives
\[
 b_{-\lfloor S/2\rfloor}+b_{-\lceil S/2\rceil}-2b_{-S}-T_0 .
\]
On the other hand sum $2(a_i+\ind{i<0})(-a_j)$ over $i>j$,
$i+j=-S-1$. This counts the marks by \eqref{eq:bead}. The part
with $i<0$ telescopes and at a fixed point $a_i^2=-a_i$,
giving the same formula. This also works at $S=0$. Moving the
bead at $j$ of a double mark to $j'$ removes contents $j'+1,\ldots,j$.
Replacing them by one free string of length $l$ preserves the
height. Thus every limiting height is represented on the wall.

\subsection{The trace weights that we need}
Write $\pi_{\sigma,v,z}$ for the full induction with compact
coset bases, and $d\mu_{\sigma,v}$ for the Plancherel measure
with ordinary matrix trace. We use \cite[Lemmas~3.1--3.2,
Propositions~3.7--3.8]{TA}, in particular the coefficientwise limits
\begin{equation}\label{eq:f}
 f_\sigma(t_w;z)=\lim_{v\to\infty}v^{-A(H)}\pi_{\sigma,v,z}(N_w),
 \qquad
 d\mu_\sigma^0=\lim_{v\to\infty}v^{2A(H)}d\mu_{\sigma,v}.
\end{equation}
They give an isometry, with the sum over the actual lists,
\begin{equation}\label{eq:norm}
    \langle t_x,t_y\rangle=
       \sum_\sigma\int\Tr\bigl(f_\sigma(t_x;z)
                                      f_\sigma(t_y;z)^*\bigr)d\mu_\sigma^0 .
\end{equation}
The matrices are Laurent polynomials in the twists. The limiting
measures are absolutely continuous with respect to Haar measure on
the respective tori and have full support. At a zero label these
statements follow from the same compact induction and root product,
or from the finite extension as in \cite[\S\S6.6, 9]{TA}. In more
detail, the signed discrete representations admit algebraic
unitary frames on a fixed ray, by the central quotient and the
strict discrete-series weight inequalities. Induction uses a common
orthonormal coset basis independent of the twists. Each entry has
bounded Laurent support for a fixed word. The root product, after
cancellation, has a positive leading density off a finite union of
subtori, with uniform convergence on the compact torus as in
\cite[\S3.1--3.2]{TA}. The Plancherel norm one of $N_w$ excludes
any positive power in its normalized matrix on an open set. This
proves the limits and the isometry also in the extended convention.
One may use rational powers of $v$ throughout.

\begin{lemma}\label{lem:mass}
For the open triangle the measure in \eqref{eq:norm} on a list is
$d\omega_\nu$, the Weyl probability measure of
$\prod_l\mathrm{Sp}_{2m_l(\nu)}$. For $c=0$, $x$ nonintegral, it
is $2^{-p}d\omega_\nu$, with $2p$ singles in $D$. This includes the
case of no free strings.
\end{lemma}
\begin{proof}
In the signed discrete block the constant of
\cite[(22)]{CO} is one. In the open triangle all remaining factors
have leading absolute coefficient one. At $c=0$ let $b_i,e_i$ count
the two sets of contents. Each content zero contributes an
opposite-sign denominator two. Equal and adjacent contents across
the signs contribute respectively four in the numerator and two
in the denominator. No other stationary factor contributes a power
of two. Its exponent is
\[
  -b_0-e_0+\sum_i(b_i-b_{i+1})(e_i-e_{i+1})=-p .
\]
Indeed the two difference vectors have squared lengths $2b_0,2e_0$
and their squared distance is $2p$, by \eqref{eq:bead}.

Use the full general linear lattice on each string.
In the semisimple quotient by the common translation the reciprocal
squared norm of the sign character has leading constant $1/l$,
since there are $l$ elements of length zero. The $l$ twists on this
quotient are absorbed by the one full string variable. Equivalently
one sums over the semisimple labels before dividing by the based
normalizer as in \cite[(4.96)--(4.98)]{Opdam}. The remaining divisor
is $\prod_l2^{m_l(\nu)}m_l(\nu)!$.

For strings of lengths $l,l'$ the number of ordered pairs of
levels with difference zero minus the number with difference two
is $\ind{l=l'}$. The same holds for sums. Within one string,
unordered distinct pairs of sum zero minus those of sum two
give one for even $l$ and zero for odd $l$. These statements follow
by intersecting the two arithmetic progressions. For odd $l$ the
central level supplies the missing axis factor.
The surviving factors are therefore
\[
  \prod_{l}\prod_{\substack{i<j\\\nu_i=\nu_j=l}}
        |1-z_i/z_j|^2|1-z_i z_j|^2\ \prod_i|1-z_i^2|^2 .
\]
There are no stationary interactions with the signed block, whose
levels are nonintegral. The Weyl integral formula proves the result.
\end{proof}

\subsection{The projection on standard vectors}
We give details of the comparisons needed below, following
\cite[\S3]{TA} and \cite[\S\S36--39]{X}. Let $\theta_\xi$ denote the
Bernstein element given by the difference of two dominant translations.
For any prescribed gap $M$ there is an integral central Laurent
expression $Q_H$ whose scalar on the compact lists is the indicator
of $H$ up to $O(v^{-M})$. In forming its factors use exponents
$R=aH$. Order the distinct real orbits by decreasing Euclidean norm.
For $R\ne0$ let $\xi_R$ be a sufficiently divisible large positive
multiple of $R$. Set
\begin{equation}\label{eq:cutoff}
    B_R=\prod_{\eta\in B_n\xi_R}(1-v^{-R\cdot\xi_R}\theta_\eta),
    \qquad Q_H=(1-B_R)\prod_{R'\ {\rm earlier}} B_{R'} .
\end{equation}
Use $B_0=0$. One aligned monomial is exactly one after normalization,
since the signs disappear with even multiples and each string has
sum of levels zero. On later orbits the normalized terms are small
by strict Cauchy--Schwarz. The earlier products vanish exactly on
their own orbits. The same construction uses ordinary permutation
orbits in the general linear case.

\begin{proposition}\label{prop:projection}
Each $w$ has a unique height $H(w)$, and $\av(w)=A(H(w))$.
With $\CT$ denoting the constant coefficient at infinity, the
following are identities in standard coordinates, read as symbols
in the last two cases, for sufficiently large gaps,
\begin{align}
 \CT(Q_HN_w)&=\ind{H(w)=H}N_w,\label{eq:indicator}\\
 \CT(v^{A(H)}Q_H)&=e_H,\qquad
 \CT(v^{-A(H)}Q_HN_xN_y)=e_H t_xt_y .\label{eq:product}
\end{align}
Here $e_H$ is the sum of the signed units at height $H$.
The leading maps in \eqref{eq:f} are star homomorphisms supported
on their own height. Each height is a union of two-sided cells.
\end{proposition}
\begin{proof}
The regular operator of $Q_H$ is close in norm to the true
spectral projection by Plancherel. It has a finite Laurent
expansion in bounded coefficient operators, since each generator
acts by a permutation plus a scalar multiple of a descent projection.
Its limit is an integral orthogonal projection and is diagonal.
Indeed the squared norm of a column equals its diagonal entry.
This gives \eqref{eq:indicator}, with each listed height attained,
and the corresponding assertion on the support of $f_\sigma$.

In the normalized matrix fields, the last two expressions in
\eqref{eq:product} have limits the identity on that height and
the matrix product there, respectively. All other fields tend
to zero on choosing the gap larger than the fixed degree bounds.
The Plancherel norm gives boundedness in the standard basis, and
the output on each fixed input has finite support independent of
$v$. Hence these limits are represented by the constant coefficients,
and \eqref{eq:norm} is injective on the resulting algebra. The
same holds in canonical coordinates since the basis change has
identity constant term and no positive powers.

For $H(w)=H$, choose a distinguished $d$ for which $[C_w]C_w C_d$
has degree $\av(w)$. Replacing $C_w$ in the first input by $Q_H C_w$
preserves this coefficient in degree $\av(w)$ by the output bound
defining $\av(w)$. Thus $\av(w)\le A(H)$. Conversely every coefficient
at $C_w$ of $(Q_H C_y)C_z$ has degree at most $\av(w)$, and the
projected matrix algebra has a unit, so some such coefficient is
nonzero in degree $A(H)$. This proves equality. In computing
$[C_w]Q_H(C_xC_y)$, higher $\av$ levels cannot return to $w$ by
P4 and lower levels have smaller degree. At the given level the
constant action is the coordinate projection already found.
This identifies the product with the original leading product.
The unit has finite support. Finally P15 makes ordinary left
and right multiplication on a degree section commute with the
opposite leading action, hence preserve the summands $e_HJ$.
A returning path stays on that degree section, proving the cell
assertion.
\end{proof}

For ordinary affine type $A$ we use the same assertion with the full
general linear lattice and the ordinary shape $\tau$. The exponent
list is $\wt(\tau)$ and its degree is $n(\tau)=\sum_i(i-1)\tau_i$.
Here is one way to pin down the partition on the ordinary
side. In the general linear Plancherel formula the compact lists
are the strings of a partition. For blocks of lengths $\tau_i$
take a translation with widely separated block levels. Apply
Lemma~\ref{lem:column} below to a height projector on the identity
column and evaluate on the sign character of each block. The
identity vector evaluates to one and all Levi standard vectors
are bounded in this evaluation. Hence \eqref{eq:indicator} puts
this translation at the height of the chosen strings.
Its ordinary shape is $\tau$ by \cite[Theorem~33.3]{X}.
The type $A$ cell theorem \cite{Shi,CPY,KP} and constancy on
cells give the assertion. For equal signed groups the list
is $H(\wt(\Lambda))$ by \cite[Theorem~37.1]{X}, dividing its
exponents by the common interior weight.

In signed ranks below the stable range we use the natural low-rank identifications. In rank three
$D_3$ gives the exterior square described above, in rank two $D_2$
uses the tensor of the two natural $A_1$ representations, and in rank
one with both labels zero the height is zero. With a single positive
end in rank one, the pure group is infinite dihedral with equal
weights. The two shapes are $(2)$ at the identity row of the pure
group and $(1,1)$ otherwise. Empty blocks have the one-dimensional
trivial algebra.

\subsection{Variation on a triangle}
On \eqref{eq:triangle} the absolute box levels are nonintegral.
The two progressions are distinct up to sign. Equality of heights
therefore means equality of ordered profiles, by \eqref{eq:bead}.
An absolute string list determines its parts by successive level
differences. At $y=0$, $r<x<r+1$, the two progressions coincide,
and equality means equality of $(D,\nu)$.

Inside either region the sorted levels and \eqref{eq:energy} are
linear in the parameters. For the ordering, equality of two box
levels up to sign requires an integral shift or an integral $x$ or
$y$, unless it holds identically. A comparison with a string level
requires an integral shift. The same tests with the levels changed
by two cover the breaks of the tents. The absolute levels of the
strings stay fixed.

A word keeps its label throughout each of these open regions.
Moreover at a vertex or edge its height is the limiting sorted
list. To see this group together all branches having the same
limiting height. Use the directions of \eqref{eq:cutoff} at the
limit. Within each $B_R$ include a factor for every possible
aligned exponent $R'(x,y)\cdot\xi_R$ of that group in place of
$R\cdot\xi_R$. Each is linear. The aligned exponent is constant
on tied coordinates of the exposing direction in the sense that
permuting those coordinates has no effect. Its monomial still
kills the free twists, by pairing opposite levels within each
string. At a zero coordinate of the direction no choice of sign
is needed. Strict gaps persist locally.

For the boundary assertion one needs a neighbourhood on both
sides. Use the same list of signed contents on the neighbouring
regions. When a shift changes sign, transposing its diagram and
inverting that block continues the list. A negative end weight
is transported by negating the corresponding standard generator.
The regular norm bounds for fixed numerical $v$ pass to the
boundary by continuity. In any fixed standard coefficient collect
identical affine powers first. Boundedness on an open neighbourhood
forces each remaining exponent to be nonpositive, by testing
rational points off the finitely many equality loci. Such an
exponent can vanish at an interior point only if identically zero.
This proves the grouped assertion. In the interior apply the
same reasoning to both scaled expressions in \eqref{eq:product}.
Thus the height projections, original products and units are
constant on each open region. The same argument works through a
boundary for a group with one continuing label and one linear
degree, using the grouped projector on that group alone.

For clarity about specialization, we first use rational points
sufficiently near the required face. The finite rational
arrangement of \cite[Theorem~5.13]{ZA} then gives the incident
containment on rows, columns and two-sided cells, also obtainable
by \cite[Theorem~4.3]{ZS} at the infinitesimal refinement.
The positive factors have the integral properties by \cite{TB,TA}.
At a zero end the crossed-product description above supplies the
corresponding reduction. Since every relative open rational
polyhedral facet contains a rational point, the constancies so
proved and the resulting cell formulae extend to real parameters.
One may also interpret all the comparisons in a totally ordered
abelian group, using signs of linear forms and the ordered version
of the same theorem.
\section{The added parabolic in characteristic two}\label{sec:centralizer}

The elementary folding of the ordinary diagram accounts for
$r=0,1$. A nontrivial staircase requires a finite representation
on the added positions. We give the quotient construction, including
its quadratic relations. For the usual fixed-point comparison see
\cite{BonFold}.

\subsection{Two normalizers}
Use $+$ for a large algebra and $-$ for the smaller one. For a
small element $w$ write $\tilde w$ for its image acting trivially
on the added positions. In group order the marked element is
$\tilde w p$. There are two settings.
\begin{enumerate}
\item In the signed setting the large group is $W$ of rank $n+d_s$
with weights $(0,1,h)$, the parabolic $P$ is $B_{d_s}$ at the
integer mirror, and $p=p(L_s)$. The small weights are $(0,1,s)$.
\item In the ordinary setting use the full affine permutation
group of period $2n+d$, $d=|\delta_r|$, with equal weight one.
Here $P=\Sym_d$ on the middle positions and $p=p(\delta_r)$.
Take invariants under negative reversal $\iota$, which on windows
is $z_i\mapsto N+1-z_{N+1-i}$. The small weights are $(1,2,2r+1)$
in the order $(c,a,b)$.
\end{enumerate}

In either case the relevant shortest normalizing representatives
are precisely $\tilde w$. In the first case use the fixed subspace
of the signed parabolic. In the second case the normalizer for
$d\ge2$ preserves the middle positions, allowing a common
translation there. A fixed shortest representative has that
translation zero and the outside action is paired by $\iota$.
For $d=1$ the unique middle residue is fixed by reflection,
and for $d=0$ only the outside pairs occur. The same descriptions
hold for the corresponding finite groups.

The standard lifts centralize $\cH_P$. They multiply without
corrections along reduced words of the small group, using the
Coxeter length that counts zero nodes too. Indeed restrict the
large mirrors to the fixed subspace, discarding those containing
it. On the signed side a pair wall has multiplicity one, and
there are $2d_s$ additional mirrors over an integer coordinate
wall. On the ordinary side a pair wall has multiplicity two,
a half-integer end wall one and an integer end wall $2d+1$.
Counting the mirrors separating two alcoves proves additivity,
including additivity with $P$. This argument concerns lengths,
before the change in weights.

\subsection{The finite representation}
Take the following generic representation $E$ of $\cH_P$, in the
ordinary Tits convention for which a positive simple generator acts
by $v^{L_i}$ on the trivial representation. At a signed end the first
diagram uses the positive Murphy eigenvalues.
\[
\begin{array}{c|cc}
 & E & p\\ \hline
 \text{signed}&(\delta_m,\delta_{m+h-1})&p(L_s)\\
 \text{ordinary}&\delta_r&p(\delta_r)
\end{array}
\]
In the first line with $s=0$ take both diagrams empty.
Empty parabolics use $E=\one$. Write $s_E$ for the
Schur element of the standard trace, $\rho_E$ for a unitary
realization at $v>1$ and $b_0=\ell(p)$.

\begin{lemma}\label{lem:schur}
For both settings $\deg_v s_E=2b_0$. All the matrices $\rho_E(N_u)$
for $u\in P$ are $O(v^{b_0})$. The limit of
$v^{-b_0}\rho_E(C_p)$ is a nonzero projection in a compatible
limiting frame. On the signed side the order of $s_E$ at the prime
$(2)$ is $m$, strictly larger than the order of any Schur element of
a proper standard parabolic of $P$. On the ordinary side $s_E$ is a
unit at $(2,v-1)$.
\end{lemma}
\begin{proof}
The degree in the ordinary case is the usual hook formula, since
$\delta_r$ is self-transpose. All its hooks are odd, giving the last
assertion at $v=1$. For the signed case write
$\alpha=\delta_m$, $\beta=\delta_{m+h-1}$. In the cancellation-free
Schur product \cite[Theorem~3.2]{CJ} the mixed exponents in units of
two are $h_{ij}^{\alpha,\beta}+h$ and
$h_{ij}^{\beta,\alpha}-h$, with
$h_{ij}^{\alpha,\beta}=\alpha_i-i+\beta'_j-j+1$.
They are nonnegative on the indicated diagrams. The self-hook
contribution to half the degree is
$\sum_{\rho=\alpha,\beta}(n(\rho)+n(\rho^t))$, with overall
correction $-n(\alpha\sqcup\beta)$. The mixed sum is
\[
 \sum_{\rho=\alpha,\beta}(n(\rho^t)-n(\rho))
       +2\sum_j\alpha'_j\beta'_j+h(|\alpha|-|\beta|).
\]
Using self-transposition gives $\sum_i\binom{\alpha_i+\beta_i}{2}=b_0$.

For a general signed label $(\alpha,\beta)$ at charge $h$ use the
multiset $(D_\alpha+h)\sqcup D_\beta$. If there are $2u+h$ singles,
$u+h$ are in the first row. Read the singles in decreasing order,
and let $H$ be the running excess of the first row. A zero mixed
exponent for a first-row single occurs precisely when $H\ge h$
before that step. For a second-row single the condition is $H\le h$.
For example the first equality is
$\alpha_i-i+h=j-1-\beta'_j$ with $j\le\alpha_i$,
equivalently $i-1-\beta'_j\ge h$. Thus the number of such factors
is the number of steps increasing $|H-h|$, namely $u$. Each
contributes one factor two and all other factors have order zero.
The minimal size with these singles is $u(u+h)$, by filling doubles
below $-u$ and singles from $-u$ to $u+h-1$ and subtracting the
two empty rows. Our pair attains this minimum with $u=m$.
On a proper parabolic the signed block is smaller and all
symmetric group blocks have order zero.

Finite trace orthogonality bounds the squared matrix norm of
$\rho_E(N_u)$ by $s_E$. The trivial representation of the
permutation subgroup with longest element $p$ occurs in $E$.
For the signed pair distribute $\alpha_i$ and $\beta_i$ positions
in each block and use row symmetrizers, then deform. In both cases
$C_p$ is $c_p$ times the orthogonal projection onto this space,
where
\begin{equation}\label{eq:cp}
           c_p=\sum_{y\in P_p}v^{2\ell(y)-b_0}
                     =v^{b_0}(1+O(v^{-1})),
           \qquad C_p^2=c_p C_p
\end{equation}
and $P_p$ is the indicated permutation subgroup.
The limits exist in algebraic unitary frames, or by taking the
finite leading representation. This proves the assertion.
\end{proof}

\subsection{The coefficient map}
For $Y$ in the centralizer of $\cH_P$ write its standard projection
to $\tilde w P$ as $N_{\tilde w}B_w(Y)$.
This is a bimodule projection after removing $N_{\tilde w}$,
so $B_w(Y)$ is central in $\cH_P$. Write $b_w(Y)$ for its scalar
on $E$. For integral Laurent input the scalar is integral Laurent
by the finite regular characteristic polynomial and normality.
Indeed the finite algebras are split over the rational function
field, so the central eigenvalue is in that field.

\begin{proposition}\label{prop:quot}
On the integral centralizer, taking its fixed part in the ordinary
case, the rule
\begin{equation}\label{eq:quot}
              \barb(Y)=\sum_w\overline{b_w(Y)}\,N_w^-
\end{equation}
is a surjective algebra homomorphism after reduction modulo two,
with the small weights given above. Here the bar in this formula
denotes reduction and the sum uses only the stated representatives.
\end{proposition}

\begin{proof}[Proof in the signed case]
Localize at $(2)$. For a minimal double coset representative $x$
put $K=P\cap xPx^{-1}$. It is standard parabolic in $P$.
The commuting part on $PxP$ consists of sums
\[
     \sum_{u\in P^K}N_u D N_{u^{-1}},\qquad
     D=N_x B,\quad B\in\cH_P,\quad [D,\cH_K]=0 ,
\]
where $P^K$ uses shortest representatives of $P/K$. Indeed in
$\sum_u N_u N_x B_u$ the equations of commutation at a length
increase $iu\in P^K$ give $B_{iu}=B_u N_i$. Internal steps use
$iu=uj$ with $j\in K$. This proves the formula by induction.

Multiply this expression on the right by an arbitrary centralizing
element and project to $\tilde wP$. The result after removing the
prefix has the form $\sum_{u\in P^K}N_u A N_{u^{-1}}$ with $A$
commuting with $\cH_K$. Its scalar on $E$ is
\begin{equation}\label{eq:reltrace}
              \sum_{F\in\operatorname{Irr}\cH_K}
                  \frac{s_E}{s_F^K}\Tr(A_F)
\end{equation}
where $A_F$ acts on the multiplicity space in $E|_K$.
Indeed the full average using a pair of dual standard bases on
$\cH_P$ sends $M$ to $s_E\Tr(M)\id$. On the $F$-block the inner
average for $K$ multiplies an intertwiner by $s_F^K\dim F$.
Applying this separately to the blocks proves \eqref{eq:reltrace}.
The traces are integral at $(2)$ by the finite characteristic
polynomial, since they are rational sums of integral eigenvalues.
If $K\ne P$ the scalar vanishes modulo two by Lemma~\ref{lem:schur}.
The same argument applies on the left. On a normalizing coset a
coefficient with zero reduced scalar stays in the kernel under
multiplication, by the bimodule projection. The kernel is therefore
an ideal with the standard lifts as representatives of a basis
of the quotient.

For the last sign change put $T=S T' S$ where $S$ is the adjacent
standard swap and $T'$ is the sign change one place farther in.
Set $q=v-v^{-1}$, $q_h=v^h-v^{-h}$. The four-term braid gives
\[
                 T^2=S(T')^2 S+q T'ST'+q^2 T'T.
\]
The middle word is reduced and does not normalize the tail. Iterating,
the normalizing part is
\[
                1+T\left(q_h+q^2\sum_{j=1}^{d_s}T_j\right),
\]
where $T_j$ are the tail sign changes. In fact a term moving the
next coordinate out of its position has length increased by two
on conjugating by $S$ and cannot return to the normalizer. A term
fixing that coordinate commutes with $S$, and the sign-change
terms are exactly the ones retained in the recursion.

The $T_j$ are the Murphy operators, numbered from the mirror.
Their eigenvalues on a bipartition are $v^{h+2i}$ and $-v^{-h+2i}$
over the two lists of contents $i$ \cite{Mathas}. Modulo two the
multiset depends only on $(D_\alpha+h)\sqcup D_\beta$ by
\eqref{eq:bead}. For $E$ use the same charged union in the form
$(\varnothing,((m+h)^m))$. Summing the geometric series gives
\[
     q_h-q^2\sum_{i=1}^m\sum_{j=1}^{m+h}v^{-h+2(j-i)}
                      \equiv v^s-v^{-s}\pmod2 .
\]
This proves the quadratic relation. The other relations follow
from the standard lifts and reduced products.
\end{proof}

\begin{proof}[Proof in the ordinary case]
Work on the $E$-block in characteristic two. Over the local ring at
$(2,v-1)$ this block splits as a full matrix algebra. Indeed the
ordinary Specht lattice is free and the preimage supported on $E$
of a matrix $M$ has coefficients
$s_E^{-1}\Tr(M\rho_E(N_{y^{-1}}))$ by finite orthogonality.
These coefficients are integral over the local ring by
Lemma~\ref{lem:schur}. In a double coset the centralizer on
this block is the multiplicity space for the matrix bimodule.
Taking a matrix-unit corner realizes it as a direct summand and
commutes with specialization. The block is stable under $\iota$,
which acts by conjugation by the standard longest element on $P$.

The norms $D+\iota D$ form an ideal in the fixed subalgebra.
Two exchanged double cosets contribute only norms. For a stable
double coset the shortest representative $x$ is fixed. If
$K=P\cap xPx^{-1}\ne P$, specialize first at $v=1$ in
characteristic two. The multiplicity space there is
$\Hom_K(E,{}^x E)$, with the involution induced by the longest
permutation $w_P$ on the two arguments. This follows by restricting
the double coset bimodule to the graph of the intersection.
The element $w_P$ normalizes $K$ and is outside it. Both arguments
are modules for $K\rtimes\langle\iota\rangle$ with this action,
since $\iota x=x$. The first is projective for this group by
restriction from $P$, using the split block. For a free first
argument, the two cosets of $K$ give two copies of the second
argument exchanged by the involution on the intertwiner space.
Thus the latter is free over the group algebra of the involution.
The conclusion persists on projective summands, since that group
algebra is local. Hence $1+\iota$ has half rank. Over $\F_2(v)$
its rank can only increase from the specialization, while its
square is zero. Thus all fixed terms on these cosets are norms.

On each remaining normalizing coset the multiplicity space has
dimension one. The fixed representatives give a basis modulo norms,
and projection onto it has exactly the coefficients \eqref{eq:quot}.
The fixed end has weight one. A pair of commuting simple reflections
exchanged by $\iota$ gives weight two by squaring the product and
discarding a norm. At the other end the lifted transposition is
$T=N_{w_{d+2}}N_{w_P}^{-1}$. Within the finite group on these $d+2$
places the only fixed normalizing representatives are $1,T$.
The identity coefficient of $T^2$ is one in the quotient, since
the coefficient at $y\in P$ is the standard pairing of $T$ with
$TN_y$. Thus $T^2=1+uT$ there.

To compute $u$ add two boxes to the first row of $\delta_r$, using
the empty row when $r=0$. At generic $v$ the ordinary type $A$
Hecke algebra over $\F_2(v)$ is split semisimple. By branching, $E$
occurs once. On this multiplicity line the centralizer acts by
scalars. Norms act by zero since the implementing longest element
preserves the isotypic component. The same norm argument applies
inside this finite subgroup. The full twist acts by $v^{2\sum\ct}$
by the Murphy product. The two new contents are $r,r+1$, so the
scalar of $T$ in characteristic two is $v^{2r+1}$. This gives
$u=v^{2r+1}-v^{-2r-1}$. Length additivity finishes the proof.
\end{proof}
\section{Transfer of a height and a distinguished involution}\label{sec:transfer}

\subsection{Standard columns in a face direction}
We record a calculation used for both kinds of padding and again
for removing rows. This is the inducing column of
\cite[Lemmas~21.1--21.2]{X} with the weights left in.

Take the signed or general linear group, a dominant integral
direction $\delta$, and the extended affine Levi $L$ with the
same lattice and the roots orthogonal to $\delta$.
Use shortest representatives $g,h$ for the cosets $gW_{L,0}$
of the finite Weyl group of $L$ in the full finite Weyl group.
For fixed $h$ identify
\begin{equation}\label{eq:stable}
            N_{g t_{M\delta}y h^{-1}}
                    \ \longleftrightarrow\ e_g N_y^L,\qquad y\in L.
\end{equation}
This identification is used on any fixed finite set for sufficiently
large $M$. The directions distinguish $g$, then cancellation
distinguishes $y$.

\begin{lemma}\label{lem:column}
Left multiplication by any fixed element on \eqref{eq:stable}
is, for large $M$, Bernstein induction from the regular module
of the Levi. In particular a Bernstein monomial $\Theta_\zeta$
acts on $e_1$ by $e_1\Theta_\zeta^L$, and a central orbit sum
acts on every column by the same sum in the Levi.
\end{lemma}
\begin{proof}
Let $s$ be simple, $\alpha_s$ its inward gradient, $g'$ the
representative for the finite part of $sg$, and $b=(g')^{-1}sg$.
The matrix on the right, applied to $e_g$, is
\begin{equation}\label{eq:walk}
       e_{g'}N_b^L+
       \ind{\alpha_s(g\delta)<0}(v^{L(s)}-v^{-L(s)})e_g .
\end{equation}
Here $L(s)$ denotes the weight. Indeed $g^{-1}$ and $h^{-1}$
carry the base alcove into the base Levi alcove by minimality.
The adjacent alcoves obtained by applying $(g')^{-1}$ to the
base alcove and its $s$-neighbour lie in the same Levi alcove
if $\alpha_s(g\delta)\ne0$. Thus $b$ has Levi length zero.
The descent in the large group is given by the displayed sign.
If the pairing vanishes, $g'=g$ and $b$ is a Levi simple
reflection. The descent is exactly the one in $N_b^L N_y^L$,
as $t_{M\delta}$ fixes the Levi walls. A length-zero element
of the large group gives just the first term with Levi length zero.
This proves the rule by taking $M$ large for all intermediate
columns. It also proves the relations, since the matrices can
be tested on every $e_gN_y^L$.

The matrices are right $\cH_L$-linear. To identify the identity
column take $h=1$, as the formula is independent of $h$.
For dominant $\lambda$, length additivity in
$N_{t_\lambda}N_{t_{M\delta}}=N_{t_{\lambda+M\delta}}$
gives the asserted action of $\Theta_\lambda$ on $e_1$.
Its Levi translation is invertible in that column, proving
the assertion for differences of dominant translations.
Finite Levi simple generators act there by their own standard
elements. Also $N_g e_1=e_g$, since each suffix of a reduced
word of $g$ is shortest and crosses an increasing external wall.
The Bernstein basis now identifies the induction and commuting
past $N_g$ proves the last assertion.
\end{proof}

\subsection{Substitution on the centre}
Let $\Theta_i$ be the large Bernstein variables. In the signed
case use the full alphabet $\mathcal X=(\Theta_i,\Theta_i^{-1})_i$.
In the ordinary case use $\mathcal X=(\Theta_i)_i$.
For the ordinary case consider symmetric Laurent polynomials
invariant also under simultaneous inversion. We explain the
substitution under \eqref{eq:quot} so that the comparison can
be made on individual standard coordinates.

\begin{lemma}\label{lem:alphabet}
Over an algebraic closure of $\F_2(v)$ there is a reciprocal
alphabet $A$ on the added positions, of size $2d_s$ in the signed
case and $d$ in the ordinary case. It is independent of the outside
rank. The substitution for $\mathcal X$ is
\begin{equation}\label{eq:alphabet}
 \begin{cases}
   (\theta_i,\theta_i^{-1})_{i=1}^n\sqcup A
                                    &\text{in the signed case},\\
   (\theta_i^{1/2},\theta_i^{-1/2})_{i=1}^n\sqcup A
                                    &\text{in the ordinary case}.
 \end{cases}
\end{equation}
Here the $\theta_i$ are the small Bernstein variables. The elementary
symmetric functions of $A$ in the first case and of $A^2$ in the
second belong to $\F_2[v^{\pm1}]$. The square denotes entrywise
squaring. In particular, in the ordinary setting
\begin{equation}\label{eq:elementary}
 \barb\bigl(e_j(\mathcal X)e_j(\mathcal X^{-1})\bigr)
              =e_j\bigl((\theta_i,\theta_i^{-1})_i,A^2\bigr).
\end{equation}
\end{lemma}
\begin{proof}
An outside translation, with zeros on the added places and paired
in the ordinary case, is a difference of dominant translations
of the same form. The standard lifts therefore send the associated
Bernstein monomial to its small counterpart. In the ordinary case
the monomial with opposite exponents $j,-j$ maps to $\theta_i^j$.
Nonfixed outside monomials paired with their transforms give norms,
and cancel also in the second substitution in \eqref{eq:alphabet}.

Group the expression by outside monomials. The remaining
coefficients are symmetric on the added positions, with signed
symmetry in the signed case. For fixed outside monomials the
coefficients in the ordinary case are also invariant under
negative reversal. To evaluate such a coefficient choose
$\delta$ zero on the added positions, regular dominant on the
outside and fixed by $\iota$ in the ordinary case.
By Lemma~\ref{lem:column} the expansion of
$\Theta_\zeta N_{t_{M\delta}}$ for $\zeta$ supported on the added
positions is exactly the expansion of the corresponding Bernstein
element of the interior affine group, under
$N_y\mapsto N_{t_{M\delta} y}$. The other Levi factors are
one-dimensional tori and $\zeta$ is zero there.

After projection to normalizing cosets only finite $P$ terms
survive. In the ordinary case the common interior translation
is zero by invariance of a surviving index. Cancellation of the
invertible image of $N_{t_{M\delta}}$ proves the rank-zero assertion.
In outside rank zero the quotient has one basis element, so yields
a character. This also covers one interior letter.

For the signed torus the invariant ring is symmetric in
$\Theta_j+\Theta_j^{-1}$, giving the required reciprocal alphabet.
For the ordinary torus take symmetric Laurent monomial orbit sums.
The ones exchanged by inversion contribute norms. The remaining
exponent lists are of the form
$(b_1,\ldots,b_k,0,\ldots,0,-b_k,\ldots,-b_1)$ with $b_i>0$.
On a reciprocal alphabet of indeterminates with a middle $1$ in
odd size, nonfixed selections cancel in pairs. The result is the
signed orbit sum of the $b_i$ in the squares of the paired variables.
These sums, including zero padding, form a basis. Thus modulo norms
we get exactly the signed invariant ring in the squares.
Evaluation at the rank-zero character gives $A$ and the stated
integrality. The substituted alphabet is reciprocal, so the two
factors in \eqref{eq:elementary} are equal. Frobenius gives the formula.
\end{proof}

\subsection{Matching integral projectors}
\begin{lemma}\label{lem:match}
The height of the large marked word is obtained by adjoining the
height of $p$ in outside rank zero. More precisely, in the signed
case the full weight list is
\[
             (H_s^-(w),-H_s^-(w))\sqcup\wt(C_s),
\]
and in the ordinary case it is
\[
             (H_O^-(w),-H_O^-(w))\sqcup\wt(\delta_r).
\]
Here $H^-$ is the small height in units of its interior weight.
For each augmented height there are large and small integral
central projectors of any prescribed accuracy as in
\eqref{eq:cutoff}, with $\barb(Q^+)=\overline{Q^-}$.
\end{lemma}

\begin{proof}
Take degrees at infinity of $A$ in \eqref{eq:alphabet}, allowing
an algebraic extension. Initially call this list $R_0$, without
assuming its value. In the ordinary case the small interior weight
is two, so the square roots in \eqref{eq:alphabet} divide the outside
exponents by two. Use symmetric polynomials on the full alphabet
in both cases, invariant also by inversion. We shall take exponents
divisible by four. Take the monic polynomial on $A$ in the signed
case and on $A^2$ in the ordinary case. In odd size divide out
$X-1$ first. Lift the even reciprocal polynomial to characteristic
zero, using zero or one for each Laurent coefficient, and restore
the removed root $1$. The degrees of the lifted roots are unchanged
by the Newton polygon of the even part. In the ordinary case use square
roots of these lifted roots. Thus evaluating the chosen large
polynomials by this substitution gives small integral central
Laurent elements and reduces to \eqref{eq:alphabet}. This follows
from symmetry in the squared added variables and the signed
invariance on the outside variables.

Use the union of the large lists and the proposed augmented small
lists. They are sorted full lists, symmetric about zero.
Form the exposing products \eqref{eq:cutoff} with permutation orbits
on these lists. The resulting polynomials are invariant under
simultaneous inversion. A normalized aligned monomial on the
large list is one, using even multiples. The same holds on the
outside part of the small list. In the added part an aligned
selection takes equal powers on the complete sets of roots at
each height. Its normalized value is a unit
$U=1+O(v^{-1/e})$ in integral Laurent series in $v^{-1/e}$,
independent of compact twists, for a common positive integer $e$.
To see this take the product of the $k$ largest roots at a strict
break in the list. It is the unique product of maximum degree among
all $k$-subsets. The coefficient at the corresponding Newton vertex
is monic up to sign. The monic polynomial of all $k$-fold products
has integral Laurent coefficients. After normalization its reduction
at infinity has one simple nonzero root, $1$ or $-1$. Recursion at
that simple root gives integral coefficients. Taking ratios, and
using the divisibility of our exponents, proves the unit assertion.

In the factor for a given orbit use all the finitely many possible
aligned units, including one. Multiply the normalized monomial
by a sufficiently long truncation of the corresponding $U^{-1}$.
For any prescribed gap this makes the product vanish to the
required order on its own orbit. Choose all exposing multiples
first, to secure the gaps on later orbits, then choose the
truncation order larger than the desired gap plus the sum of
the possible positive degrees on earlier orbits. The latter bound
is independent of the truncation. The two resulting central elements
are matched as stated. By the norm bound their constant actions are
the diagonal indicators of the chosen list on the two sides.

We compare on one vector. Put $Y=Q^+N_{\tilde w}$ and project
$YC_p$ to $\tilde wP$. After removing the prefix and acting on $E$
the result is $b_w(Y)\rho_E(C_p)$. In standard coordinates
$YC_p=e N_{\tilde w p}+o(1)$, where $e\in\{0,1\}$ is the large
indicator. Indeed $N_{\tilde w} C_p=N_{\tilde w p}+o(1)$ in a
fixed finite span. Lemma~\ref{lem:schur} gives
$b_w(Y)=e+o(1)$. Its reduction is the coefficient at $N_w^-$
of $Q^-N_w^-$ by Proposition~\ref{prop:quot}. Both indicators
are zero or one, so they coincide. Applying this calculation
first in outside rank zero identifies $R_0$ with the actual full
list for $p$. For the ordinary group this is $\wt(\delta_r)$.

In the signed case the doubled finite permutation for $p$ has
ordinary shape $2L_s^t$ by the direct sum rule. In the equal
finite calculation of \cite[Proposition~35.1]{X} with the other
block empty, the rows before sorting the shifted entries are
$B_j$ for $h=1$ and $B_j+(-1)^j$ for $h=0$, where $B=2L_s^t$.
For $h=1$ these are $2m,2m,2m-2,2m-2,\ldots$.
For $h=0$ they start with $2m-1,2m-1,2m-3,2m-3,\ldots$
and end in $1,1$, using one padded zero. The remaining zero
tail gives zeros after sorting. Thus the shape is $C_s$.
The empty and rank-one cases give the same lists directly.
This proves the two assertions.
\end{proof}

\begin{proof}[Proof of the shape readings and Corollary~\ref{cor:degree}]
At a signed vertex Lemma~\ref{lem:match} gives $H_s$ in
\eqref{eq:levels}, and at $O$ it gives $H_O$. The centroid of
\eqref{eq:triangle} has $x=r+1/2$, $y=1/6$. The three lists
are added in decreasing order by linearity on the triangle.
Three times a box height is $|6i+3r+2|$ or $|6i+3r+1|$.
This proves Algorithm~\ref{alg:profile} and its two-list version.
Taking the difference of weights at $l-1$ and $l+1$ in one
diagram gives
\[
    b_j-b_{j+1}+b_{j'+1}-b_{j'}
        =p_l^\epsilon+q_l^\epsilon-\ind{j<0}
\]
with \eqref{eq:marks}. The corresponding $L_s$ supplies the
missing $\ind{j<0}$. Each string supplies two copies. This proves
\eqref{eq:fold}. At $O$ one uses the single list $L_{r+1}$ at
the positive sign and $L_r$ at the negative sign. Their union
is $\delta_r$, so
\begin{equation}\label{eq:ordinarymult}
        m_l(\tau)=2m_l(\nu)+p_l^\epsilon+q_l^\epsilon ,
       \qquad S_\epsilon\equiv l-1\pmod2
\end{equation}
where now exactly one sign is used at each length.

For an equal signed shape $\rho$ the degree is $b_s(\rho)$
by \cite[Theorem~1.1]{X}. For each $u\ge0$ one has
\begin{equation}\label{eq:tent}
 (s-u)_+=(h-u)_+
       +2\sum_{z\in\wt(L_s)} g(u-z).
\end{equation}
Indeed on the lattice of parity $s$ the multiplicity of $j\ge0$
in $\wt(L_s)$ is $(s-j)_+/2$, so both sides agree there.
The tents interpolate with step two, with the first term supplying
the correction on $[0,1]$ for odd $s$. At a signed endpoint the
inside degree of $p$ is $b_s(C_s)=\ell(p)$, either by the row
formula or by P12. Interactions of an outside coordinate with
the added coordinates give precisely the sum in \eqref{eq:tent},
since $C_s$ has two copies of $L_s$. Subtracting the degree of
the added block gives \eqref{eq:energy}. Interpolation follows
by linearity. The assertion about the last chamber will be
proved in Section~\ref{sec:wall}.
\end{proof}

There is a corresponding degree equality at $O$. The sum of
$g(u-v)$ over unordered pairs of distinct positions in $\wt(\tau)$
is $n(\tau)$. Indeed in the endomorphism representation of the
$\mathfrak{sl}_2$-module with parts $\tau_i$ the dimensions at
levels zero and one sum to $\sum_{i,j}\min(\tau_i,\tau_j)$.
Remove the diagonal and divide by two. The pairs of different
outside coordinates give the pair terms of \eqref{eq:energy} with
$a=2$. An inverse pair with absolute level $u$ gives $(1-u)_+$,
and its interactions with $\delta_r$ give
$2\sum_{z\in\wt(\delta_r)}g(u-z)$. Apply \eqref{eq:tent} at
$r,r+1$. In both settings we have proved
\begin{equation}\label{eq:degreegap}
                       A^+=A^-+b_0
\end{equation}
for the matched real lists. In the ordinary case $b_0=n(\delta_r)$.

\subsection{Recovering the unit from its coset}

The issue for the signed lift is that several elements of $P$
can contribute to a single leading coefficient. We use only
the row on which such a contribution can occur.

\begin{lemma}\label{lem:coset}
Suppose $Y$ centralizes $\cH_P$ and the coefficients of $YC_p$
in standard coordinates have degree at most $D$.
Then $\deg b_z(Y)\le D$. If its coefficient at degree $D$ is
nonzero, the same degree occurs in $YC_p$ at some $\tilde z u$
with $u\in P$ in the finite right cell of $p$.
In the ordinary case the coefficient of $b_z(Y)$ at that degree
is exactly $[v^D N_{\tilde z p}]YC_p$.
\end{lemma}
\begin{proof}
Remove the prefix in the coset and apply $\rho_E$.
The result is $b_z(Y)\rho_E(C_p)$. The bound follows by
Lemma~\ref{lem:schur}. Divide by $v^{D+b_0}$ and pass to the
limit. Write $T_u=\lim v^{-b_0}\rho_E(N_u)$. The limit is
\begin{equation}\label{eq:topfinite}
        [v^D]b_z(Y)\ T_p
             =\sum_{u\in P} [v^D N_{\tilde z u}]YC_p\ T_u .
\end{equation}
The matrices $T_u$ give the finite leading representation,
extended by zero on other layers. This follows from finite
Schur orthogonality and the projection to the canonical degree
section, or the finite version of Proposition~\ref{prop:projection}.
The element $p$ is the longest element of a permutation parabolic,
hence distinguished by P12 and the unchanged identity coefficient.
Its matrix is a nonzero projection. Multiply \eqref{eq:topfinite}
on the left by $T_p$. Any surviving $u$ belongs to the row of
$p$. In the ordinary case multiply also on the right by $T_p$.
The finite matrix-unit rule then leaves just $u=p$.
\end{proof}

We use the following elementary facts about a parabolic $P$.
For $t$ shortest in $tP$ the highest coset part of $C_{tu}$
is $N_t C_u$, by triangularity and bar invariance in coset
order. Hence right equivalences in $P$ lift past a fixed $t$
on the left. Moreover if $x$ lies in the ambient column of a
finite word $v$, the suffix of $x$ in $P$ belongs to the finite
column of $v$. Indeed inducing a finite left lower set gives
the left lower set consisting of all shortest prefixes times
that set, by the same triangular argument \cite{Geck}.
Use mutual reachability. Zero letters can be taken out by the
crossed product or retained in the coset bar argument.

\begin{proof}[Proof of Theorem~\ref{th:deletion}]
First work in the full signed groups. Write $\hat z=\tilde z p$
in this proof. Fix matched projectors $Q^+,Q^-$ of
Lemma~\ref{lem:match}, with gap large enough for all operations
below. The coefficient comparisons are integral before reduction.
Let $d$ be a distinguished index of the small height. In
Lemma~\ref{lem:coset} take $Y=Q^+$, $D=b_0-A^+=-A^-$.
Indeed $v^{A^+}Q^+$ has leading vector the large unit and
right multiplication by $v^{-b_0}C_p$ is bounded. Its limit
keeps exactly the coordinates with all right descents in $P_p$.
For a single generator this follows from the standard product.
For the longest permutation take a reduced expression, since all
lower terms vanish at this scale.

By \eqref{eq:quot} and \eqref{eq:product}, the degree $-A^-$
coefficient at $d$ of the reduced scalar is $n_d$ modulo two,
which is nonzero. We get a large distinguished index $\tilde d u$
where $u$ is in the row of $p$. It lies in the row of $\hat d$
by the parabolic fact above. This proves that the unique large
distinguished index of that row belongs to $\tilde d P$.

Now let $w$ be any small word in the row of $d$, and take
$Y=Q^+N_{\tilde d}N_{\tilde w}$. We have
\begin{equation}\label{eq:compareprod}
    YC_p=c_p^{-1}Q^+ N_{\tilde d}C_p N_{\tilde w} C_p .
\end{equation}
By \eqref{eq:product}, the right side has degree at most
$A^+-b_0=A^-$, and its top vector is $t_{\hat d}t_{\hat w}$,
since the corrections to each marked standard input are
strictly negative. The coefficient at $w$ in the small product
is $n_d$. Thus Lemma~\ref{lem:coset} gives a nonzero coefficient
of $t_{\hat d}t_{\hat w}$ at $\tilde w u$ with $u$ in the row of
$p$. By P8 this output lies in the row of $\hat d$, and by the
coset rule it lies in the row of $\hat w$. The preceding
paragraph identifies the large distinguished involution as an
element of $\tilde d P$. Its outside restriction is $d$.
Removing length-zero factors on the right does not change a row,
giving \eqref{eq:deletion} on $U$. Apply inversion for the second
formula.
\end{proof}

\begin{corollary}\label{cor:apex}
At $O$ the right cells of the small group are exactly the fibres
of $Q$ in \eqref{eq:ordinarywindow}, and the left cells are
the fibres of $P$.
\end{corollary}
\begin{proof}
In the ordinary setting the same argument uses the last sentence
of Lemma~\ref{lem:coset}. A distinguished $d$ lifts to the actual
ordinary distinguished $\tilde d p$, and the row of $w$ lifts to
its row. Distinct distinguished elements have distinct lifts.
The ordinary cell theorem proves the assertion, with the sides
exchanged by the coordinate convention.
\end{proof}
\section{The image of the ordinary window}\label{sec:image}

We retain the full signed group $W$ in this and the next section.
Work at $O$. Put $p=p(\delta_r)$ in group order as in
Section~\ref{sec:centralizer}. We first determine all the
ordinary weights at a fixed pair of tabloids, without prescribing
the finer profile. The finite interval must be taken into account
even though it is fixed on all input windows.

\subsection{The finite indices}
In a left parabolic factorization $x=uz$, with $z$ shortest and
$u\in P=\Sym_d$, test whether $u$ is in the finite row of $p$.
In a right factorization test for the finite column of $p$.
Call the positions passing both tests the $p$-corner.
We use $P$ also for an insertion tabloid, with the meaning clear
from the argument. On the enlarged group the involution $\iota$
of Section~\ref{sec:centralizer} sends this corner to the one
with indices of $\iota p$. Return its two finite indices to
those of $p$ by the matrix units of the finite cell of shape
$\delta_r$. Denote the resulting operation by $\Sigma$.

Here are details on the action on ordinary cells. Let $e_E$ be
the exact finite simple projection at $E$. On any parabolic coset
the limit of the finite action of $v^{-b_0} e_E N_u$ for $u$ in
that finite cell is its matrix-unit action in the finite leading
algebra. It is zero on other finite cells. This follows from the
finite trace projection as in Lemma~\ref{lem:coset}. On a given
ordinary affine shape this operator commutes with the opposite
leading multiplication, by taking limits of the commuting actions
on the projected products \eqref{eq:product}. It preserves the
shape since the shape projector is central. Thus it acts by
multiplication on its own side, by evaluating on the shape unit.
A finite row test is a diagonal projection, hence keeps whole
affine rows. A finite replacement on the left carries a retained
row to a row independent of the other end. Indeed on its diagonal
unit the result is a single symbol and multiplying by the adjoint
on the left gives the original unit. In a general linear matrix
ring over a representation ring this forces the character to be
a line. The same argument applies to columns.

In fact each such replacement preserves the normalized weight.
In a factorization the finite permutation is the relative order
of the letters on the corresponding interval, using the inverse
window on the other side. Changing just its recording tableau
is a sequence of Knuth moves confined to this interval. The same
moves are valid on the full ordinary window and preserve its
weight \cite[Proposition~5.10]{KP}. Use inversion for the dual
operation. By the reflection formula
\cite[Corollary~4.14]{YZE}, \cite[Corollary~4.5]{X}, the action is
therefore
\begin{equation}\label{eq:sigmaordinary}
      (P,Q,\gamma_l)\longmapsto
        (P',Q',-\rev\gamma_l+
          (\Delta_l(P)-\Delta_l(Q))\one)
\end{equation}
in each length group. Here $P'$ depends only on $P$, and $Q'$
only on $Q$.

\begin{lemma}\label{lem:fixed}
In the ordinary extended group the marked words $\tilde w p$
are precisely the fixed positions of $\Sigma$ in the $p$-corner.
\end{lemma}
\begin{proof}
In a fixed normalizing coset the shortest representative is a
paired outside map with zero common middle translation. The two
finite tests select just the index $p$, which is restored by
$\Sigma$. Moved double cosets have no fixed position.

Let $x$ be the fixed shortest representative of another stable
double coset and $K=P\cap xPx^{-1}\subsetneq P$.
On its finite-dimensional span take the $E$-block on both sides.
Consider the operator
\[
                Z\longmapsto N_{w_P}^{-1}\iota(Z)N_{w_P}
\]
where $w_P$ is the longest permutation in $P$. It commutes with
both finite actions, since $\iota$ acts on $P$ by conjugation by
$w_P$. It is an involution there, as the full twist acts on $E$
by one. Its trace, taken as zero on the discarded blocks, is
constant for real $v>0$, by continuity and semisimplicity.

At $v=1$ the action on the multiplicity space
$\Hom_K(E,{}^x E)$ is the action of the longest permutation
on the two arguments, as in Proposition~\ref{prop:quot}.
Its trace is zero. Indeed insert the averaging projection over
$K$. Each term contains a factor $\chi_E(w_P u)$ with $u\in K$.
The longest element normalizes $K$ and is outside it, so all
elements of $w_P K$ have even order. Such a permutation has
an even cycle. The Murnaghan--Nakayama rule starting with that
cycle gives zero, since the staircase has only odd hooks.

At infinity this trace counts fixed positions with no cancellation.
To see this, the finite operator $e_E N_{w_P}$ is bounded, being
a self-adjoint involution on the retained block. Its limit exists
by rationality on the standard basis. Within the finite matrix
block it conjugates matrix units to those obtained by applying
$\iota$ to both indices. Hence it is the corresponding permutation
matrix times one common sign. The two signs cancel in the displayed
operator. On a parabolic coset the action is the same finite
action. The limit on the selected double block is thus a
permutation of the retained positions, whose restriction to the
$p$-corner is $\Sigma$. The zero trace excludes any fixed
position. For $d=0,1$ the fixed indices are paired directly.
\end{proof}

\begin{corollary}\label{cor:grid}
A tabloid $T$ occurs at $O$ precisely when ordinary inverse
insertion of $(T,T,0)$ can be unpadded. For two such tabloids
$P,Q$ of the same shape, the allowed ordinary weights are exactly
the dominant integral vectors satisfying, for every length,
\begin{equation}\label{eq:middle}
             \gamma_{l,j}+\gamma_{l,M_l+1-j}
                          =d_l=\Delta_l(P)-\Delta_l(Q).
\end{equation}
In particular a pair occurs if and only if $d_l$ is even
at the odd multiplicities. At a fixed occurring pair put
$k=\lfloor M_l/2\rfloor$ and $\xi_{l,i}=\gamma_{l,i}-d_l/2$
for $1\le i\le k$. The parameter set is the product over lengths of
\[
  \delta_l'\one+\mathcal Y_k,\qquad
  \delta_l'=\begin{cases}0,&2\mid d_l,\\1/2,&2\nmid d_l,\end{cases}
  \qquad
  \mathcal Y_k=\{y\in\Z^k:y_1\ge\cdots\ge y_k\ge0\}.
\]
\end{corollary}
\begin{proof}
The finite tests and the return of an index under $\Sigma$ depend
on that end only. Inversion exchanges the ends. Thus the ordinary
zero-weight diagonal passes exactly for occurring indices. On any
pair of them it remains to solve \eqref{eq:sigmaordinary}.
The assertions follow, including the integrality test at a middle
entry. Each diagonal has $\delta_l'=0$ at every length.
\end{proof}
\section{Which middle pairs are fixed?}\label{sec:lines}

Consider one ordinary shape $\tau$ at $O$. The same pair of
ordinary tabloids can occur with different profiles in the
open triangle. We prove that the decision at an even multiplicity
is made exactly at contact and can be read from the two diagonal
decisions. The sign of the decision will be computed in
Section~\ref{sec:energyproof}. The proof uses the first two
elementary functions and a bound on the number of free variables.
It extends the method of \cite[\S\S38--43]{X} to a marked middle.

\subsection{Two directions at the ordinary vertex}
Use $(c,a,b)=(1,2,2r+1)$ and replace the first parameter $v^c$
by $t v$ with $t>0$. Take highest degrees first in $v$, calling
these the primary degrees. At the outside positions of
\eqref{eq:list} we now have
\[
       \epsilon t^\epsilon v^{2(S_\epsilon+2\ct(\square))},
       \qquad z_i v^{2j}\quad(j\in\wt(\nu_i)),
       \qquad S_+=r+1,\quad S_-=r .
\]
Include their inverses. At each level $j\ge0$ keep the phases
after removing $v^{2j}$, with both entries at zero. Adjoin the
phase $\epsilon t^\epsilon$ for each occurrence of this level
in $\wt(L_{S_\epsilon})$. Let $G_j(u)$ be the product of $1+u z$
over this augmented list of phases $z$. At length $l$ use the
unique sign $\epsilon$ with $l-1\equiv S_\epsilon\bmod2$. The
level difference calculation of \eqref{eq:ordinarymult} gives
\[
       \frac{G_{l-1}(\epsilon u)}{G_{l+1}(\epsilon u)}
              =\prod_{z\in Y_l(t)}(1+u z),\quad
       Y_l(t)=
        \{t^\epsilon:p_l^\epsilon=1\}\sqcup
        \{t^{-\epsilon}:q_l^\epsilon=1\}
        \sqcup\bigsqcup_{\nu_i=l}\{\epsilon z_i,\epsilon z_i^{-1}\}.
\]
Here the first two terms have at most one entry each. Indeed the
shifted content differences for the two phases give
$p_l^\epsilon-\ind{j<0},q_l^\epsilon$ for $j$ in
\eqref{eq:marks}, with the first deficit supplied by the adjoined
row. The formula holds on both perturbations. At $r=0$ a negative
second shift is continued by transposing its diagram and inverting
those torus coordinates.

We describe the operator interpretation. Group families by primary
height. In \eqref{eq:cutoff} use one factor for every possible
aligned value $v^D t^i$, dividing the monomial by that value.
The twists cancel and the exponents $i$ are even. The limiting
regular height projections have Laurent polynomial entries in $t$
and norm at most one for all $t>0$. They are therefore independent
of $t$ and equal to the coordinate projections at $t=1$.
All scalar calculations below are localized to this height with
a gap large enough to suppress other heights.

The elementary functions of any one level are leading operators
with integral Laurent entries in $t$. To see this, normalize the
elementary function on all outside variables and inverses by the
sum of the chosen highest degrees. If $k$ positions are strictly
higher than the level in question, the leading term at $k$ is
their complete phase product. At $k+j$ it is that product times
the $j$th elementary function of the level for $j$ within the
level size. The product is a signed power of $t$, since the free
phases are paired. Its inverse is an integral polynomial in it,
by the monic polynomial of all its possible values with Laurent
unit constant coefficient. This construction also works at
coincident values. Adding the virtual factors and dividing
power series to the desired order gives the elementary operators
for $Y_l(t)$.

For precision, any two localized expressions with the same bounded
leading scalars have the same degree-zero regular operator. Indeed
the regular norm is bounded by the maximum scalar on the compact
families, and positive powers in a fixed entry must vanish for
all $t>0$. The difference tends to zero in norm. Products give
products of the limits, which are symmetric when the scalars are
real. These statements follow first off $t=1$ and extend there
by continuity, or by the compact lists at the vertex. Substituting
$t=v^{\pm\eta}$ for small rational $\eta>0$ is legitimate in a
fixed calculation. The finite set of strict primary losses still
dominates the bounded number of secondary powers. On the growing
side the two shifts lie just beyond the vertex, on the decreasing
side in \eqref{eq:triangle}. Throughout this argument choose the
rays sufficiently close that the incident partitions refine the
vertex partitions. Their choices of signs and the height readings
are constant for all sufficiently small positive $\eta$ by the
finite arrangement and the height argument of
Section~\ref{sec:heights}.

\begin{lemma}\label{lem:deform}
On this shape let $S_l(t),H_l(t)$ be the first and second
elementary operators for $Y_l(t)$. Write
\begin{equation}\label{eq:ABC}
                         S_l(t)=tA_l+B_l+t^{-1}C_l .
\end{equation}
The extreme coefficients are diagonal zero-one projections.
For even $M_l$, $A_l$ and $C_l$ detect a double mark in the
increasing and decreasing directions, respectively, and
\begin{equation}\label{eq:second}
     H_l(t)=t A_l B_l A_l+ B_l^{(2)}+t^{-1} C_l B_l C_l .
\end{equation}
For odd $M_l$ the high mark $p_l^\epsilon$ has the same indicator
in both directions. The determinant operator is then
$t^\epsilon P_l+t^{-\epsilon}(1-P_l)$ for that diagonal
indicator $P_l$. Finally $B_l$ has entries only between positions
of opposite translation parity.
\end{lemma}
\begin{proof}
Every elementary scalar is $O(1+t+t^{-1})$ on these lists,
so the norm estimate restricts the Laurent support to the three
displayed powers. On a small increasing ray the limit of $S_l/t$
is the indicator of the presence of $t$ in the list. Comparing
with the separated height projections proves the diagonal
assertion. Use $tS_l$ on a decreasing ray. At odd multiplicity
the determinant $D$ has $(D-t)(D-t^{-1})=0$. At $t=1,-1$ it
is $1,-1$, respectively, by symmetry of the matrices and the
continued polynomial identity. Hence its constant coefficient
is zero. Its extreme coefficients have the same indicator
interpretation, giving the assertion about $P_l$.

For even multiplicity abbreviate $S=S_l$, $A=A_l$, $B=B_l$.
Put $J'=2S/t-(S/t)^2$. On a list with the marked pair this
is $1+O(t^{-2})$ as $t\to\infty$, and on other lists $O(t^{-1})$.
Therefore
\[
                H_l/t-J'(S-t)J'=O(t^{-1})
\]
by evaluating the two elementary functions on $Y_l$. The
degree-zero term on the right of the comparison is $ABA$,
since $J'=A+O(t^{-1})$ and $A(A-1)=(A-1)A=0$.
The other extreme follows by replacing $t$ by $t^{-1}$.

Finally set $D_\partial N_w=(-1)^{\partial w}N_w$. Under
$t\mapsto-t$ the standard action is conjugated by $D_\partial$
and the first generator acquires a minus sign. Every Bernstein
coordinate is negated. The cutoff is unchanged. A product of $k$
higher phases and its inverse both have parity $k$, so degree
$j$ at a single level acquires sign $(-1)^j$, also with the
virtual factors. Thus $S_l(-t)=-D_\partial S_l(t)D_\partial$.
Its constant coefficient has the asserted support.
\end{proof}

\subsection{Two Pieri calculations modulo two}
Put $R=\wt(\tau)$ in decreasing order and let $d_i^+$ be the
sum of its $i$ largest entries. On the ordinary side for $j\ge0$
write $k=\#\{u\in R:u>j\}$, $m=\#\{u\in R:u=j\}$. Define
\[
  E_j(u)=1+\sum_{a=1}^m
        u^a v^{-2d_k^+-aj}e_k(\Theta^{-1})e_{k+a}(\Theta),
  \qquad
  F_{l,b}=[u^b]\, E_{l-1}(u)/E_{l+1}(u).
\]
Only $b=1,2$ will be needed. On the ordinary compact list let
$Z_l$ be the variables of the strings of length $l$. Selecting
the higher entries and their opposite levels shows that $E_j$
has leading value $\prod_{l:\,j\in\wt(l)}\prod_{z\in Z_l}(1+u z)$.
Thus $F_{l,b}$ gives $e_b(Z_l)$.

\begin{lemma}\label{lem:ordinaryaction}
Localize to $\tau$ by the ordinary projector. The leading action
of $F_{l,b}\iota(F_{l,b})$ on the ordinary based ring is tensoring
by $\bigwedge^b V_l\otimes(\bigwedge^b V_l)^\vee$, with $V_l$
the defining representation of $\gl_{M_l}$. In this formula
$\iota$ acts on central symmetric polynomials by inversion.
\end{lemma}
\begin{proof}
The bounded leading operator acts by a central element since it
commutes with the two projected multiplications in
\eqref{eq:product} and can be evaluated on the unit. By
\cite[Theorem~7.2]{KP} it is a Laurent character symmetric within
each length. We check the identification of variables in precisely
that weight convention.

Take the general linear Levi of consecutive blocks of lengths
$\tau_i$ and translate them by widely separated decreasing
integers $M\delta_i$. In the identity column of
Lemma~\ref{lem:column} a central expression is the same expression
in the Levi. Its limit on every fixed Levi coordinate is bounded
by the ambient bound. The limiting Levi operator commutes with
the descent projections, the limits of $v^{-1}N_s^L$ for Levi
simple reflections. On the identity vector only length-zero
outputs can therefore occur. These are independent rotations
of the blocks. Evaluation on the sign strings sends a rotation
by one place to $(-1)^{\tau_i-1} z_i$, since translation in
the first coordinate is that rotation followed by $\tau_i-1$
finite simple steps. Positive length standard terms have negative
degree under this evaluation. The coefficients of the length-zero
outputs are consequently the monomial coefficients of
$e_b(Z_l)e_b(Z_l^{-1})$. The signs cancel between the dual factors.

By \cite[Theorem~33.3]{X}, the separated translations have fixed
ordinary tabloids with weights arbitrarily far from the walls
within each length. Every bounded rotation shifts just its
weight by the rotation number, up to a common reversal of
convention. On such weights multiplication by a fixed Laurent
character gives one displacement for each monomial with its
coefficient, by the alternating Weyl numerator. The gaps can
be chosen after the finite supports are fixed. This identifies
the desired character, unchanged on dualizing all factors.
\end{proof}

\begin{lemma}\label{lem:normlift}
At $t=1$, modulo two and up to adding a constant times the identity,
$S_l(1)$ is the submatrix of the ordinary action in
Lemma~\ref{lem:ordinaryaction} for $b=1$ on the marked entries.
For $H_l(1)$ use $b=2$, up to adding a linear combination of
$S_l(1)$ and the identity. The constants depend only on $l,\tau$.
\end{lemma}
\begin{proof}
For an ordinary symmetric Laurent expression $F$ in the Bernstein
variables, use $F^{[2]}$ for the same expression with $v$ replaced
by $v^2$ in its coefficients. The alphabet in
Lemma~\ref{lem:alphabet} is reciprocal. In characteristic two
the product $F\iota(F)$ is therefore evaluated by
\[
          F^{[2]}\big((\theta_i,\theta_i^{-1})_i,A^2\big)
\]
under $\barb$. Lift the reciprocal polynomial of $A^2$ as in
Lemma~\ref{lem:match} to obtain integral small expressions.

On the small height use the full augmented list, which has
levels twice those of $R$. At a break in the added list the
product of the complete higher phases is a sign, by the
Newton vertex argument of Lemma~\ref{lem:match}. At a given
level one obtains integral elementary functions for the added phases.
Select all strictly higher roots followed by the required number
at the level and divide by that complete higher sign. On the
outside list higher products are also signs at $t=1$. Thus
the normalization in $E_j$ works unchanged. Indeed selecting
the opposite levels in the inverse list supplies the inverse
higher product. At zero the same argument uses just the strictly
positive levels.

It follows that the small leading series for the quotient of
the two $E_j$ differs from the series of the $Y_l(1)$ only
by the sign change of the series variable and multiplication
by a fixed scalar series in $\Z[[u]]$ with constant term one.
The latter replaces the virtual phases by those of the added
roots. Taking the first two coefficients gives the claimed
constant corrections. A sufficiently accurate matched projector
kills all other heights.

To compare the actual entries use Lemma~\ref{lem:coset} with
$D=0$ and $Y=Q^+F_{l,b}\iota(F_{l,b})N_{\tilde w}$ for every
small input $w$. The large regular action preceding $N_{\tilde w}$
is bounded. The lower terms in $N_{\tilde w}C_p$ are strictly
negative, so the ordinary output coefficient at $\tilde z p$
is exactly the marked coefficient. Reduction by
\eqref{eq:quot} gives the corresponding small entry at $z$.
\end{proof}

Join two points of the product in Corollary~\ref{cor:grid}
when one of the coordinates changes by one, subject to the
inequalities. Call these steps of the corresponding length.
All the factors are connected.

\begin{corollary}\label{cor:edges}
Modulo two, on a fixed occurring pair, the following hold.
\begin{enumerate}
\item $B_l$ is the adjacency matrix for steps of length $l$.
It has no entries between different pairs modulo two.
\item At distance two in this factor $H_l(1)$ has entry one
for changes in two distinct coordinates, zero for a change of
two in one coordinate.
\item If $M_l$ is positive even, $A_l+C_l$ on the diagonal
differs by a constant from the indicator of contact.
\end{enumerate}
\end{corollary}
\begin{proof}
Use the exterior Pieri rule in Lemmas~\ref{lem:ordinaryaction}
and \ref{lem:normlift}, translating by a determinant if needed.
A nontrivial step in $V_l\otimes V_l^\vee$ must increase one
coordinate and decrease its reflected coordinate to preserve
\eqref{eq:middle}. The required addition and removal are unique.
For two steps in different coordinates there are two forced
increases and two forced decreases on disjoint sets. The first
addition is legal, since a failure of dominance cannot be
repaired by removing boxes at disjoint places. There is exactly
one such term. Increasing a single coordinate twice is impossible
in an exterior square. This proves the first two assertions.
The diagonal of the first product counts the distinct entries
of the highest weight, one possible addition per run. For even
multiplicity their number is even except at contact, by reflection.
Use the zero diagonal of $B_l$.
\end{proof}

\subsection{A bound from the number of variables}
The constant in Corollary~\ref{cor:edges}(iii) and the behaviour
at arbitrarily large multiplicities can be settled without a
classification of the unequal-parameter leading algebra.

\begin{lemma}\label{lem:sparse}
Fix an occurring diagonal pair $(T,T)$ and put
$K=\sum_l\lfloor M_l/2\rfloor$. For $K>0$, among positions with
all coordinates in $[0,R]$, only $O((1+R)^{K-1})$ can have a
double mark at any length on either perturbation.
Consequently the constant in Corollary~\ref{cor:edges}(iii)
is zero.
\end{lemma}
\begin{proof}
The ordinary grid has order $R^K$ in this box. A point is reached
from zero in at most $KR$ steps. Every step occurs with nonzero
coefficient in some $B_l$ by Corollary~\ref{cor:edges}. These
operators are constant coefficients of fixed finite standard
expressions. Thus the signed words on these positions have
Coxeter length $O(1+R)$, including the occurrences of the first
generator. Indeed a fixed standard multiplier increases length by
at most the largest length in its support.

On either sufficiently close rational perturbation each such
word with a double mark is supported by \eqref{eq:f} on families
of at most $K-1$ free variables, by \eqref{eq:ordinarymult}.
Here the multiplicity equation is used at the common limiting
shape, so the conclusion applies also on the increasing side.
For a word of length $O(1+R)$ the Laurent exponents in these
variables have absolute values $O(1+R)$, by multiplying the
finitely many generator matrices. There are finitely many families
of fixed matrix sizes for this rank. The space of all such
matrices has dimension $O((1+R)^{K-1})$. The words in question
have orthonormal images by \eqref{eq:norm}. Summing the two
bounds proves the first assertion.

Positions with a tie or a zero among their free coordinates
also number $O((1+R)^{K-1})$. Thus there is a strictly separated
point where both indicators vanish. This gives zero constant
at every even group, including on other pairs of the same
shape by Lemma~\ref{lem:normlift}. When $K=0$ there is no
even group to test.
\end{proof}

\subsection{A local calculation at two steps}
\begin{theorem}\label{th:cut}
On a diagonal $(T,T)$ and at a positive even multiplicity, exactly
one of the two directions can give a double mark. In that
direction it does so precisely at contact. At an odd multiplicity
the high mark is constant on this diagonal.
\end{theorem}
\begin{proof}
First the diagonal indicators at an even group depend only on
the corresponding coordinates. In fact commutation of the first
elementary operators for $l\ne l'$ gives
\[
        [A_l,B_{l'}]=[A_{l'},B_l]
\]
at the coefficient of $t$, and similarly for $C$. The supports
of the two sides modulo two are disjoint by
Corollary~\ref{cor:edges}. Thus both vanish modulo two,
which for the diagonal bits implies constancy along every
step of the other factor. At odd multiplicity commute the
determinant with $S_{l'}(t)$, now also allowing $l'=l$.
The coefficient involving $B_{l'}$ shows that $P_l$ commutes
with every $B_{l'}$, proving the odd assertion.

Fix $M_l=2k>0$. In this factor write $A,B,C,V$ for $A_l,B_l,C_l,B_l^{(2)}$ in
\eqref{eq:ABC}--\eqref{eq:second}. Regard $A,C$ as functions
on $\mathcal Y_k$. By Lemma~\ref{lem:sparse} they are complementary
on $y_k=0$ and equal off it. Put $Y=\{A=1\}$. At distance two
between $a\in Y$ and $b\notin Y$ take the coefficient of $t$
in $[S_l(t),H_l(t)]=0$ to obtain
\[
                     [A,V]+[B,ABA]=0 .
\]
In this entry $V$ agrees modulo two with $H_l(1)$, since
$B_{ab}=0$ modulo two. The second commutator has entry
$-\sum_{z\in Y} B_{az}B_{zb}$. Hence
\begin{equation}\label{eq:paths}
 \#\{\text{two-step paths from $a$ to $b$ via $Y$}\}
 \equiv
 \begin{cases}
  1&\text{for two different coordinates},\\
  0&\text{for a single coordinate twice}
 \end{cases}\pmod2 .
\end{equation}
This also holds for $Y=\{C=1\}$.

Every elementary square has an even number of its vertices in
$Y$. Otherwise two opposite vertices of different colours would
have either zero or two intermediate vertices in $Y$. It follows
that whether an increment $y_i=j$ to $j+1$ changes colour depends
only on $i,j$. Indeed the other coordinates range over two
connected sets of partitions, bounded below by $j+1$ above the
chosen position and bounded above by $j$ below it. Each step
in these sets gives a square.

For $i<k$ keep $y_k=0$ and take two consecutive increments of
$y_i$ starting at any $j\ge0$, with enough room above. If their
endpoints have different colours for $A$, they do for $C$ too.
By \eqref{eq:paths} the unique intermediate vertex has both
values zero, contradicting complementarity. Thus the change
bit at $j$ equals that at $j+1$ for every $j$. It is constant
and it must be zero. Indeed in arbitrarily large boxes there are
adjacent points in this direction both avoiding the exceptional
set of Lemma~\ref{lem:sparse}, since the number of such edges
before exclusions has order $R^K$. This works for each $i<k$
and for both indicators. They therefore depend only on $y_k$.

If $k\ge2$, start with the last two coordinates equal to $j$
and increase both by one. There is only one path of length two.
Its intermediate vertex has the colour of the start, so
\eqref{eq:paths} forbids a change from zero to one.
At $j=0$ the two indicators are complementary. The one that
is zero stays zero, and at $j>0$ the indicators agree, so both
vanish.

If $k=1$, at $t=1$ every actual family has a free string at
this length, by the survival test after \eqref{eq:marks}.
The scalar of $S_l(1)$ is $\epsilon(z+z^{-1})$.
Its diagonal on any unit standard vector of the height is
strictly less than two. Indeed it is the integral of that
function against measures of total mass one, absolutely
continuous in $z$, by \eqref{eq:norm} and the bounded central
lift. Thus $A=C=1$ is impossible, which settles this case.
\end{proof}

\begin{corollary}\label{cor:elig}
On a mixed pair $(P,Q)$ at positive even multiplicity a double
mark occurs in one of the two directions precisely at contact.
The direction is then the one allowed on both diagonals.
At odd multiplicity the high mark agrees with its values on
both diagonals.
\end{corollary}
\begin{proof}
Take the distinguished involutions at the two ends on a sufficiently
close ray on either side. By refinement at $O$ and
Corollary~\ref{cor:apex} they belong to the two ordinary
diagonals. Their indicators on that side are those of the given
element, since they have the same finer height. For even
multiplicity Theorem~\ref{th:cut} consequently excludes simultaneous
double marks in the two directions at any entry. The congruence
from Lemma~\ref{lem:sparse} is now an equality. The same
argument gives the odd assertion.
\end{proof}

\begin{theorem}[Determinant weights]\label{th:line}
On a profile $(\lambda,\mu,\varnothing)$ in the open triangle
each length of the ordinary shape occurs at most twice and
\begin{equation}\label{eq:line}
                        2\gamma=\Delta(P)-\Delta(Q).
\end{equation}
In particular the two ordinary tabloids determine the word
on this profile.
\end{theorem}
\begin{proof}
By \eqref{eq:ordinarymult} a repeated length has multiplicity
two and carries both marks. Corollary~\ref{cor:elig} gives
equality of its two weights. Apply \eqref{eq:middle}.
\end{proof}
\section{The finite reference column}\label{sec:finite}

\subsection{Finite symbols and the change of rank}

For a finite signed group use the sign ratio $z\ge0$. The Tits
convention for a bipartition is the one in
Lemma~\ref{lem:schur}. We use geometric labels for insertion,
obtained by tensoring with the full sign character. Thus the Tits
pair $(\beta^t,\alpha^t)$ has geometric label $(\alpha,\beta)$.
This convention assigns the column to the finite longest permutation
in ordinary insertion. For $r<z<r+1$ the finite ordinary shape $B$
in \eqref{eq:finitewindow} has
\begin{equation}\label{eq:runner}
             D_B=(2D_\alpha+r+1)\sqcup(2D_\beta-r).
\end{equation}
In particular it has core $\delta_r$. The two tableaux in
\eqref{eq:finitewindow} distinguish the finite rows and columns and
every pair of the corresponding domino tableaux occurs. These are
the finite type $B$ theorem \cite[Theorem~1.1, Proposition~2.1]{TD}
and the conversion \cite[Theorem~3.3]{BGIL}. For the character and
quotient conventions see \cite[\S\S2.5--2.7]{ZF}. Formula
\eqref{eq:runner} follows by starting at $\delta_r$ and moving
one bead by two at a domino addition. A new box of content $i$
on the two runners moves a bead to $2i+r+1$ or $2i-r$.
In coordinate convention the input is the inverse signed
permutation, so the recording tableau gives the right cell.

We give a detail about realizing the reference tableaux of
Section~\ref{ss:ref}. In the finite window the first and last
single deletions separately give the same shape. Indeed negative
reversal exchanges them, and the two orders of the reversed
core blocks are related by Knuth and dual Knuth moves inside
an interval of consecutive positions and values. These moves
preserve shape on either larger word. The end of the slide
deleting the smallest recording label is consequently the
corner of the largest label. Deleting the largest first makes
the slide stop one step earlier. The two lost boxes form a
domino, and the tableau left over is the recording tableau on
the intervening interval. This gives an injection from possible
recording tableaux to domino chains starting at the prescribed
core tableau. Apply the same argument to the inverse for the
insertion tableaux. The sum of the squares of the chain counts
over shapes is $2^e e!$ in signed rank $e$, by the two-runner
bijection with standard bitableaux. The ordinary pairs already
account for $2^e e!$ different words. Hence every pair of chains
is realized, with the reverse slides stated there.

\begin{lemma}[Finite family]\label{lem:finitefam}
At $z=s\in\Z_{\ge0}$ a finite two-sided cell is specified by the
charged union $(D_\alpha+s)\sqcup D_\beta$. If it has $2u+s$ singles,
each simple block in its leading algebra has trace weight $2^{-u}$.
A finite word of either incident shape $B$ has, after translating
the charged union by $-m$, the family
\begin{equation}\label{eq:floor}
        \left\{\!\left\{\left\lfloor\frac{B_j-j+h}{2}\right\rfloor:
                                      j\ge1\right\}\!\right\},
                    \qquad s=2m+h .
\end{equation}
This is also the family at sign ratio $h$ of the finite word
enlarged by the signed tail $p(L_s)$.
\end{lemma}
\begin{proof}
We include the finite argument in order to identify the family
on the \emph{specified} word. For a Tits pair the exponents of
the commuting Murphy operators are $z+2i$ on the first diagram
and $-z+2i$ on the second. Here we use all exponents with their
signs, without taking absolute values. Finite orthogonal projection
onto an exponent multiset has a diagonal leading matrix on standard
coordinates. Indeed take the product \eqref{eq:cutoff} with permutation
orbits in the Murphy operators and use even powers. The operators
are commuting self-adjoint standard sign changes. Their inverses
are integral Laurent expressions. The same argument as for
\eqref{eq:indicator} applies, using finite Schur orthogonality.
Inside an open interval the list specifies the two diagrams.
At the integer it specifies the charged union by \eqref{eq:bead}.
Grouping aligned exponents as in Section~\ref{sec:heights} proves
specialization of the word. At zero one can reflect the sign
parameter and interchange the runners.

For precision, a finite simple $F$ contributes its leading
representation on the section of degree $\frac12\deg_v s_F$.
The finite trace pairing is the sum of the ordinary matrix pairings
with weights the reciprocals of the leading Schur coefficients.
These statements follow by scaling the finite trace decomposition
and comparing the canonical degree sections as in
\cite[\S4]{TB}. They apply also to the zero-weight extension by
the same calculation. Thus a diagonal family projection, being
central in the leading algebra, separates the cells. Replacing $h$
by $s$ in the running-excess count of Lemma~\ref{lem:schur}
gives weight $2^{-u}$. A column unit has trace one, so the sum
of multiplicities in its character is $2^u$.

Here is a short connectivity argument. Within the union distribute
the singles in the two rows with $u+s$ in the first. Two distributions
differing by the interchange of two consecutive unlike singles
occur together in a column character. To prove this use induction
on the size. Read positions in increasing order. If a vacancy
precedes a single, choose such a pair with only doubles between
and move that single down to the vacancy. If a single precedes a
double with only vacancies between, move the bead of the missing
colour down from the double to the single. These operations preserve
the order and number of singles. On branching down to the smaller
family the assignments correspond with multiplicity one. Exactly
one bead crosses each intervening gap. Through a run of doubles
the moves must start next to the vacancy, and through a run of
vacancies they start at the double. Their colour is forced.
Conversely induction back and projection to the given family
gives the indicated distributions once for each occurrence in
the smaller character. Parabolic induction is a sum of cell
characters by the coset filtration \cite{Geck}. The multiplicity
sum $2^u$ leaves exactly one column character in this family.

If neither reduction is possible, the singles are consecutive
between doubles and vacancies. Make the chosen two into a double
below a vacancy. Choose a smaller column containing the prescribed
remaining assignment. Induction back adds the two possibilities
and the multiplicity sum is $2\cdot2^{u-1}$. Again this is one
column. When $u=0$ there is only one assignment. These arguments
also apply to the extension at zero. Adjacent interchanges connect
all distributions. Columns sharing a simple constituent have a
nonzero corner in the complex leading algebra, proving connectivity.

Switching to geometric labels sends the multiplicity function of
a Tits union at charge $s$ to $f(j)\mapsto 2-f(s-1-j)$, since
$D_{\alpha^t}=\{-1-i:i\notin D_\alpha\}$. The family is thus well
defined in either convention. Taking the two floors in
\eqref{eq:runner} at $r=s-1$ or $s$ gives
$(D_\alpha+m+h)\sqcup(D_\beta-m)$, proving \eqref{eq:floor}.

It remains to check the actual enlarged word. Apply the signed
map of Proposition~\ref{prop:quot} in finite type, using symmetric
functions of the Murphy operators. The outside operators are
the standard lifts of the small sign changes. The inside ones
have the fixed eigenvalue multiset of $E$. This substitution is
valid before reduction for the separate inside symmetric coefficients
and after reduction for the total expression. In Tits coordinates
the marked union has doubles below $-m$ and singles from $-m$ to
$m+h-1$. It is the union of the empty rows of charges $m+h,-m$.
The outside content progressions start at $s,-s$, adding precisely
the changes of occupied positions for these two charges, by taking
the first differences \eqref{eq:bead}. Thus a small Tits pair
$(\alpha,\beta)$ gives the large union
$(D_\alpha+m+h)\sqcup(D_\beta-m)$. More explicitly, use the even
Murphy powers in the finite separating products above, appending
the fixed inside list on the small side. These are bounded
projections to the corresponding unions up to arbitrarily small
error, and are matched modulo two. Projecting the result on
$N_{\tilde w}C_p$ to $\tilde wP$ and applying $\rho_E$ equates
the two zero-one indicators as in Lemma~\ref{lem:match}.
Transposing and interchanging the two diagrams retains the
translated charges. This proves the assertion for geometric
labels.
\end{proof}

\subsection{Two finite factors}
The following is the finite calculation we need from
\cite[\S35, in particular (35.2)--(35.4)]{X}. If the zero-end
factor has ordinary rank-zero shape $A$ and the other factor has
ordinary rank-$r$ shape $B$, then at either adjacent signed vertex
$s=r,r+1$ the enlarged shape is obtained from
\begin{equation}\label{eq:Z}
 Z_j=A_j+B_j+\frac{(-1)^{j-1}}2
                 \bigl((-1)^{h+1+B_j}-(-1)^{A_j}\bigr).
\end{equation}
Sort $Z_j-j$ in decreasing order and restore the index, using
sufficiently long even padding. Indeed the two charged unions in
the equal signed group are given by Lemma~\ref{lem:finitefam}.
On a factor with sign $h'$ and ordinary input $\rho$ the special
pair is
\[
       X_i=\left\lfloor\frac{\rho_{2i-1}+1-h'}2\right\rfloor,
       \qquad
       Y_i=\left\lfloor\frac{\rho_{2i}+h'}2\right\rfloor.
\]
It is obtained by distributing the decreasing symbol alternately.
Take $h'=0,h$ on $A,B$, respectively. Truncated induction adds the
two ordered pairs componentwise, taking the minimum-degree extension
at a zero end. Interleaving $2X_i+h-1,2Y_i-h+1$ for the sum gives
\eqref{eq:Z}. Only the uncoloured answer is needed. This use of
the equal finite calculation specifies the two finite cells before
applying the affine correspondence.

\begin{lemma}[Reference]\label{lem:reference}
For each assigned pair $(\lambda,\mu)$ of total size $k$, the
partitions \eqref{eq:AB} have cores $\varnothing,\delta_r$ and
$k_0+k_1=k$. The finite cell determined by these two shapes at a
point of \eqref{eq:triangle} is contained in the ambient profile
$(\lambda,\mu,\varnothing)$. For fixed $D$ the various assignments
give precisely the finite cells of the triangle lying in one
finite two-sided cell $\Phi$ at $c=0$. The cut $k_0$ and $B$ are
independent of the assignment.
\end{lemma}
\begin{proof}
Call positions in the first case of \eqref{eq:slots} high and
the others low. The $l_i$ run once through the nonnegative integers.
The excess of high places over low places is $2\lceil r/2\rceil$
by charge zero in both diagrams. There are an even number of places
and equally many signs of either kind. The lists in \eqref{eq:AB}
are nonnegative and decreasing, since enough smaller positions
remain for the subsequent singles. At a new site $j+t$ is odd.
Regarding the signs $H_j$ as numbers we get
\begin{equation}\label{eq:parities}
       (-1)^{A_j}=(-1)^{j-1}H_j,\qquad
       (-1)^{B_j+j}=(-1)^{l_i}.
\end{equation}
For an even number of padded rows the black minus white count,
with a black northwest box, is $\frac12\sum_j(-1)^{\rho_j+j}$.
It is unchanged under domino removal and distinguishes the
staircase cores. The count is zero for $A$ and
$(-1)^{r+1}\lceil r/2\rceil$ for $B$, because high $l_i$ have parity
$r+1$ and low $l_i$ parity $r$. This gives the cores.

At $O$ the ordinary rows prescribed by \eqref{eq:ordinarymult}
are $l_i+\ind{H_j=+}$ in this order. A high place uses a bead
in its own row, and a low place uses a vacancy in the opposite
row. At an odd shift one central zero may be suppressed. The sum
of the lengths is $2k+|\delta_r|$. These are precisely the rows
of $A+B$, proving the size assertion. In the actual ordinary
window cut the circle at the outside edge of the half-integer
block. The two finite permutations are now a direct sum, with
the core in the integer block. Their shapes add row by row, so
the actual third shape is $A+B$.

On the two signed sides the desired lengths at a high place are
$(l_i,l_i+1)$ and at a low place $(l_i+1,l_i)$, by \eqref{eq:fold}.
In \eqref{eq:Z} the correction to $A_j+B_j$ is zero when this
sum has parity different from $s$ and $-H_j$ otherwise, by
\eqref{eq:parities}. These are exactly the required rows.
The shifted sequence is decreasing on the indicated places.
Any residual zero tail in the orthogonal case has pairs $-1,1$
before the shifted sorting and gives zeros afterwards.
Algorithm~\ref{alg:profile} now gives the prescribed profile.

Finally a single at row $j$ has $A_j-j=t-j$ or $t-j-1$, with
$t-j$ odd. A double gives two consecutive beads in one quotient
position. The quotient positions decrease strictly between
distinct sites. Thus the union $\{\!\{\lfloor(A_j-j)/2\rfloor\}\!\}$
has exactly the stated singles in the indicated order, independent
of the choice of signs. The sign $+$ chooses the odd bead.
All balanced choices give the same total size. Lemma~\ref{lem:finitefam}
gives precisely one cell on closing the zero end, and every
distribution of the singles has been used. This proves the claim.
\end{proof}

\subsection{The records at zero}\label{ss:zero}
For later use, a row $G$ of $\Phi$ is named by $(D_0,T_1)$ in
Algorithm~\ref{alg:read}. The finite rule at the zero end is
\cite[Lemma~2.1]{ZF}, with the two sides interchanged on coordinate
windows. For the particular diagrams $A$, the variable boundary
squares are exactly the marked sites in \eqref{eq:AB}. By
\cite[Algorithm~10.1, Lemma~53.2]{X} they are paired by the
independent open paths described above. That proof treats precisely
the unstarred $A$ construction here, which has empty core for all
$r$. It also explains the reduction in ranks below four by padding
with fixed letters. In rank one the two possible orientations are
interchanged by the zero letter. At the positive end use
\eqref{eq:finitewindow} and the finite nonintegral theorem.

Consequently $G$ contains exactly one fine row for each assignment
choosing one site of each matched pair, and no others. Denote this
set of assignments by $\cT_G$. It has size $2^p$. The normalized
tableau retains any closed cycles, so different copies of a matching
are distinguished. For two finite indices $G,F$, the finite corner
has precisely one element for each assignment in
$\cT_G\cap\cT_F$, by finite domino inversion in the two factors.
In particular all finite diagonals have size $2^p$. The alternating
assignment belongs to every $\cT_G$.
\section{Comparison of individual records without free rows}\label{sec:discrete}

In this section fix $r<x<r+1$ and residual rank $k$. The term
\emph{fine} refers to the open triangle \eqref{eq:triangle} and
\emph{coarse} refers to its side $c=0$ on the full group $W$.
The latter still contains the extra zero-weight reflection.
In particular retaining a choice of signed finite factor in the
fine data can overcount the required records.

\subsection{The fine matrix}
When a height consists only of discrete representations, its
coordinate subspace is finite with dimension
$\sum_\sigma m_\sigma^2$, where $m_\sigma=\dim\pi_{\sigma,v}$
and the sum is over those representations.
Indeed the actual regular spectral projection has this rank by
Plancherel. Its distance from the constant coordinate projection
tends to zero in operator norm by \eqref{eq:indicator}.
Two orthogonal projections at distance less than one restrict
injectively to one another's images. Consequently \eqref{eq:norm}
identifies the complex height algebra with the full direct sum
of the matrix algebras.

\begin{proposition}\label{prop:fine}
On a fine profile $(\lambda,\mu,\varnothing)$ the occurring
ordinary recording tabloids label the rows without repetition.
The same set labels the columns. Every pair occurs once,
with the weight \eqref{eq:line}.
\end{proposition}
\begin{proof}
There is one matrix algebra of size $m_\sigma$. By
Lemma~\ref{lem:mass} every signed unit has rank one. They sum
to the identity, so there are $m_\sigma$ rows and every
intersection has dimension one. Distinct recording tabloids
belong to different rows by refinement at $O$ and
Corollary~\ref{cor:apex}. There are at most $m_\sigma$ such
tabloids, and the same set occurs on the other side by inversion.
By Theorem~\ref{th:line} a pair gives at most one element.
All $m_\sigma^2$ elements must therefore give distinct pairs
in a square of size at most $m_\sigma$. This proves the assertion.
\end{proof}

\subsection{Full finite corners at the zero end}
Take a coarse label $(D,\varnothing)$. Let $K$ be its leading
algebra and $L$ the finite leading algebra of $\Phi$ in
Lemma~\ref{lem:reference}. Write $p_G$ for a finite row unit.
It is an ambient row unit by P12, since the identity coefficient
of its canonical element is unchanged. Restriction of canonical
products gives a based inclusion $L\subset K$. This inclusion
need not send the full finite unit to the full ambient unit.

\begin{lemma}\label{lem:full}
Every simple matrix block of $K_\C$ contains the image of exactly
one simple block of $L_\C$, with multiplicity one on its support.
In particular
\[
                  p_G K p_F=p_G L p_F
                    \qquad(G,F\text{ finite indices}).
\]
\end{lemma}
\begin{proof}
Both algebras have $\binom{2p}{p}$ simple blocks. For $K$ these
are the discrete assignments by \eqref{eq:list} and
\eqref{eq:norm}. For $L$ the first factor has these assignments
by Lemma~\ref{lem:finitefam}, and the second has one simple
block. In both algebras the trace on a rank-one projection in
any block is $2^{-p}$. Since the inclusion preserves the trace,
a finite simple block can act on only one ambient block and
there with multiplicity one.

We verify that every ambient block is reached. Follow its
discrete datum into the open triangle, keeping $x$ fixed and
moving $c$ a small positive distance. Both signed shifts remain
nonintegral. The generic formal degree of this discrete family
does not vanish at $c=0$, so the representation is continuous
there by \cite[Theorem~1.1(d)--(g)]{CO}. At fixed numerical $v>1$
the finite Tits multiplicities in its restriction to $W_I$ are
locally constant, by the continuous finite simple projections.
This applies at the endpoint too. The multiplicities are also
constant along the ray by the same argument.

In the triangle choose a finite distinguished element of
the cell with the prescribed assignment of
Lemma~\ref{lem:reference}. It belongs to the ambient profile,
hence acts nontrivially in its leading representation.
The finite simple of this shape must occur in the ordinary
restriction. To justify this inference, every occurring finite
simple has degree at most the ambient degree, by the bounds
\eqref{eq:f} on its finitely many standard matrices and attainment
of the finite Schur degree. On scaling by the ambient degree,
the leading finite action is the sum of its equal-degree
constituents with their restriction multiplicities. This can be
seen by taking a convergent subsequence of unitary changes of
basis on the finite restriction. In particular a nonzero action
on the indicated finite unit requires that constituent.

On returning to $c=0$ this Tits label belongs to $\Phi$, by
\eqref{eq:floor}. Its degree is the ambient degree there by P12
and Lemma~\ref{lem:reference}. The same leading restriction
argument shows that $L$ acts nontrivially on the desired ambient
block. This proves surjectivity on blocks and hence the bijection.
Inside each block the action on the finite support is the full
matrix algebra. The asserted equalities follow over $\C$,
and integrally since all corners are spanned by subsets of the
original basis.
\end{proof}

\subsection{Transport and uniqueness}
For a word $v$ write $[v]$ for its leading basis symbol in the
following argument. For $t$ shortest modulo $W_I$, $tu$ in
the fixed height and $z\in\Phi$, we have
\begin{equation}\label{eq:coset}
 [tu][z]=\sum_{u'\in\Phi}
       \bigl[[u']\bigr]\bigl([u][z]\bigr)_L\,[tu'] .
\end{equation}
The double brackets mean coefficient extraction, and the right
side is zero for $u\notin\Phi$. Every term on the right with
nonzero coefficient belongs to the height. This is the coset
comparison of \cite[Proposition~52.1]{X}. Indeed take the
orthogonal finite family projector $P_\Phi$. Right multiplication
by $v^{-A(H)}P_\Phi N_z$ is bounded on the full standard basis
and has the indicated finite leading action in every coset.
It commutes with the ambient height projector on the left.
Also $P_\Phi N_z=N_z+o(1)$ on its finite span and the two degrees
agree by P12. Projecting the product on the left and using
\eqref{eq:product} proves \eqref{eq:coset}.

\begin{proposition}\label{prop:residual}
The coarse rows are parametrized without repetition by
\[
  (t,G),\qquad t\in W^I,\quad G\text{ a finite row of }\Phi,\qquad
                 t d_G\text{ has label }(D,\varnothing).
\]
The test may use any finite element of row $G$ in place of $d_G$.
Each such row contains exactly one fine row for each
assignment in $\cT_G$ and none for the others. Every two
coarse indices have a nonempty intersection in $W$.
\end{proposition}
\begin{proof}
We give the transport argument of \cite[Proposition~52.2]{X}
to make the uniqueness of the prefix explicit. For an ambient
row $i$ take a simple block on which $p_i$ is nonzero.
Lemma~\ref{lem:full} gives a finite column $F$ meeting the
same block. Choose $[x]\in p_i K p_F$ and write $x=tu$.
By \eqref{eq:coset}, $u\in\Phi$ has column $F$. Write $G$ for
its row. The coefficient of $[d_G]$ in $[u][u]^*$ is $n_G$.
Thus $U_i=n_G[td_G]$ belongs to $p_i K p_G$, by the same coset
formula. For every basis vector $b$ of $p_G L p_G$,
\[
       \langle U_i^*U_i,b\rangle
       =\langle U_i,U_i b\rangle
       =\langle p_G,p_G b\rangle .
\]
Here \eqref{eq:coset} identifies $U_i b$ with the corresponding
prefixed vector. Lemma~\ref{lem:full} gives $U_i^*U_i=p_G$.
The projection $U_i U_i^*$ has squared norm one and inner
product one with $p_i$, so it equals $p_i$.
Multiplication by these partial isometries identifies
$p_i K p_j$ isometrically and integrally with the finite
corner $p_G L p_{G'}$. In particular the identification is a
signed basis bijection.

Conversely any successful $t d_G$ gives such a partial isometry
by the same proof. Formula \eqref{eq:coset} with finite words
of row $G$, and then with their adjoints, shows that success is
independent of the chosen word. If two choices $U,U'$ give the
same row then $U^*U'$ is a signed basis vector of the full finite
corner between their two finite indices. Since $U'=U(U^*U')$,
\eqref{eq:coset} forces the same prefix and the same finite row.
This proves uniqueness. All corners are nonempty by the last
assertion of Section~\ref{ss:zero}. Thus the whole height is one
coarse two-sided cell.

It remains to identify the individual fine rows in $i$. Suppose
a fine row of assignment $A'$ occurs in it. Use
Proposition~\ref{prop:fine} to meet the fine column of the finite
reference $z$ for $A'$. Its unique element is exactly
\eqref{eq:substitute} by Theorem~\ref{th:line}. The finite suffix
lies in the fine column of $z$ by parabolic restriction. At $c=0$
it lies in $\Phi$, and the prefix and finite row are exactly
$(t,G)$ by the preceding paragraphs. Thus $A'\in\cT_G$.
For this assignment there is only one possible finite suffix,
since within $G$ there is one such fine row and the fine column
has been prescribed. This proves that there is at most one fine
row of each of the $2^p$ possible assignments.

If $c_i(A')$ is the number of these fine rows, inversion gives
the same number of fine columns in the opposite column. By
Proposition~\ref{prop:fine} the size of the coarse diagonal is
$\sum_{A'}c_i(A')^2$. By transport to the finite diagonal it is
$2^p$. All the allowed assignments therefore occur. This proves
the proposition and the asserted reading in residual rank.
\end{proof}

Different finite rows can have the same matching.
Algorithm~\ref{alg:read} therefore retains the entire normalized
tableau, including the closed cycles.
\section{Free rows and the pure group}\label{sec:strings}

We now restore the partition $\nu$. All large translations in
this section are used to prove exhaustiveness. None has to be
constructed in Algorithm~\ref{alg:read}.

\subsection{A column at large translation}
Let $l_1,\ldots,l_f$ be the parts of $\nu$ in decreasing order
and let $k=n-|\nu|$. On these consecutive initial blocks and
the remaining signed block take the extended affine Levi with
finite part $\prod_i\Sym_{l_i}\times B_k$.
Denote by $\cP$ the shortest representatives modulo this subgroup
in $B_n$. Such a representative is specified by the images of the
first blocks as ordered signed sets without repetition of absolute
letters. Within each block use the order
$1,\ldots,n,-n,\ldots,-1$. The remaining images are positive
and increasing. Here an image $-j$ means the image of a unit
vector is $-e_j$.

Take an integral vector $\delta$ with constant strictly decreasing
positive levels on the successive blocks and zero on the last
one. In a general linear block of size $l$ use the rotation
$\omega(X)=(X_l+1,X_1,\ldots,X_{l-1})$. Set
$\omega^b=\prod_i\omega_i^{b_i}$ in this subsection, with
$b=(b_i)\in\Z^f$ an auxiliary tuple of powers. For $g,h\in\cP$
and $u$ in the last signed group consider
\begin{equation}\label{eq:deep}
              w_M=g\,t_{M\delta}\,\omega^b u\,h^{-1}.
\end{equation}
Use $h^\circ$ for $h$ with all images of the first blocks
negated and the order in each of those blocks reversed.
The inverse of \eqref{eq:deep} has the same form with
$g,h$ replaced by $h^\circ,g^\circ$, and $u$ by $u^{-1}$.

\begin{lemma}[A deep column]\label{lem:deep}
Appending these strings to the height of $u$ gives the height of
$w_M$ for all sufficiently large $M$. Fix an actual residual
compact family of that height in rank $k$, where here the residual
height means the one before appending. Use its leading map $f^0$
and the induced map $f$ with the new twists. For a fixed leading
element $B$ of the enlarged height, if $B$ acts on $[w_M]$ on
the left by a scalar $\beta_M$, then for sufficiently large $M$
\[
           f(B)\bigl(e_g\otimes f^0([u])\bigr)
                  =\beta_M e_g\otimes f^0([u]).
\]
In this statement $e_g$ is a column vector and the residual matrix
is read column by column. The assertion applies in particular to
any row or two-sided unit, including at an integral vertex.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:column} with this $\delta$.
In the standard columns with fixed $h$ make the
assignment
\begin{equation}\label{eq:assign}
    N_{g t_{M\delta}y h^{-1}}
          \longmapsto e_g\otimes v^{-A_0}\pi_{\rm Levi}(N_y^{\rm Levi}),
\end{equation}
where $y$ is in the extended Levi, $A_0$ is the degree of the
residual family and on a string
\[
        N_j\longmapsto -v^{-a},\qquad
        \theta_{e_j}\longmapsto z_i v^{a(2j-l_i-1)}
\]
in its local coordinates. Thus the rotation has scalar
$(-1)^{l_i-1}z_i$. The limiting image of \eqref{eq:deep}
is $e_g\otimes f^0([u])$ times a nonzero monomial.

If the residual family itself has general linear factors,
the same calculation applies by transitivity of induction.
Indeed the shortest representatives for nested Levi subgroups
multiply to the shortest representatives for the finer cosets,
with additive lengths. The resulting compact frames agree.
In this use the total inducing list includes both the old
and the new twists.

The assignment \eqref{eq:assign} is bounded on the finite support
in question by \eqref{eq:f} and the string character. Apply first
a height projector $Q_H$. On the inducing side its limiting scalar
is one for the appended list. On the standard side the leading
action is diagonal. For a residual family detecting $[u]$ this
forces the height assertion, and such a family exists by
\eqref{eq:norm}. For any residual family at this height apply
$v^{-A(H)}Q_H N_x$ for each symbol of $B$. Its standard action
is bounded with limit the left leading multiplication by
\eqref{eq:product}. The inducing side tends to $f([x])$.
Strict losses remain strict under \eqref{eq:assign}, proving
the assertion after cancelling the rotation monomial.
\end{proof}

\subsection{Which rows occur}
\begin{proposition}\label{prop:inflate}
On the open triangle and also on its open zero side the actual
rows with the given strings are in bijection with pairs $(g,i)$
of a signed placement and a residual row. On \eqref{eq:deep} the
indices are $(g,\rh(u))$ and $(h^\circ,\lh(u))$, using the
corresponding residual indices. Every pair of indices occurs in $W$.
\end{proposition}
\begin{proof}
With nonintegral shifts the free strings are fixed by the height.
Consequently the complete list of inducing families at this height
is obtained from all the residual discrete families by adjoining
just those strings. Use their induced frames, with compatible
residual frames in \eqref{eq:f}. Let $p$ be any enlarged row unit.
In Lemma~\ref{lem:deep} take $u=d_i$ for each residual unit and
take all $g$. Since the action of $p$ on a standard symbol is
zero or one, $f(p)$ is a sum of the projections
\begin{equation}\label{eq:blockunit}
                      E_{gg}\otimes f^0(p_i)
\end{equation}
in those frames. Indeed its action on their images has the same
zero-one reading at all assignments and all twists by the
standard-coordinate calculation. These projections sum to the
identity and are mutually orthogonal.

Each summand \eqref{eq:blockunit} has squared norm one in
\eqref{eq:norm}. By Lemma~\ref{lem:mass} the residual trace
weights have not changed and the added Weyl measure has total
mass one. Since $\|p\|^2=1$ exactly one summand occurs. The row
units sum to the identity, so every pair $(g,i)$ occurs once.
Now use any residual $u$ in Lemma~\ref{lem:deep}, and a family
detecting it, to obtain the stated row. Inversion gives the
column. Since every residual pair occurs by
Propositions~\ref{prop:fine} and \ref{prop:residual}, the two
choices of placement and a suitable $u$ give any prescribed pair.
This also treats residual rank zero with one empty index.
\end{proof}

\begin{proof}[The chamber records]
At a fine profile choose $u$ with the desired residual row and
take a word \eqref{eq:deep}. Its outside strings in the ordinary
window are increasing periodic bijections of well-separated
positive and negative slopes. Its middle permutation is the
ordinary window of $u$ with the same added core. By the
separated-row formula \cite[Theorem~33.3]{X} the recording
tabloid is obtained by sorting \eqref{eq:undo} from the actual
rows $A_i$, the residual tabloid and the reflected rows.
A positive image at coordinate $j$ has its positive slope at
$N+1-j$, a negative image at $j$. This proves \eqref{eq:arms}.
The separated-row argument applies with the marked middle since
it is an arbitrary bounded periodic permutation in that formula.

Any other element of the same fine row has the same tabloid by
refinement at $O$ and Corollary~\ref{cor:apex}. Conversely the
reversed exchanges recover both the placement and the residual
fine tabloid, hence the fine row. At $c=0$ the same deep
representative has the same placement and the coarse residual
row containing the fine one. Refinement at this edge now
identifies the coarse row of the original word.
Proposition~\ref{prop:residual} gives exactly
Algorithm~\ref{alg:read}. This proves both directions of the
one-sided tests. By Proposition~\ref{prop:inflate} each coarse
height is one two-sided cell in $W$.
\end{proof}

\subsection{The parity restriction}
The signed units are even in the crossed product. If there is
a free string, changing one rotation power by one in
\eqref{eq:deep} reverses translation parity, without changing either
end. Thus every intersection has an even element. With no strings
and $p>0$, the same assertion follows from an odd central
involution of the residual algebra. We give the calculation.

At $c=0$ the central elementary functions in the Bernstein
variables and their inverses detect the phase product on any
complete level of a regular discrete height. Indeed normalize the
elementary function at a strict break by the sum of the highest
degrees. Its limit gives their product. The quotient at consecutive
breaks is the desired level product, since both products are signs.
Use \eqref{eq:cutoff} to localize these functions, with a gap
dominating all discarded degrees. The leading multipliers act by
those scalars in \eqref{eq:norm}, by applying the bounded expressions
to the height unit. At the absolute level of content $j$ the
product is $(-1)^{b_j^\mu}$, with $b_j^\mu$ its number of boxes
in the second diagram. Hence for a single site $i$ the ratio at
$i,i+1$, multiplied by $(-1)^{\ind{i<0}}$, gives
$(-1)^{\ind{i\in D_\mu}}$, by \eqref{eq:bead}. An empty level
has product one. This central multiplier squares to one. Under
$t_w\mapsto(-1)^{\partial w}t_w$ the Bernstein coordinates are
negated, interchanging the two diagrams. The multiplier changes
sign since the site is single. It therefore gives an invertible
map between the two parity spaces of every nonempty corner.

When $p=0$ and $\nu=\varnothing$, each corner on $W$ consists
of one signed matrix entry. In \eqref{eq:AB} the first block is
empty, and the finite reference is entirely in the ordinary finite
signed subgroup on the last nodes. Thus the translation parity of
the unique entry in row $(t,G)$ and a finite reference column is
$\partial t$. Multiplying through this column shows that the
parity of an arbitrary entry is the sum of its two index bits.
Left multiplication by $r_0$ on a reference column interchanges
the two classes of rows. This is the action of the fork
automorphism on row names. Passing to $U$ leaves exactly the two
full diagonal blocks. In the other cases all rows and columns
are connected after taking the even part. This proves the chamber
assertion of Theorem~\ref{th:shapes}.

\begin{corollary}[Cell intersections in a chamber]\label{cor:corner}
Take a row and a column in one two-sided cell of $U$.
If $\nu\ne\varnothing$ their intersection is infinite.
Otherwise let $c$ be the number of circles formed by the union
of their two open-path matchings on the $2p$ singles. A common
edge, taken twice, counts as one circle. Then the intersection
has size
\[
                \begin{cases}
                 1,&p=0,\\
                 2^{c-1},&p>0 .
                \end{cases}
\]
In particular for $p>0$ a row meets its inverse in $2^{p-1}$
elements when there are no free strings.
\end{corollary}
\begin{proof}
With a free string take all sufficiently large even $M$ in
\eqref{eq:deep}, adjusting one rotation once for parity.
The resulting words are distinct. With no strings,
Proposition~\ref{prop:residual} gives one element of $W$ per
common assignment. The union of the matchings is a disjoint
union of alternating even circles with two choices on each.
Thus the corner has dimension $2^c$. For $p>0$ the odd central
involution divides this dimension equally between the two
parities. For $p=0$ the two records have the same colour by
hypothesis and the unique entry is even.
\end{proof}
\section{The parity of the row energy}\label{sec:energyproof}

We finish the proof of Theorem~\ref{th:one}. No formula for
the bits in Algorithm~\ref{alg:one} has entered the chamber
comparison so far. We have used the three lists and, in the
residual rank, Theorem~\ref{th:line}.

At an occurring tabloid $T$ define the following actual bits
$\beta_l(T)$ on the diagonal $(T,T)$. At a positive even
multiplicity use one if the decreasing direction of $t$ permits
a double mark, zero otherwise. At odd multiplicity use the low
mark $q_l^+$ for $S_+=r+1$ and the high mark $p_l^-$ for $S_-=r$.
By Theorem~\ref{th:cut} these bits depend just on the tabloid.
Equivalently read the diagonal at weight zero, where every
even group has contact. We will identify $\beta_l$ with $\chi_l$
in \eqref{eq:bit}.

\subsection{A reference for a prescribed set of bits}
For each sign put
\[
   D_\epsilon=\sum_{l-1\equiv S_\epsilon\bmod 2}
                    (p_l^\epsilon-q_l^\epsilon).
\]
Only odd groups contribute. For an even shift $S$ this sum is
$S/2$. For an odd shift it is $\lfloor S/2\rfloor$ or
$\lceil S/2\rceil$, according to the fixed position, by the
charge equation in Algorithm~\ref{alg:one}. In particular, if
$H=\ell(\tau)\bmod2$, then $D_+-D_-=H$. Indeed this difference
is zero or one and has the parity of the number of odd
multiplicities.

\begin{lemma}\label{lem:parityref}
Prescribe the bits at odd groups subject to these charge conditions,
and arbitrary bits at the positive even groups. There is an
ordinary tabloid of shape $\tau$ for which these are both the
actual bits and the energy bits.
\end{lemma}
\begin{proof}
Write $\beta_l$ for the prescribed bits and $i_l$ for the
first row of length $l$. Form two partitions $A,B$ with
$A+B=\tau$ rowwise, both constant on every length group, requiring
\begin{equation}\label{eq:prescribe}
                        i_l-1+A_{i_l}\equiv\beta_l\bmod2 .
\end{equation}
Starting at zero and visiting the lengths in increasing order,
increase the part of $A$ by one precisely when its required
parity changes. The complement to the length is weakly increasing
as well. For the checkerboard difference
$c(\rho)=\sum_{\rho_j\ {\rm odd}}(-1)^{j-1}$ the alternating sums give
\[
 2c(A)=H-D_++D_-,\qquad
 2c(B)=H-(-1)^r(D_++D_-).
\]
In fact each even group cancels, and at an odd group the sign
$(-1)^{i_l-1+A_{i_l}}$ is $p_l^+-q_l^+$ or $q_l^--p_l^-$.
These values are $2c(\varnothing)$ and $2c(\delta_r)$,
respectively. Hence $A,B$ have cores $\varnothing,\delta_r$.

Take finite involutions of these shapes on the two blocks of
ranks $|A|/2$ and $(|B|-|\delta_r|)/2$ as in
Section~\ref{ss:ref}. At the cut between the blocks the ordinary
window is the finite direct sum in order $B,A$.
Thus its shape is $\tau$ and its two tableaux agree.
Its weight is zero, either by finite RSK or by the idempotent
matrix unit in the permutation parabolic. Simultaneous rotation
of positions and values preserves the zero weight on a diagonal,
by \cite[Definition~5.2, Proposition~5.5]{KP}. Call the tabloid
at the original cut $T$.

We compute the parity there. Let $b=|A|/2$ and $T^\circ$ be the
finite recording tableau at the cut just used. The position
rotation $\mathcal R_b f(i)=f(i+b)$ takes the original recording
tabloid to $T^\circ$. A simultaneous change of values has no
effect on the recording tabloid. By the same rotation rule,
$\mathcal R_{-b}$ subtracts, in the weight group of length $l$,
the number of last $b$ letters of the alphabet in the first
row of this group before rotation. Its inverse adds the
corresponding number of first $b$ letters.
Compare $\iota\mathcal R_{-b}=\mathcal R_b\iota$ on a window
with recording tableau $T^\circ$, using the reflection formula
preceding \eqref{eq:sigmaordinary}. The insertion term cancels.
Writing $i=i_l$ gives
\[
 \Delta_l(T)=\Delta_l(T^\circ)
       +\#\{z\in T^\circ_i:z>N-b\}
       -\#\{z\in(\Ev T^\circ)_i:z\le b\}.
\]
The first term is zero. For a standard tableau each row is
matched to the shorter row below by columns, and the reversed
complementary exchange calculation has zero energy. The final
$2b$ letters in $T^\circ$ give the tableau of $A$.
The first $2b$ in $\Ev T^\circ$ give its evacuation, since
reversal and complementation exchange the direct summands.
The finite word on $A$ is symmetric, so this tableau is
self-evacuating. The two counts therefore sum to $A_i$.
This proves the claimed energy parity.

For the actual bits use the two signed endpoints
in \eqref{eq:Z}. In moving to $s=r$ only the lengths
$l\equiv r\bmod2$ change, and the relevant shift $r+1$
decreases. In moving to $s=r+1$ the other lengths change and
the shift $r$ increases. In either case the first change on
a group before sorting is $-(-1)^{i_l-1+A_{i_l}}$, with
alternating changes after it. The shifted sorting cancels
an adjacent decrease followed by an increase. Thus an odd
group has one net increase for bit one, one net decrease for
bit zero. An even group has both changes for bit one and
neither for bit zero.

These changes determine the marks. Indeed under a unit increase
of its shift a high mark moves to length $l+1$, a low mark to
$l-1$, and the two moves reverse under a decrease. This follows
directly by following the occupied and vacant sites in
\eqref{eq:marks}, with a zero length suppressed.
The changed lengths have the same parity, so their departures
are read from the loss of multiplicity. At a single departure
its sign follows from the change at $l+1$, after the departure
at $l+2$ is known. Descend from the largest affected length.
An extra length one from a formerly fixed site cannot affect
this test. Thus the actual bits are exactly the prescribed ones.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:one}]
Take any occurring $Q$. Choose the reference $P$ of
Lemma~\ref{lem:parityref} with the same actual odd bits and
the \emph{opposite} actual even bits. Both diagonals admit the
fine profile with these odd choices and no double marks, by
taking all middle pairs strictly separated in
Corollary~\ref{cor:grid} and using Theorem~\ref{th:cut}.
The charge equations fix any omitted central site, so the
two profiles are indeed equal. By Proposition~\ref{prop:inflate}
and the chamber record proof, there is an entry of this profile
with this pair of tabloids in $W$.

At an odd group \eqref{eq:middle} forces $\Delta_l(P)$ and
$\Delta_l(Q)$ to have the same parity. At an even group they
must have opposite parity. Otherwise Corollary~\ref{cor:grid}
permits an entry with contact there, which by Corollary~\ref{cor:elig}
would give a direction permitted at both ends. Thus
$\beta_l(Q)=\chi_l(Q)$ for all $l$. Corollary~\ref{cor:elig}
now gives the two formulae in Algorithm~\ref{alg:one}.

For the weight formula use \eqref{eq:middle}. At odd size
remove the central zero after centring. In an even group with
a double mark remove the middle pair of zeros. In both cases
the remaining upper half consists of arbitrary weakly decreasing
nonnegative integers. At an even group with no marks there
are three possibilities. With two zero bits the upper half
is integral and may end in zero. With different bits it is
half-integral and at least $1/2$. With two one bits it is
integral and at least one, since contact would force a double
mark. Subtraction of the stated half-sum gives \eqref{eq:symmetric}.
Corollary~\ref{cor:grid} proves the full converse in $W$.
\end{proof}
\section{Connectivity at an integral ratio}\label{sec:wall}

Fix $s=2m+h>0$. Work on $W$ first and use the incident
chamber $s<x<s+1$ without capping the index. By refinement every
chamber cell lies in one wall cell. By Proposition~\ref{prop:projection}
a wall cell is contained in a single height, equivalently a
single $\Lambda=\Lambda_s$. We prove the converse.

\subsection{Which shapes occur}
At an active length $l$ use $j,j'$ in \eqref{eq:marks} and put
\[
      M_l=m_l(\Lambda),\qquad
      \alpha_l=D(j),\quad\beta_l=2-D(j'),\quad v_l=m_l(\nu).
\]
The incident labels are described by
\begin{equation}\label{eq:choices}
 \begin{gathered}
  0\le\alpha_l,\beta_l\le 2,\qquad
  M_l=\alpha_l+\beta_l+2v_l,\\
  \sum_{l\ {\rm active}}(\alpha_l-\beta_l)=
  \begin{cases}
        2m,&h=0,\\
        2m+q,&h=1,\quad q=2-D(-m-1)\in\{0,1,2\}.
  \end{cases}
 \end{gathered}
\end{equation}
At inactive lengths $M_l=2v_l$. Indeed there are $m$ negative
positions on the upper side of the reflection $j\mapsto-1-s-j$.
An odd $s$ gives the additional fixed position. This is exactly the
zero charge condition for the union of the two abacus rows.
Conversely these equations recover the whole union and the free
partition, and \eqref{eq:fold} gives the size. Each resulting
label occurs by the preceding sections.

Let $r_l$ be the number retained in Theorem~\ref{th:shapes} at
an active length, and set $r_l=0$ at inactive lengths. Each
active difference can independently take the values
$-r_l,-r_l+2,\ldots,r_l$. For even $s$ the parity of $R=\sum_l r_l$
is even by the size. For odd $s$ take $2m$ or $2m+1$ according to
the parity of $R$. This proves the condition $R\ge2m$.

\subsection{A small set of labels meets every wall cell}
Call an incident label reduced here if
\begin{equation}\label{eq:reduced}
                    \alpha_l+\beta_l\le2
                           \qquad(l\text{ active}).
\end{equation}
This condition permits a pair of rows to come entirely from
a free string.

\begin{lemma}\label{lem:meets}
Every wall cell in $W$ contains a chamber cell satisfying
\eqref{eq:reduced}.
\end{lemma}
\begin{proof}
Let $e$ be the sum of the distinguished projections of the wall
cell. Choose an actual wall family with $f(e)\ne0$, using
\eqref{eq:norm}. Delete the free strings of this family, retaining
its actual signed discrete datum. By \eqref{eq:marks} and the
survival calculation in Section~\ref{sec:heights}, in the residual
height there is at most one mark of each sign at each active
length. Its augmented partition has only active rows, with at
most two of each length.

In the inducing frame there is a column $e_g$ and a residual
distinguished index $d$ of that height for which
$f(e)(e_g\otimes f^0([d]))\ne0$. Indeed the signed residual units
sum to the identity on the discrete datum. If the residual rank
is zero use the empty word. Apply Lemma~\ref{lem:deep} at the wall.
For all large $M$ the corresponding word \eqref{eq:deep} with
$u=d$ and trivial rotations belongs to the chosen wall cell,
since $e$ acts on each symbol by zero or one.

Use precisely the same word at the incident chamber parameter,
increasing $M$ if necessary for the two fixed calculations.
Its chamber height is the height of $d$ augmented by the removed
strings, again by Lemma~\ref{lem:deep}. At the common endpoint
the chamber reading of $d$ has the residual partition above.
All the added rows contribute free pairs. Hence the chamber label
satisfies \eqref{eq:reduced}. Refinement proves the lemma.
\end{proof}

\subsection{One finite family}
Let $\nu_*$ have $(M_l-r_l)/2$ parts of length $l$.
After removing the corresponding pairs from $\Lambda$, list the
remaining lengths as $L_1\ge\cdots\ge L_R$. They are active and
occur singly or in pairs. The reduced labels all contain
$\nu_*$ among their strings. In rank $k=n-|\nu_*|$ some of the
remaining pairs may still be free.

\begin{lemma}\label{lem:common}
For each reduced choice there is a representative $u v$ of its
residual chamber label, where $u$ is one fixed word on an initial
zero-end block, and all the $v$ lie in one two-sided cell at
ratio $s$ on the complementary finite positive-end block.
\end{lemma}
\begin{proof}
We construct the two ordinary shapes for \eqref{eq:Z}.
For each singleton put $\epsilon_j=\alpha_{L_j}$.
For a pair of length $L$ in rows $j,j+1$ use the following table.
The letter $T$ counts the singleton rows still to be read,
including the current one if single. For odd $s$ count a terminal
singleton zero when $R$ is odd.
\begin{equation}\label{eq:reversepair}
\begin{array}{cc|c|c}
 \alpha_L&\beta_L &(\epsilon_j,\epsilon_{j+1})&(B_j,B_{j+1})\\ \hline
 2&0&(1,1)&(L+1-T,L-T)\\
 1&1&(1,0)&(L+1-T,L-1-T)\\
 0&2&(0,0)&(L-T,L-1-T)\\
 0&0&(0,1)&(L-T,L-T)
\end{array}
\end{equation}
The last line is the free pair. At every pair take
$(A_j,A_{j+1})=(T,T)$. At a singleton take
\[
            A_j=T-1+\ind{T\ {\rm even}},\qquad
            B_j=L_j+\epsilon_j-T .
\]
When $h=1$, adjoin $2-q$ zero places. A single such place gives
$A_j=B_j=0$, and two give $A=(0,0)$, $B=(1,0)$ at the end.
These choices have the prescribed parity by \eqref{eq:choices}.

We check the construction. Distinct positive lengths differ by
at least two. The successive rows of $A$ decrease weakly, and
those of $B$ do too. For example after a pair the second row
is at least $L-1-T$ and the next is at most that number. After
a singleton the next bound is $L-T$. For nonnegativity the
smallest possible positive length is $1+h$, each smaller
positive singleton uses a step of two, and a final singleton
zero uses at most $h$ places. This also gives room for any
terminal row of size one.

All $A_j$ are even for singletons, and pairs have equal entries.
Thus $A$ has empty core. At a positive position
$B_j+j\equiv s+\epsilon_j\pmod2$, since $j+T$ is odd at the
start of a singleton or pair. Consequently the checkerboard
sum $\sum_j(-1)^{B_j+j}$ on the positive positions is
$(-1)^{s+1}\sum_l(\alpha_l-\beta_l)$. When $h=1$ the terminal
positions contribute $2-q$, since a terminal singleton has
even index and a terminal pair starts at an odd index. The sum
is therefore $-2m$ for $h=0$ and $2m+2$ for $h=1$. This gives
core $\delta_s$. Summing the row lengths gives
$|A|+|B|=\sum_j L_j+m+h=2k+|\delta_s|$.

For the common endpoint the raw entries of \eqref{eq:Z} are
$L_j$, and for the next endpoint $s+1$ they are
$L_j+2\epsilon_j-1$. Indeed at a pair the two signs
$(-1)^{j-1+A_j}$ are $+,-$, and at a singleton the sign is
positive exactly when $T$ is even. At the extra zero places
the entries are zero and one, respectively. In the last line
of \eqref{eq:reversepair} the two raw entries at $s+1$ are
$L-1,L+1$. Subtracting their indices, interchanging and adding
the indices back gives precisely $L,L$. All other pairs are
already ordered. Different lengths cannot create a further
inversion since they differ by at least two. The remaining
padded zeros contribute no parts. Thus the two shapes agree
with \eqref{eq:fold} for the desired residual label, including
its free pairs. The two-list rule proves membership.

The shape $A$ is fixed. At a positive row the number
$B_j-j+h$ has parity $\epsilon_j$ and differs from a fixed even
integer by $\epsilon_j$. Its half rounded down is fixed.
For even $R$ the optional $1$ in row $R+1$ when $h=1$ does not
change this floor either. Hence all $B$ have the same family
\eqref{eq:floor}. Choose the same finite zero-end word $u$ for
$A$, and any finite positive-end word $v$ of each required
shape $B$. Lemma~\ref{lem:finitefam} proves the result. When
$k=0$ the only element needed is the empty word.
\end{proof}

\begin{proof}[Completion of the two-sided classification]
Use the representatives of Lemma~\ref{lem:common} after the
blocks of $\nu_*$. With $\delta$ as in \eqref{eq:deep} the words
$t_{M\delta}uv$ have the desired chamber labels by
Lemma~\ref{lem:deep}, using one sufficiently large $M$ for this
finite collection. The prefix $t_{M\delta}u$ fixes the positive
block pointwise. It commutes with its standard parabolic and is
shortest on both sides for that parabolic. The finite left and
right equivalences of the $v$ at $s$ therefore lift to these
words, by the highest coset argument of
Section~\ref{sec:transfer}. Thus all reduced choices are in
one wall cell. Every wall cell at this height contains one of
them by Lemma~\ref{lem:meets}. This proves connectivity on $W$.

If some incident chamber label is unsplit on $U$, its pure cell
is fixed by the fork interchange, as is the pure wall cell
containing it. The crossed product then leaves a single pure
wall cell. Suppose all incident labels split. There can be no
free strings or singles. In \eqref{eq:choices} a multiplicity
four would allow $\alpha_l=\beta_l=2$ to be replaced by
$\alpha_l=\beta_l=1$ and a free pair. Hence only active pairs
remain. If both differences $2,-2$ occur, replace one of each
by two mixed pairs of difference zero. This too would give an
unsplit label. All differences are consequently positive.
At odd $s$ the possibility $R=2m+2$ is excluded by changing
one pair to a mixed pair and decreasing $q$ by two.
Conversely, $m$ distinct active lengths each twice force
every difference to be two and give a unique incident uncoloured
label. The same statement holds on the other side.

In this last case the two diagrams agree and have at most $m$
rows, by the occupied positions in \eqref{eq:choices}. In a
neighbourhood of $s$ all box heights are positive, their pairwise
sums exceed two and their differences are constant. The degree
is linear through the wall. The two-sided continuity argument
after \eqref{eq:product} preserves the entire leading product
and its units on the unique continuing label. In particular
the even part keeps its two blocks. This proves
Theorem~\ref{th:shapes} and the asserted choice of colour.
\end{proof}

\subsection{The last chamber and the necessity of the cuts}
For $x>2n-2$ suppose there are $u$ boxes and $n-u$ string letters.
The box heights are positive and, in decreasing order, the $i$th
is at least $x+2(1-i)$. A negative content requires all the
intermediate higher contents. The boxes therefore precede all
strings. If two such lists had different box counts $u>u'$,
entry $u'+1$ would be at least $x-2u'>2(n-u'-1)$ in the first
and at most $n-u'-1$ in the second. This is impossible.
Even at an integer, the height recovers the box count, contents
and strings. When there are two boxes the sum of their heights
is greater than two. The smallest box exceeds $2(n-u)$, so its
distance from any string level is greater than two. Thus
\eqref{eq:energy} is linear throughout this last region.
The same continuity argument proves constancy of all three
partitions across its integers and justifies the extrapolation
in Corollary~\ref{cor:degree}.

In fact each of the indicated walls is a strict coarsening on
either side. For $m>0$ and $s\le2n-2$, adjoin to $C_s$ the
two lengths $l=1+h$ and $2n-l$. The largest length is new.
At $l$ there are now three rows. Take all other retained rows
high and use either
\[
        (\alpha_l,\beta_l,v_l)=(1,0,1)
                     \quad\text{or}\quad (2,1,0).
\]
Both choices satisfy \eqref{eq:choices} with total difference
$2m$ and give distinct unsplit cells. At $s=1$ take $(2n-2,2)$.
For $n>2$ use two high singletons or one high and one low.
For $n=2$ use one mixed pair or one free pair. These
choices are again distinct. The list of possibilities
\eqref{eq:choices} works on either side of the wall.
Strictness on two-sided cells implies strictness on each
one-sided partition, by inversion and the description as a join.
This proves the necessity of the cutoffs used in the algorithm.

\subsection{Distinguishing adjacent chambers}
Strict coarsening on the wall leaves open the possibility that
the adjacent partitions agree. Here is a witness that also
distinguishes the two open chambers.

\begin{proposition}\label{prop:sharp}
All three cell partitions change across every $s=1,\ldots,2n-2$.
For $s=2m+h\ge2$ let $w_m$ be the longest element of the
parabolic on nodes $0,1,\ldots,m$, of type $D_{m+1}$ with
$D_2=A_1\times A_1$. Then $w_m s_n^h$
belongs to an infinite two-sided cell just to the left of $s$
and a finite one just to its right.
\end{proposition}
\begin{proof}
For $s=1$ compare $s_n$ and $s_ns_{n-1}$. If $b>a$ they are in
one right cell, since the coefficient of $C_{s_n}$ in
$C_{s_ns_{n-1}}C_{s_n}$ is $v^{b-a}+v^{a-b}$ in the dihedral
parabolic. If $b<a$, the reversed calculation puts the product
in the two-sided cell of $s_{n-1}$, whose degree is different.

Suppose $m>0$. The two factors in the witness commute when
$h=1$, as then $n\ge m+2$. By P12 its degree divided by $a$
is $m(m+1)+hx$ for all $x$. In the chamber $r=s$ consider the
profile
\[
         (\varnothing,\rho,\varnothing),\qquad
         \rho=(n-m-h,1^{m+h}).
\]
The two singles are $n-m-h-1$ and $-m-h-1$. In \eqref{eq:AB}
the first has sign $-$ and the second sign $+$. The occupied
double sites have $l=s-1,s-3,\ldots$ down to $1$ for even $s$
and $0$ for odd $s$. The second single has $l=h$.
Consequently $A=(1^{2m+2})$, and $B$ is
\[
  \begin{cases}
    (2n-2,s-1,s-2,\ldots,1),&h=0,\\
    (2n-3,s-1,s-2,\ldots,1,1,1),&h=1 .
  \end{cases}
\]
The all-negative diagonal map at the first mirror gives $A$.
At the second mirror the identity gives the first $B$, and a
sign change at the innermost letter gives the second $B$.
Indeed that sign change encloses the core permutation between
a new largest and a new smallest letter, adding two rows of
length one. The remaining outside letters extend the first row.
On passing to the pure group the first factor becomes $w_m$,
by removing $r_0$ on the right if necessary. Thus the witness
has this uncoloured chamber label by Lemma~\ref{lem:reference}.
Its cell is finite by Corollary~\ref{cor:corner} and the finiteness
of the discrete height.

At $s$ its partition is the one above with the two added lengths
$1+h,2n-1-h$. Exactly two labels of either chamber give this
partition. In fact $R=2m$ forces every difference maximal,
leaving only the two choices at $1+h$. One label has a free
string of this length and the other is the hook label just
computed. To decide between them on the left put $z=x-s$,
$-1<z<1$. Before taking absolute values the levels for the hook
are $z-h+2i$, $0\le i<n$. In \eqref{eq:energy} the difference
terms before absolute values vanish. For $h=0$ the axis terms
sum to $m(m+1)+2\min(z,0)$ and the pair terms to $(-z)_+$.
For $h=1$ the respective sums are
$m(m+1)+2m+2z$ and $1-|z|+(-z)_+$. Only $i+i'=1,2$ can
contribute in the latter pair sum. In both cases the result is
\[
               m(m+1)+hx+\min(z,0).
\]
This is strictly smaller than the degree of the witness on
the left. The witness must therefore acquire the free string
there, so its two-sided cell is infinite. Finally coincidence
of one one-sided partition would imply coincidence of both
by inversion, and hence of the two-sided partitions.
\end{proof}

\subsection{Counting two-sided cells}
Here are two consequences of the label ranges. Put
$P(q)=\prod_{i\ge1}(1-q^i)^{-1}$ and let $p_m(t)$ count partitions
of $t$ with at most $m$ parts, taking zero at nonintegers.

\begin{corollary}\label{cor:counts}
In any open chamber the number of pure two-sided cells is
\[
 [q^n]\left(
     P(q)^3\left(1+\sum_{j\ge1}c_j q^{j^2}\right)+P(q^2)
       \right),\qquad
 c_j=\begin{cases}2,&3\mid j,\\-1,&3\nmid j.\end{cases}
\]
At the wall $s=2m+h$ the number is
\[
 p_m(n/2)+
 [q^{2(n+d_s)}]\sum_{j\ge 2m}[u^j]\,
 P(q^2)\!\prod_{l\ {\rm active}}
      \bigl(1+u q^l+(u^2-1)q^{2l}\bigr).
\]
\end{corollary}
\begin{proof}
For the union $D$, mark the net charge by $z$. Each occupied
nonnegative site contributes its position to the size, and
each negative vacancy contributes the negative of its position.
Thus take the constant term in $z$ of
\[
 \prod_{i\ge0}(1+zq^i+z^2 q^{2i})
 \prod_{i\ge1}(1+z^{-1}q^i+z^{-2}q^{2i}).
\]
Factor $1+t+t^2=(1-\zeta t)(1-\zeta^2t)$ with $\zeta$ a primitive
cube root of unity. The Jacobi triple product applied twice gives
the constant term $P(q)^2\sum_{j\in\Z}\zeta^j q^{j^2}$.
The free partition contributes $P(q)$, and a second colour
contributes $P(q^2)$. On the wall the factor at an active length,
including its denominator, marks every odd multiplicity by $u$
and every positive even multiplicity by $u^2$. Apply the retained
row condition and add the second colours.
\end{proof}

For example the numbers, including both colours, are as follows.
Repeated counts need not imply equality of partitions of the group.
\[
 \begin{array}{c@{\qquad}r@{\qquad}rrrrrrrr}
 \toprule
 n&\text{open}&s=1&2&3&4&5&6&7&8\\
 \midrule
 2&7&4&6\\
 3&13&8&8&12&12\\
 4&30&14&17&23&26&29&29\\
 5&54&24&25&40&41&50&50&53&53\\
 \bottomrule
 \end{array}
\]
\section{Reverse insertion and complexity}\label{sec:inverse}

\subsection{The chamber decoration}
Fix $(D,\nu)$ and the two records. The decoration consists of
\begin{equation}\label{eq:decoration}
              (\text{assignment of the singles},\ (\eta_l)_l).
\end{equation}
Here $\eta_l\in\mathcal Y_{m_l(\nu)}$ as in
\eqref{eq:symmetric}. Thus only $\ell(\nu)$ unbounded integers
are kept in the decoration. Neither ordinary tabloid is saved. There is one binary choice per connected component
of the union of the two matchings, since the assignments have
opposite signs on each matched pair. A doubled edge is one
component. The conditions below include the pure-lattice test.
Thus the choices in \eqref{eq:decoration} need not be independent
after restriction to $U$.

\begin{algorithm}[Reverse insertion]\label{alg:reverse}
Use the assignment to recover $\lambda,\mu$ and the reference
shapes $A,B$. For each end do the following.
\begin{enumerate}
\item Orient the paths of $D_0$ to the occupied sites of $A$.
If the two ends of a path have the same prescribed occupancy,
reject. Undo the domino conversion to get the finite rank-zero
record. Together with $T_1$ it gives the two finite records at
this assignment.
\item Use the two insertion tableaux of the fixed $z$ from
Section~\ref{ss:ref} on the opposite side of those records.
Apply ordinary finite inverse RSK in the two factors and remove
the marked cores. This gives the finite element $u$. Form $t u$
using the stored prefix $t$, and take the recording tabloid of
$\widehat{t u}_r$. This is $T^0$. In residual rank zero take
the ordinary record of the core permutation.
\item Restore the two runs of rows from the signed sets using
\eqref{eq:arms}. Relabel the remaining alphabet increasingly
on $T^0$ and sort the resulting row list of lengths
\eqref{eq:undo} by the specified exchanges.
\end{enumerate}
These steps give $Q$ from the right record and $P$ from the left.
Compute $\gamma$ by \eqref{eq:symmetric} and return the
unpadding of $\RS^{-1}(P,Q,\gamma)$.
\end{algorithm}

\begin{proposition}[Range and parity]\label{prop:range}
For a pair of actual chamber records at a common uncoloured
label in $W$, the range consists of every common assignment
and every family $(\eta_l)_l$ as in \eqref{eq:decoration}.
For a fixed assignment write $w_0'$ for the result of
Algorithm~\ref{alg:reverse} with all $\eta_l=0$. Then the
condition for the resulting word to belong to $U$ is
\begin{equation}\label{eq:parity}
             \sum_{l,i}\eta_{l,i}\equiv\partial w_0'\pmod2 .
\end{equation}
In the split case use the stipulated common colour on the
two records.
\end{proposition}
\begin{proof}
In residual rank, Proposition~\ref{prop:residual} gives a unique
fine row above $(t,G)$ for each allowed assignment. Its unique
entry in the reference column has finite suffix in $G$ with the
fine column fixed by $z$. The two finite inverse insertions thus
recover the suffix of the word in \eqref{eq:substitute}, and its
ordinary record recovers $T^0$. Restoring the signed rows
recovers the fine end by Section~\ref{sec:strings}. Both ends
with any common assignment occur together by
Proposition~\ref{prop:inflate}. Theorem~\ref{th:one} now gives
all the stated weights, without any additional inequalities.
Ordinary inversion is unique.

Increasing one free coordinate by one, preserving dominance,
is one step of Corollary~\ref{cor:edges}. Its $B_l$ entry is
odd, so the words have opposite translation parities by
Lemma~\ref{lem:deform}. From zero one reaches any free family
in $\sum_{l,i}\eta_{l,i}$ steps. This proves \eqref{eq:parity}.
\end{proof}

For independently supplied data one can also test the records
before using the decoration. Check sizes, charges, disjointness
of the signed rows up to absolute value, shortestness, the
finite tableau conditions and the prescribed normalization.
Check the residual label of $t d_G$ as in
Proposition~\ref{prop:residual}, using any word of the finite
row. This uses Algorithm~\ref{alg:one} in $W$ with the same $r$.
A finite word can be made using the alternating assignment
and the two finite diagonal tableaux. For split data check
the colour of each prefix. It remains to check the path
orientations, the free inequalities and \eqref{eq:parity}.
Equivalently, apply Algorithm~\ref{alg:reverse} with the given
data, reject failed operations, check purity, then require
reinsertion to give the identical decorated label.
Neither test needs a list of admissible prefixes.

\subsection{Wall decorations}
At $s$ retain the chamber label with both records and
\eqref{eq:decoration} just to the right as the decoration of
the wall records. The chamber is taken with $r=s$.
Apply Algorithm~\ref{alg:reverse} there. The outer shape is
tested by \eqref{eq:fold} and the two wall records by
\eqref{eq:deletion}. In a split shape the colour is the
incident colour. This is an explicit image test for all
intersections, including empty ones. The adjacent records refine
the wall records, so for a fixed chamber intersection the wall
tests give the same answer for all its elements.

There is also a direct version using the fibre parameters of
the equal-parameter correspondence.
\begin{proposition}\label{prop:wallinverse}
Given the two wall units $d,e$, take as decoration the fibre
coordinates of $y_s(w)$ in \cite[Theorem~1.6]{X}, in the
description by absolute doubled weights and circle colours.
For $(n,s)=(2,2)$ use instead the ordinary weight of the
period-four window in Section~\ref{ss:signed}.
The two enlarged units for equal-parameter inverse insertion are
\[
           \rightd(y_s(d)),\qquad \rightd(y_s(e)).
\]
No additional sign bit is required.
\end{proposition}
\begin{proof}
By the proof of Theorem~\ref{th:deletion}, a small row has a
unique enlarged row. Also $y_s(w)^{-1}=y_s(w^{-1})$.
Indeed $p(L_s)$ is an involution, and for even $s>0$ its last
block has length one. The last sign change commutes with the
entire marked element, and $\eps(w)=\eps(w^{-1})$.
This proves the second formula as well. The assertion about
commutation is specific to the positive even walls. At the
auxiliary endpoint zero there is no added coordinate.

Use equal-parameter inversion and restrict the answer to its
first $n$ positions, requiring preservation of the two blocks.
Check that the resulting word is pure and its lift
\eqref{eq:wallwindow} is the answer just obtained. This tests
the added permutation, its translation and any sign correction
at once. Check the two units and the shape with its possible
colour. These conditions give the converse.
\end{proof}

\subsection{Number of operations}
\begin{proof}[Proof of Theorem~\ref{th:cost}]
Use exact integer operations and put $K=n+(j+1)^2$. Every
period or rank used by the algorithm is $O(K)$.
The height of every ordinary tableau used on a genuine input
is $O(n+j+1)$. Here are the bounds behind this assertion.
In \eqref{eq:ordinarywindow} each of the $2n$ outside residue
classes is itself an increasing periodic sequence. The middle
permutation can be covered by $r$ increasing periodic sequences,
taking the same position within each successive reversed block.
The ordinary Greene rule therefore bounds the number of rows
by $2n+r$. For the signed insertion the ordinary doubled window
has a finite middle consisting of the two reflected copies of
the finite added permutation. They can be covered in the same
way by at most $2\max(0,s-1)$ increasing sequences. A terminal
sign correction affects at most two residues. This gives the
same order of bound. The number of rows of $\Lambda_s$ itself
is at most $2n+2\ell(L_s)$ by counting levels zero and one in
its weight list. These estimates also apply to the residual
calls and to the direct inverse of Proposition~\ref{prop:wallinverse}.

A word gives \eqref{eq:point} in $O(m+n)$ operations. Maintain
the inverse prefix, changing at most two entries for each
generator. Converting back is linear. There are only a bounded
number of applications of ordinary or signed insertion and
reverse insertion. By \cite[Proposition~5.2, Theorem~1.7]{X}
their total cost is $O(K(n+j+1)\log(2K))$. Here we use the full
signed algorithm even when only the shape is wanted. Its
ordinary records give the contact information at the same time.
Sorting rows by the stated exchanges costs $O(K(n+j+1))$
comparisons and moves, by charging a merge to its two rows.
The energy sweeps satisfy the same estimate.

The finite diagrams have $O(n+j+1)$ rows and columns, by
\eqref{eq:slots}--\eqref{eq:AB}. Scanning for a removable
domino costs at most this many comparisons per removal.
A reverse slide uses at most the sum of the height and width.
The growing alphabet can be maintained by using a new minimum
and maximum without renumbering until the end. The finite RSK
operations take $O(K(n+j+1)\log(2K))$ comparisons and moves by
binary search in rows and reverse bumping at their ends. The
open paths are disjoint. The coset step uses two sorts and a
linear number of further operations. Since $j\le2n-2$, these
bounds prove the stated cost. In testing proposed labels one
can first reject oversized diagrams and lists and check shapes
before applying the inverse routines.

For binary input locate the parameter by comparisons of $b$ with
$ia$, $1\le i\le 2n-2$, using binary search. With rational weights
this costs polynomial time in their bit lengths and $\log(2n)$.
After that step the parameter can be replaced by a half-integer
or an integer of size $O(n)$. The abacus indices, row counters
and finite letters have polynomial size in $n$. The unbounded
integers in the ordinary algorithm are period quotients and
weights. The forward and reverse bounds of \cite[\S\S5, 112
and Corollary~196.4]{X} use integers of polynomial bit
length in the binary data. Padding changes the period by a
polynomial factor. Row exchange, standardization, taking half
the difference of energies and extracting a signed map preserve
this bit bound. Only a constant number of these transformations
are composed. For a word, the initial coordinate bit length is
$O(\log(m+n+2))$. The inverse returns coordinates. The length
of a word for them need not be polynomial in their bit length.
\end{proof}
\clearpage
\section{Examples}\label{sec:examples}

\subsection{Changing the assignment while keeping a row}
In type $\bB_3$ take $0<x<1$. The two words $0$ and $02$
both have $\Lambda_0=(3,3)$ and $\Lambda_1=(4,2)$. The
ordinary readings at the third vertex are different. Here a
slash separates rows of a tabloid.
\[
\begin{array}{c@{\quad}ccccc}
\toprule
 w& \widehat w_0 & Q &\gamma&\lambda&\mu\\
\midrule
 0 &(-1,0,3,4,7,8)&3456/12 &(0,0)&(2,1)&\varnothing\\
 02&(-2,0,2,5,7,9)&456/123 &(1,1)&\varnothing&(2,1)\\
\bottomrule
\end{array}
\]
In both cases $\nu=\varnothing$ and the singles are $-2,1$.
The two zero-end shapes $A$ are $(2)$ and $(1,1)$, respectively,
and $B=(2,2)$ in both cases. The opposite records $U_*$ are
$1236/45$ and $236/145$. In the two inverse insertions the
weights in \eqref{eq:substitute} are $(1,-1)$ and $(1,1)$.
The resulting words have the same shortest prefix
$((1,0,0),(-2,1,3))$. The two orientations of a single
domino give one normalized tableau. The positive record is
$13/24$ in both readings. Thus the right cells agree.
On the left the prefix of $02$ is the identity and that of $0$
is the prefix just displayed. The left cells differ.

\subsection{A change in finiteness}
In rank four take $w=01$ on the two sides of $s=2$.
The degree is $2a$ throughout, since the two fork reflections
commute. For $1<x<2$ the ordered profile is
$(\varnothing,(3),(1))$. For $2<x<3$ it is
$(\varnothing,(3,1),\varnothing)$. Thus the cell on the
left has one free row, whereas on the right there are just
two singles and no free rows. In the latter cell every row
meets every column in exactly one element by
Corollary~\ref{cor:corner}. This is the first even wall in
Proposition~\ref{prop:sharp}.

\subsection{A nonempty core and a free row}
In $\bB_5$ let $2<x<3$ and take
\[
 w(X)=(X_4,1-X_5,1-X_1,X_3,-X_2).
\]
Its scaled point is $(2,10,6,3,-4)$ and its ordinary window is
\[
       (4,-4,0,3,12,\ \underbrace{6,8,7}_{\delta_2},\
                                        2,11,14,18,10).
\]
The signed shapes are $(5,3,2,2)$ and $(6,4,2,2)$.
The ordinary shape is $(5,4,2,2)$ and the weight $(1,0,0,0)$.
The three rows of heights are
\[
 \begin{array}{c|rrrrr}
   H_2&4&2&2&1&1\\
   H_3&5&3&3&1&1\\
   H_O&4&3&2&1&1\\ \hline
   \text{sum}&13&8&7&3&3
 \end{array}
\]
so $(\lambda,\mu,\nu)=((1),(2),(2))$.
Here the middle permutation has shape $\delta_2=(2,1)$, whereas
the $2$-core of $(5,4,2,2)$ is $(1)$. Indeed one can remove
horizontal dominoes from the last row until only one box remains.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.55cm,y=.55cm,>=Stealth,
   box/.style={draw=ink!55,thin,minimum width=.55cm,minimum height=.55cm,
                inner sep=0pt,font=\small}]
 \node[font=\small] at (2,1.25) {$Q$};
 \node[font=\small] at (10.5,1.25) {Before sorting};
 \node[font=\small] at (19,1.25) {$Q^0$};
 \foreach \r/\list in {0/{5,7,10,11,12},1/{1,4,6,13},2/{3,8},3/{2,9}}{
   \foreach \z [count=\c from 0] in \list {
    \node[box] at (\c,-\r) {\z};
   }
 }
 \foreach \r/\list in {0/{5,12},1/{1,6,7,10,11},2/{3,4,8,13},3/{2,9}}{
   \foreach \z [count=\c from 0] in \list {
    \ifnum\r=0 \node[box,fill=lake!14,text=lake] at (8.5+\c,-\r) {\z};
    \else\ifnum\r=3 \node[box,fill=clay!12,text=clay] at (8.5+\c,-\r) {\z};
    \else \node[box] at (8.5+\c,-\r) {\z};\fi\fi
   }
 }
 \foreach \r/\list in {0/{1,4,5,7,8},1/{2,3,6,9}}{
   \foreach \z [count=\c from 0] in \list {
    \node[box] at (17+\c,-1-\r) {\z};
   }
 }
 \draw[->,ink] (5,-1.5) -- (7.5,-1.5);
 \draw[->,ink] (13.5,-1.5) -- (16,-1.5);
 \node[anchor=west,text=lake] at (10,0) {$A_1$};
 \node[anchor=west,text=clay] at (10,-3) {$\bar A_1$};
\end{tikzpicture}
\caption{Undoing the two exchanges on the recording side. The first
and last rows in the middle display are reflections in $j\mapsto14-j$.
Their deletion leaves the alphabet to be standardized.}
\label{fig:arms}
\end{figure}

In Figure~\ref{fig:arms} the row $\{5,12\}$ gives signed
positions $\{2,-5\}$. The left side gives $\{-2,5\}$.
The reference shapes are $A=(1,1)$ and $B=(4,3)$.
The opposite tabloid $U_*=24579/1368$ equals $P^0$.
On the right the weight in \eqref{eq:substitute} is $(0,0)$
and unpadding gives $y(X)=(X_3,1-X_1,X_2)$.
The shortest prefix swaps the first two positions.
On the left it is the identity. Both ends have the horizontal
normalized domino and the positive record $1346/257$.
The inverse data are the choice of site zero for the first
diagram and $\eta_2=(0)$. To read them directly, the three groups
of lengths $5,4,2$ have bits $1,0,0$ on both ends. The first
two groups have high marks. The last has contact with bit zero,
so its two rows give one free part. In this intersection the
choice of site zero permits exactly $\eta_2=(2j)$, $j\ge0$,
by Proposition~\ref{prop:range}. For example, $\eta_2=(2)$
gives the scaled point $(2,21,6,3,-15)$, while $\eta_2=(1)$
gives $(2,15,6,3,-10)$ in the odd coset of $W$.

\subsection{The last sign in a wall calculation}
For $s=2$ in rank three take $w=1213$. The shape is $(3,3,1,1)$.
The right-cell test and the same test on the inverse give the
following scaled points in rank four.
\[
\begin{array}{c@{\quad}r@{\quad}r@{\quad}c}
\toprule
 & y_2 & \text{enlarged unit} & \text{original unit}\\
\midrule
 w      &(-2,3,4,-1)& (2,3,4,1)   &121\\
 w^{-1} &(2,3,-4,-1)& (3,4,-2,-1) &13\\
\bottomrule
\end{array}
\]
For instance the second unit has signed permutation $(2,1,-3,-4)$.
Deleting the last letter gives $(2,1,-3)$. In rank three its
scaled point is $(2,3,-1)$. Simply truncating the rank-four
point would give $(3,4,-2)$. For $1323$ the right unit is $13$ and the left
unit $323$. The example uses neither a cell enumeration nor an
expansion in the canonical basis.
\appendix
\section{Computing the enlarged unit from one tabloid}\label{sec:unitroutine}

For completeness we give the part of the equal-parameter algorithm
that is used in Algorithm~\ref{alg:nolist}. The procedure and its
correctness are from \cite[\S\S9--11, Algorithms~11.1--11.3 and
Theorem~1.5]{X}. We specialize to types $B,D$ and to a single
end. In particular we have no need to enumerate the points of
a cell or to construct a representation of its based ring.

The inputs are the uncoloured partition $\Lambda$ already computed
by \eqref{eq:fold}, a type $F=B$ or $D$ according as $s$ is odd
or even, and the ordinary tabloid $T$ at the requested end.
The rank is $N=n+d_s$. In this appendix the ordinary window of a
signed map in any rank means \eqref{eq:ordinarywindow} with $r=0$
in that rank. Write $[E]$ for the indicator of $E$.

\subsection{The initial involution}
Write $m_l=m_l(\Lambda)$. Call lengths $l\equiv[F=D]\pmod2$
orthogonal and the others symplectic. For an ordinary tabloid
write $M_l$ for its multiplicities and $h_l$ for the number of
rows strictly longer than $l$. In a group of length $l$ a
symmetric weight will be specified by its first $\lfloor M_l/2\rfloor$
entries. Append a middle zero if needed, then the negatives in
reverse order. Define $\operatorname{min}_\Lambda(T)$ by taking
both ordinary tabloids equal to $T$ and setting every entry of
the first half to
\[
 [l\text{ symplectic}]\,[M_l=m_l]\,
             [h_l+l+\Delta_l(T)+[F=D]\text{ even}] .
\]
Perform ordinary inverse insertion and unpad. This companion
is an involution. All intermediate maps are retained in the
full signed group, even when an intermediate sign parity would
exclude them from the pure group.

\subsection{One matching and a simultaneous change}
The following operation reads an axis $a\in\{0,1\}$ of a current
self-inverse signed map. Use the map itself for $a=1$. For $a=0$
first conjugate by $J(X)_i=1/2-X_{N+1-i}$, undoing this conjugation
on return. Set $e=[F=B,\ a=0]$, $d=1-2e$. In the current ordinary
data $(T,T,\gamma)$ use
\[
                     u_l=[h_l+1+\Delta_l(T)+e\text{ even}].
\]
A slot is an integer with a sign. Produce the following slots
at length $l$.
\begin{itemize}
\item At odd multiplicity take $(l,-d)$ if $u_l=1$, and
$(l-1,d)$ otherwise.
\item At even multiplicity take both slots if $u_l=1$ and the
two middle weights agree. Otherwise take neither.
\end{itemize}
Let $p_l$ be the number taken at $l$. If the sum of the signs
is different from $e$, include one slot at zero with the sign
that makes the sum $e$. Order slots by decreasing number.
A repeated number carries opposite signs. Record the sign $H_j$
at each single slot $j$. When $e=1$ put a separate star with
sign $-1$ before the singles.

For $b_l=(M_l-p_l)/2$, undo the row exchanges of
\eqref{eq:undo} using $b_l$ pairs of length $l$. Save the
outside rows in the ordinary alphabet and keep the numbers
$\gamma_{l,i}-[p_l=0]u_l$ for $1\le i\le b_l$. Standardize the
middle tabloid $T^0$. Its middle weight is zero.
To read the matching in the middle, construct two finite shapes
$A,B$ by \eqref{eq:AB} using each slot number as $l$ and its
multiplicity as $m_i$. At a single slot $j$, subtract one
from $t$ in the part of $A$ precisely when $H_j\ne d$.
The counter $t$ counts
single slots still to be read, excluding the star. Keep the site
$(i,t)$ on the row $i$ of every single and also $(1,1)$ for
the star. Both cores here are empty.

For a periodic permutation $f$ put
$\operatorname{cut}_c(f)(i)=f(i+c)-c$. Take a centred finite
involution on each shape by the domino construction of
Section~\ref{ss:ref} with core rank zero. Take the direct sum
in the order $B,A$ and apply $\operatorname{cut}_{-|A|/2}$.
Let $U$ be its ordinary tabloid. Form the window
\[
 v=\operatorname{cut}_{|A|/2}
       \RS^{-1}\bigl(U,T^0,(\Delta(U)-\Delta(T^0))/2\bigr).
\]
In each value interval of the direct sum, list its letters $z$
by increasing $v^{-1}(z)$ and standardize, giving $b_0,a_0$
respectively. Save $f=(b_0\oplus a_0)^{-1}\circ v$.
Take the domino recording tableau $D$ of $a_0$ by the two
deletions of Algorithm~\ref{alg:read}. Use the path construction
after that algorithm with fixed squares $i+j\equiv e\bmod2$.
The sites give a matching of the singles and possible star.
With just one single and a star pair them directly. With no
singles the matching is empty and the change is the identity.

A request reverses both signs on an arc missing the star.
Take each requested arc once, obtaining desired signs $H'_j$.
For a domino tableau let $\operatorname{self}(D)$ be its
same-table finite involution. Let $b_*$ be the analogous
ordinary involution for the recording tableau of $b_0$. Form
\[
     z(D)=\operatorname{cut}_{-|A|/2}
                  \big((b_*\oplus\operatorname{self}(D))\circ f\big).
\]
Compute its slot signs $H_j^0$. Move through exactly the paths
whose endpoints change from $H_j^0$ to $H'_j$. Take the ordinary
recording tabloid of $z(D')$ for the changed tableau $D'$.
Restore the outside rows by the forward exchanges and use this
same new tabloid at both ends. In each weight group restore the
saved first $b_l$ entries by adding $[p_l'=0]u_l'$ with the
\emph{new} middle multiplicities and bits. Fill the middle with
zeros, complete by antisymmetry, invert and undo the change of
axis. The intermediate comparison with $z(D)$ retains the
orientation contributed by $f$.

\subsection{The order of the changes}
Number just the orthogonal rows of $\Lambda$ by $1,\ldots,R$,
distinguishing equal rows. Let $s_l,t_l$ be the first and last
indices of a group. Put $\beta=\{l\text{ orthogonal}:m_l
\text{ odd}\}$. Start at $\operatorname{min}_\Lambda(T)$.
If $R=0$ return this map immediately.
\begin{enumerate}
\item Read axes $1,0$ in this order. For each orthogonal even
multiplicity with $M_l=m_l$ in the unreflected window, request
the arc $l,l-1$ if these slots are single and paired to each
other on this axis. Execute the changes simultaneously and
replace a changed result by the minimum companion of its new
tabloid before continuing.
\item Read axes $0,1$ in this order. For each orthogonal odd
multiplicity $m_l\ge3$ there is one single among $l,l-1$.
Request its arc when its sign differs from
$(-1)^{\#\{j\in\beta:j>l\}+[F=B,\ a=1]}$.
Execute each axis before reading the next. At the end take
the minimum companion again, with ordinary tabloid $V$.
\end{enumerate}

Read both matchings at this stage. An even group is exposed on
an axis if $l,l-1$ are singles there with different partners
outside the pair. Otherwise, if neither axis exposes it, it is
internal. Choose $J_l=0$ for a singleton, $J_l=1+\Delta_l(V)+s_l
\bmod2$ for $m_l\ge3$, and the exposing axis for an exposed
double. Use $J_l=0$ for an internal double. On axis $1-J_l+k
\bmod2$ put the arc $(s_l+k,s_l+k+1)$ for $0\le k<m_l-1$.
Make the remaining attachments as follows.
\begin{itemize}
\item In an odd group attach the single on $J_l$ to $s_l$ and
the one on the other axis to $t_l$.
\item In an exposed even group attach $l,l-1$ to $s_l,t_l$
on $J_l$. In an internal even group join $s_l,t_l$ there.
\item In type $B$ attach the star on axis zero to index $0$,
and the extra zero slot on axis $R\bmod2$ to index $R+1$.
\end{itemize}
The partners of the attached slots join their row indices.
These arcs between attachments will be called external.

Finally read axes $0,1$ successively, recomputing the slots
after each change. For row $i$ of length $l_i$ let
\[
 N_i(a)=\lfloor i/2\rfloor+(1-e)[i\text{ odd}]
             +\sum_{\substack{l<l_i\\l\ {\rm symplectic}}}m_l/2
                  \pmod2 .
\]
Omit the sum for $R+1$. On an external arc $(i,j)$ let
$x_{ij}=N_i(a)+N_j(a)\bmod2$, or zero at the star.
Request the arc if the sign at a real end $i$ differs from
$(-1)^{i-1+x_{ij}}$. For every internal even group also require
\[
                  M_l=m_l-2[m_l/2\text{ odd}].
\]
If this fails at the prepared companion, request its direct pair
$l,l-1$ on $J_l$. For an internal double use the axis where
the direct pair is visible. Execute all requests on the current
axis together. The resulting signed map is the enlarged unit
by \cite[Algorithm~11.3]{X}.

This requires a bounded number of complete readings. To construct
a wide reference $B$ within the stated bound, remove pairs of
equal-height columns until the heights are distinct. Construct
the narrow involution and flank it in direct sum by decreasing
blocks of the removed heights, in opposite orders on the two
sides. This preserves central symmetry and restores the row sums
\cite[Proposition~10.3]{X}. Only diagrams made during the current
calculation are used.
\section*{Methodology}
OpenAI Codex with GPT-6 was used in developing the arguments,
writing and revising this manuscript, searching the literature,
and preparing the implementation and checks. The tests compare
algorithms on finite sets of words and include exact round trips
on binary translations. They play no role in the proofs. The new
arguments have not been independently verified by a human.


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\bibitem{BonFold}
C.~Bonnaf\'e, \emph{Automorphisms of Coxeter groups and Lusztig's
conjectures for Hecke algebras with unequal parameters},
\arX{0805.4269}.

\bibitem{BGIL}
C.~Bonnaf\'e, M.~Geck, L.~Iancu and T.~Lam,
\emph{On domino insertion and Kazhdan--Lusztig cells in type $B_n$},
\arX{math/0609279}.

\bibitem{CJ}
M.~Chlouveraki and N.~Jacon,
\emph{Schur elements for the Ariki--Koike algebra and applications},
J. Algebraic Combin. \textbf{35} (2012), 291--311.
\arX{1105.5910}.

\bibitem{CPY}
M.~Chmutov, P.~Pylyavskyy and E.~Yudovina,
\emph{Matrix-ball construction of affine Robinson--Schensted
correspondence}, \arX{1511.05861}.

\bibitem{CO}
D.~Ciubotaru and E.~Opdam, \emph{A uniform classification of discrete
series representations of affine Hecke algebras},
Algebra Number Theory \textbf{11} (2017), 1089--1134.
\arX{1510.07274}.

\bibitem{Geck}
M.~Geck, \emph{Relative Kazhdan--Lusztig cells},
Represent. Theory \textbf{10} (2006), 481--524. \arX{math/0504216}.

\bibitem{Guilhot}
J.~Guilhot, \emph{Kazhdan--Lusztig cells in affine Weyl groups of
rank~$2$}, \href{https://doi.org/10.1093/imrn/rnp243}{Int. Math. Res.
Not. IMRN} \textbf{2010} (2010), no.~17, 3422--3462.

\bibitem{KP}
D.~Kim and P.~Pylyavskyy, \emph{Asymptotic Hecke algebras and
Lusztig--Vogan bijection via affine matrix-ball construction},
\arX{1902.06668v2}.

\bibitem{Lus}
G.~Lusztig, \emph{Hecke algebras with unequal parameters},
CRM Monogr. Ser. \textbf{18}, Amer. Math. Soc., 2003.
Revised edition \arX{math/0208154v2}.

\bibitem{Mathas}
A.~Mathas, \emph{Matrix units and generic degrees for the Ariki--Koike
algebras}, J. Algebra \textbf{281} (2004), 695--730.
\arX{math/0108164}.

\bibitem{MS}
Q.-Q.~Mi and J.-Y.~Shi, \emph{Left cells of the weighted Coxeter
group $(\bB_n,\widetilde\ell)$},
\href{https://doi.org/10.1080/00927872.2013.865740}{Comm. Algebra}
\textbf{43} (2015), 1487--1508.

\bibitem{MS3}
Q.-Q.~Mi and J.-Y.~Shi, \emph{Cells of the weighted Coxeter group
$(\bB_3,\widetilde\ell)$},
\href{https://doi.org/10.3969/j.issn.1000-5641.2015.01.004}{J. East
China Norm. Univ. Natur. Sci. Ed.} (2015), no.~1, 27--41.

\bibitem{Opdam}
E.~Opdam, \emph{On the spectral decomposition of affine Hecke
algebras}, J. Inst. Math. Jussieu \textbf{3} (2004), 531--648.
\arX{math/0101007v4}.

\bibitem{OS}
E.~Opdam and M.~Solleveld, \emph{Discrete series characters for
affine Hecke algebras and their formal degrees}, Acta Math.
\textbf{205} (2010), 105--187. \arX{0804.0026v2}.

\bibitem{Parkinson}
J.~Parkinson, \emph{Lusztig's asymptotic algebra and a cell
factorisation for the second lowest two-sided cell in type
$\bB_n$}, preprint, \arX{2610.25771}.

\bibitem{Shi}
J.-Y.~Shi, \emph{The Kazhdan--Lusztig cells in certain affine Weyl
groups}, Lecture Notes in Math. \textbf{1179}, Springer, 1986.

\bibitem{SH}
J.~Shi and Q.~Huang, \emph{A survey on the cell theory of weighted
Coxeter groups}, \href{https://doi.org/10.3969/j.issn.1000-5641.2023.06.001}
{J. East China Norm. Univ. Natur. Sci. Ed.} (2023), no.~6, 1--13.

\bibitem{TB}
Q.~Tang, \emph{Lusztig's conjectures for $B_n$, $\bB_n$, and
$\bC_n$}, preprint, \hexagon{2611.00205v3} (2026).

\bibitem{TD}
Q.~Tang, \emph{Domino insertion and cells in type $B$},
preprint, \hexagon{2611.00405v1} (2026).

\bibitem{TA}
Q.~Tang, \emph{A proof of Lusztig's conjectures for extended
affine Weyl groups}, preprint, \hexagon{2611.00411v4} (2026).

\bibitem{XLow}
X.~Xie, \emph{The based ring of the lowest generalized two-sided cell
of an extended affine Weyl group},
\href{https://doi.org/10.1016/j.jalgebra.2016.11.031}{J. Algebra}
\textbf{477} (2017), 1--28. \arX{1403.3213}.

\bibitem{X}
X.~Xie, \emph{Two-sided cells of affine Weyl groups of types
B, C, and D}, manuscript, version~5, 2 January 2027, 525 pp.

\bibitem{YZE}
Y.~Zhang, \emph{Affine Robinson--Schensted weights and fixed points
of alternate evacuation}, preprint, \arX{2608.15627v2}.

\bibitem{ZF}
Y.~Zhang, \emph{Integral and Hecke-algebra semicontinuity of
Kazhdan--Lusztig cells in type $B$}, preprint,
\hexagon{2612.03882v2} (2026).

\bibitem{ZS}
Y.~Zhang, \emph{Semicontinuity of Kazhdan--Lusztig cells for
finite-rank Coxeter systems under four of Lusztig's properties},
preprint, \hexagon{2612.11247v1} (2026).

\bibitem{ZA}
Y.~Zhang, \emph{Parameter arrangements and Kazhdan--Lusztig bases with
unequal parameters}, preprint, \hexagon{2612.12085v1} (2026).

\bibitem{ZY}
Y.~Zhang, \emph{Parameter walls and spherical cell modules in
affine type $C$}, preprint, \hexagon{2612.12086v1} (2026).
\end{thebibliography}
\end{document}